\documentclass[12pt]{article}
\usepackage{mathrsfs,amsmath,amssymb,amsfonts,mathtools}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage[top=2cm,bottom=2cm,left=2.5cm,right=2cm]{geometry}
\usepackage{amsthm,enumitem,booktabs,array,needspace}
\usepackage[T1]{fontenc}
\usepackage{xcolor}
\usepackage[bottom]{footmisc}
\usepackage[affil-it]{authblk}
\usepackage[colorlinks=true,allcolors=blue]{hyperref}
\hypersetup{pdftitle={Four-cycle supersaturation and polarity stability at q-squared plus q vertices},
pdfauthor={Zhenyu Sun}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{question}[theorem]{Question}
\DeclareMathOperator{\ex}{ex}
\newcommand{\Nfour}{N_{C_4}}
\allowdisplaybreaks[2]
\title{Four-cycle supersaturation and polarity stability\\
at \(q^2+q\) vertices}
\author{Zhenyu Sun}
\date{}

\begin{document}
\maketitle

\begin{abstract}
Let $n=q^2+q$ and $m_0=q(q+1)^2/2-q$. For every integer
$r\ge1$ and every even $q\ge2^{40}r^4$, an $n$-vertex graph
with at least $m_0+r$ edges contains at least $r(q-1)$
four-cycles. We classify the graphs attaining equality. For
powers of two the bound is sharp. In particular, for $q=2^k$
with $k\ge40$, the minimum number of four-cycles one edge above
the extremal number is $q-1$. A direct counting argument gives
a lower bound of $(q-2)/4$ at $m_0+1$ edges for even $q\ge256$.

Let $C\ge1$ be an integer and let $q\ge2^{40}C^4$ be even.
If an $n$-vertex graph has more than $m_0$ edges and at most
$Cq$ four-cycles, there is a set of at most $172C$ vertices
containing an edge of every four-cycle. We prove this by relating
opposite pairs to pairs with no common neighbour. We delete edges
so that at most $215C$ degrees change, then recover a projective
plane from neighbourhoods of degree $q+1$. The
minimum edge set meeting all four-cycles is unique, and we
obtain a sharp lower bound in terms of its size.

For even $q\ge10$, every $C_4$-free graph on $n$ vertices with
$m_0$ edges has a unique completion to an orthogonal polarity
graph by adjoining an absolute point. For each integer $b\ge0$,
we prove stability at $m_0-b$ edges for even
$q\ge16\max\{2b+6,4b+1\}^4$.
\end{abstract}

\begingroup
\small
\tableofcontents
\endgroup
\clearpage

\section{Introduction}
\label{sec:introduction}

How many four-cycles must appear in a graph with
one edge above the extremal number? For a graph $G$, let $\Nfour(G)$ count its
unlabelled four-cycles, allowing chords. Write $\ex(n,C_4)$ for
the largest number of edges in a $C_4$-free graph on $n$ vertices
and, for $n\ge4$, put
\[
 h(n)=\min\{\Nfour(G):|V(G)|=n,\ e(G)=\ex(n,C_4)+1\}.
\]
This is the first case above the extremal number in the
supersaturation problem \cite{ErdosSimonovits1983}.
Erd\H{o}s and Simonovits conjectured that
$h(n)\ge(1-o(1))\sqrt n$ \cite[Conjecture~1]{ErdosSimonovits1984}.
The behaviour of $h$ depends on the order even within a few vertices
of a projective plane. He, Ma and Yang
\cite[Theorem~1.3]{HeMaYang2021} proved that
$h(q^2+q+1)=q-1$ for powers of two $q\ge2^{40}$.
In a recent preprint, Howe, Huffman, Kohlmeyer and Kruer
\cite[Theorem~1.1]{HoweEtAl2026} obtain
$h(q_j^2+q_j+2)=o(q_j)$ along a sequence of powers of four
$q_j\to\infty$. We determine $h$ one vertex below the order of
the plane. For all sufficiently large powers of two the minimum
at $q^2+q$ is again $q-1$.

Throughout the paper, write
\begin{equation}
 N=q^2+q+1,\qquad M=\frac12q(q+1)^2,\qquad
 n=N-1,\qquad m_0=M-q.
 \label{eq:parameters}
\end{equation}
F\"uredi \cite{Furedi1983} proved $\ex(N,C_4)=M$ for powers
of two. At order $n$, Firke, Kosek, Nash and Williford
\cite[Theorem~1]{FirkeEtAl2013} proved $\ex(n,C_4)\le m_0$
for every even $q$, with equality for powers of two. We use
the numerical threshold $m_0$ for arbitrary even $q$. We draw
conclusions about $h(n)$ only where equality is known.

\subsection{Exact supersaturation}

\begin{theorem}[Sharp four-cycle bound]
\label{thm:main}
Let $r\ge1$ be an integer and let $q\ge2^{40}r^4$ be even.
Every graph $G$ on $q^2+q$ vertices with at least $m_0+r$ edges
satisfies
\[
 \Nfour(G)\ge r(q-1).
\]
Equality is attainable if and only if there is a projective
plane of order $q$ admitting an orthogonal polarity. In particular,
\[
 h(q^2+q)=q-1\qquad(q=2^k,\ k\ge40).
\]
\end{theorem}

In an orthogonal polarity graph, exactly $q-1$ three-edge paths
join two absolute points, and none passes through a third
absolute point. Deleting that third point and joining the first
two creates exactly $q-1$ four-cycles. A matching gives the
upper bound for several edges. Theorem~\ref{thm:equality}
describes all equality cases, including stars of added edges.

The main issue is to recover that geometry from a graph with
few four-cycles. Write $\tau_4(G)$ for the least number of
edges in a set meeting every four-cycle. For even $q$, an $n$-vertex graph
with $m_0+r$ edges satisfies $\tau_4(G)\ge r$.
We show that a small four-cycle count forces a small transversal
and bounds the number of four-cycles through each of its edges from below.

\begin{theorem}[Supersaturation at a given transversal size]
\label{intro:transversal}
Let $C\ge1$ be an integer and let $q\ge2^{40}C^4$ be even.
Suppose that $G$ has $n$ vertices, $m_0+r$ edges with $r\ge1$,
and at most $Cq$ four-cycles. Then the minimum four-cycle edge
transversal is unique. Its size $a=\tau_4(G)$ satisfies
\[
 r\le a\le C,\qquad
 \Nfour(G)\ge a(q-1-a+r).
\]
For powers of two, equality is possible for every $1\le r\le a\le C$.
\end{theorem}

At $C=r$ the two bounds on $a$ coincide. Taking $C=r+1$
instead distinguishes graphs containing an extremal subgraph
from those that do not. For even $q\ge2^{40}(r+1)^4$, an
$n$-vertex graph with $m_0+r$ edges and no $C_4$-free spanning
subgraph with $m_0$ edges has at least $(r+1)(q-2)$ four-cycles.
This bound too is attained for powers of two.

\paragraph{Why a small transversal exists.}
A pair of opposite vertices of a four-cycle has at least two
common neighbours. Call a pair with none \emph{uncovered}.
Under the hypotheses of Theorem~\ref{intro:transversal}, all
but at most $15Cq$ vertices have degree $q+1$, have just one
uncovered partner and lie on no four-cycle. For an opposite pair
$v,w$ outside a small exceptional set $S$, set
$\delta_v=q+1-d(v)$. The adjacency matrix identity $AA^2=A^2A$
shows that each neighbour of $w$ with these three properties
requires at least
$1+\delta_v$ uncovered partners of $v$, with no partner counted
twice. The total exceeds the number available. Hence every
opposite pair meets $S$.
Applying this fact to both diagonals of a four-cycle forces an
edge of that cycle into $G[S]$.

Deleting the edges of $G[S]$ and reducing the remaining high
degrees changes at most $215C$ vertex degrees. We use this
information to reconstruct a polarity graph with one point
deleted. Each edge outside that graph now closes many
edge-disjoint paths, which forces it into every transversal of size at most $C$.
Sections~\ref{sec:sparse} and~\ref{sec:exact} give this argument
and the equality classification.

\begin{theorem}[A bound for smaller parameters]
\label{thm:finite}
Let $q\ge256$ be even. Every graph $G$ on $n$ vertices with at
least $m_0+1$ edges satisfies $4\Nfour(G)\ge q-2$.
For powers of two in this range,
\[
 q/4\le h(q^2+q)\le q-1 .
\]
\end{theorem}

The direct proof in Section~\ref{sec:supersaturation} uses the
same relation between opposite and uncovered pairs. It avoids
the large order required for incidence completion.

\subsection{Extremal graphs and stability}

A polarity is an incidence-reversing involution between the points
and lines of a projective plane. Its simple graph joins distinct
points $x,y$ when $x$ lies on the polar line of $y$. An absolute
point lies on its own polar line. A polarity of a plane of order
$q$ is orthogonal if it has exactly $q+1$ absolute points.
The order of a polarity graph refers to the order of its plane.

For a graph $F$ on $n$ vertices, fix one new label $p$.
A \emph{polarity host} for $F$ is a polarity graph $P$ of order
$q$ on $V(F)\cup\{p\}$ such that $F\subseteq P-p$.
We use the point labels also to index the corresponding polar
lines. Uniqueness always refers to these labels. In particular,
the graph $P$ determines the incidence matrix, since its
degree-$q$ vertices are exactly its absolute points.

Firke et al.~\cite[Theorem~2]{FirkeEtAl2013} announced the
absolute-point deletion description of extremal graphs for
sufficiently large even $q$. We give an explicit result for
graphs attaining the numerical bound $m_0$.

\begin{theorem}[Extremal graphs]
\label{intro:extremal}
Let $q\ge10$ be even. Every $C_4$-free graph $F$ on $n$ vertices
with $m_0$ edges is $P-p$ for a unique polarity host $P$.
The polarity is orthogonal and $p$ is absolute.
\end{theorem}

The proof in Sections~\ref{sec:extremal-cores}
and~\ref{struct:extremal-core-recognition-section} uses local
degree sums to identify the neighbours of the missing point.
For positive edge deficits we recover the plane first.

\begin{theorem}[Polarity stability]
\label{stab:main}
Let $b\ge0$ be an integer and let $q$ be even with
\begin{equation}
 q\ge16\max\{2b+6,4b+1\}^4.
 \label{eq:stable-range}
\end{equation}
Every $C_4$-free graph $F$ on $n$ vertices with $m_0-b$ edges
has a unique polarity host $P$. The polarity is orthogonal and
its absolute points form a line. If $p$ is absolute, then $F$ is
obtained from $P-p$ by deleting $b$ edges. If $p$ is nonabsolute,
then $b\ge1$ and $F$ is obtained from $P-p$ by deleting $b-1$ edges.
\end{theorem}

The uniqueness assertion has a wider range than the existence
proof. For every even $q\ge4$ and $0\le b\le q-2$, the graph
$F$ has at most one polarity host. This range is best possible
for powers of two (Proposition~\ref{prop:recover-host}).
We do not assume that the plane is Desarguesian.

At the full order $N$, He, Ma and Yang
\cite[Theorem~3.1]{HeMaYang2023} proved that for fixed $0<c<1$
and sufficiently large even $q$, every $C_4$-free graph on $N$ vertices with at
least $M-cq/2$ edges lies in a unique polarity graph.
Adjoining an isolated vertex to $F$ leaves only $M-q-b$ edges,
below that threshold. To add a vertex of degree at least $q$
one needs a set of at least $q$ vertices whose pairs are all
uncovered. The location of such a set is part of the problem.

For larger vertex deficits $s$, Ma and Yang
\cite[Theorem~1.3]{MaYang2023} proved
$\ex(N-s,C_4)\le M-0.92sq$ for $s$ sufficiently large and
$s\le0.01q$, without a parity restriction. As in
\cite[Definition~3.1]{MaYang2023}, we allow the degree deficits
$\delta_v=q+1-d_F(v)$ to be negative. In
Section~\ref{struct:global-degree-cap-section} we first bound
their size. In Section~\ref{stab:section} a second moment and a
local weighted count show that, after at most one vertex deletion,
enough neighbourhoods are intact to recover a plane.
Appendices~\ref{inc:general-incidence-section}
and~\ref{geo:polarity-extension-section} give the incidence
completion and the extension to a polarity.

For even $q$ a useful measure of local structure is the
\emph{full-degree surplus}
\begin{equation}
 \eta(F)=\sum_{v:d_F(v)=q+1}
 \left(\sum_{w\in N_F(v)}\delta_w-2\right).
 \label{eq:eta-definition}
\end{equation}
Each summand is nonnegative for $C_4$-free graphs of order $n$.
At $m_0-b$ edges with $\Delta(F)\le q+1$, we classify the
case $\eta(F)=0$ throughout the linear range $q\ge4(b+1)$.
Only deletion of an absolute point at $b=0$ and deletion of the
nucleus at $b=1$ are possible. The nucleus is the point whose
polar line consists of the absolute points. We prove this in
Section~\ref{sec:zero-depth}.

\paragraph{Organization.}
Section~\ref{sec:preliminaries} gives the local counting identities
and the cost of adding edges to a polarity graph.
Sections~\ref{sec:sparse} and~\ref{sec:exact} prove the exact
supersaturation theorems. They use the degree and completion
lemmas proved in Sections~\ref{struct:global-degree-cap-section}
and~\ref{stab:section} and the two appendices. The classification
results in Sections~\ref{sec:extremal-cores}--\ref{sec:zero-depth}
also give bounds for small transversals in
Section~\ref{sec:applications}. Section~\ref{sec:supersaturation}
treats the smaller orders by direct counting.

\section{Preliminaries}
\label{sec:preliminaries}

All graphs are finite, simple, and undirected. In four-cycle
counts, all cycles mentioned have length four. We write $N_G(v)$
and $d_G(v)$ for the neighbourhood and degree of $v$, omitting
$G$ when the ambient graph is fixed. For disjoint vertex sets
$X,Y$, write $e(X,Y)$ for the number of edges with one endpoint
in each set. The parameters $N,M,n,m_0$ are as in
\eqref{eq:parameters}.

\subsection{Codegrees and degree deficits}
\label{sec:counting}

For a vertex $v$ and a set $X\subseteq V(G)$, write
$d_X(v)=|N(v)\cap X|$, and put $d(v)=|N(v)|$.
For the supersaturation estimates write
\[
 m_+=m_0+1,
 \qquad Q=\Nfour(G).
\]
Unless stated otherwise, $q$ is an integer with $q\ge2$.
For distinct vertices $u,v$, let
\[
 c_{uv}=|N(u)\cap N(v)|.
\]
Writing $x_+=\max\{x,0\}$, define
\begin{equation}
 \begin{aligned}
 \delta_v&=q+1-d(v),&
 a_v&=\sum_{w\in N(v)}\delta_w,\\
 \varepsilon_v&=\sum_{w\ne v}(c_{vw}-1)_+,&
 u_v&=|\{w\ne v:c_{vw}=0\}|.
 \end{aligned}
 \label{eq:deficit-notation}
\end{equation}
The deficits $\delta_v$ and their neighbourhood sums $a_v$ are allowed
to be negative.  A pair of distinct vertices is \emph{uncovered} if
its codegree is zero.  We consistently write
\[
 H=\{v:d(v)=q+1\},\qquad L=\{v:d(v)\le q\}.
\]

\begin{lemma}
\label{lem:codegree-identities}
Let $G$ have $q^2+q$ vertices, and let $Q_v$ be the number of
four-cycles containing $v$.  Then
\begin{align}
 Q_v&=\sum_{w\ne v}\binom{c_{vw}}2,
 &2Q&=\sum_{\{v,w\}\subseteq V(G)}\binom{c_{vw}}2,
 \label{eq:cycle-codegrees}\\
 \varepsilon_v&\le Q_v\le Q,
 &\sum_v\varepsilon_v&\le4Q,
 \label{eq:excess-budget}\\
 u_v&=-1+q\delta_v+a_v+\varepsilon_v.
 \label{eq:local-deficit}
\end{align}
If $e(G)=m_+$, then
\begin{equation}
 \sum_v\delta_v=2q-2.
 \label{eq:total-deficit}
\end{equation}
Let $A$ be the adjacency matrix, let $J$ be the all-ones matrix,
and define symmetric matrices $U,R$ with zero diagonal by
\[
 U_{uv}=\mathbf 1_{\{c_{uv}=0\}},\qquad
 R_{uv}=(c_{uv}-1)_+\qquad(u\ne v).
\]
Then
\begin{equation}
 A^2=qI+J-U-\operatorname{diag}(\delta_v)+R,
 \label{eq:codegree-matrix}
\end{equation}
and, with $[S,T]=ST-TS$,
\begin{equation}
 [A,U]_{uv}
 =(d(u)-d(v))(1-A_{uv})+[A,R]_{uv}.
 \label{eq:codegree-commutator}
\end{equation}
\end{lemma}

\begin{proof}
A four-cycle containing $v$ is determined by its vertex opposite $v$
and its two common neighbours with $v$.  This proves the first
identity in \eqref{eq:cycle-codegrees}. Counting the two opposite
pairs of every four-cycle proves the second.
The inequalities in \eqref{eq:excess-budget} follow from
$(r-1)_+\le\binom r2$ for nonnegative integers $r$.

Counting two-edge paths starting at $v$ gives
\[
 n-1-u_v+\varepsilon_v
 =\sum_{w\ne v}c_{vw}
 =\sum_{w\in N(v)}(d(w)-1)
 =q\,d(v)-a_v.
\]
Substituting $n=q^2+q$ and $d(v)=q+1-\delta_v$ proves
\eqref{eq:local-deficit}.  The degree sum yields
\eqref{eq:total-deficit} when $e(G)=m_+$.

The off-diagonal entries of \eqref{eq:codegree-matrix} express
$c_{uv}=1-U_{uv}+R_{uv}$, and its diagonal entries express
$d(v)=q+1-\delta_v$.  Commuting this identity with $A$, and using
\[
 [A,J]_{uv}=d(u)-d(v),\qquad
 [A,\operatorname{diag}(\delta_v)]_{uv}
 =(d(u)-d(v))A_{uv},
\]
gives \eqref{eq:codegree-commutator}.
\end{proof}

For even $q$, call a vertex $v$ \emph{good} if
\[
 v\in H,\qquad \varepsilon_v=0,\qquad a_v=2,
\]
and denote the set of good vertices by $Z_0$.

\begin{lemma}
\label{lem:good-vertices}
Suppose that $q$ is even and $|V(G)|=q^2+q$.
Every vertex $v\in H$ with $\varepsilon_v=0$ satisfies $a_v\ge2$.
No four-cycle contains a good vertex $v$. Such a vertex has a
unique uncovered partner $f(v)$, and $vf(v)\in E(G)$.
For any two good vertices $u,v$,
\begin{equation}
 A_{u,f(v)}=A_{f(u),v}.
 \label{eq:good-commutator}
\end{equation}
If $u,w$ are good and $f(u)=w$, then $f(w)=u$ and $w$ is the
only good neighbour of $u$.
\end{lemma}

\begin{proof}
For $v\in H$ with $\varepsilon_v=0$, equation
\eqref{eq:local-deficit} gives $u_v=a_v-1\ge0$.
If $a_v=1$, then $c_{vw}=1$ for every $w\ne v$, contrary to
\[
 2e(G[N(v)])=\sum_{w\in N(v)}c_{vw}=q+1,
\]
since $q+1$ is odd.  Hence $a_v\ge2$.

If $v$ is good, then $u_v=1$, and
\eqref{eq:cycle-codegrees} gives $Q_v=0$.
If its unique uncovered partner were outside $N(v)$, the same
parity identity would again have right-hand side $q+1$.
Thus $vf(v)$ is an edge.
The row and column of $R$ at a good vertex are zero, and all good
vertices have the same degree.  Taking the $(u,v)$ entry of
\eqref{eq:codegree-commutator} therefore gives
\eqref{eq:good-commutator}.

If $f(u)=w$ and $w$ is good, symmetry of $U$ gives $f(w)=u$.
Suppose that $x\ne w$ is another good neighbour of $u$.
Equation \eqref{eq:good-commutator}, applied to $w,x$, yields
$A_{w,f(x)}=A_{u,x}=1$.
The vertices $u,x,f(x),w$ are distinct. Indeed, $f(x)=u$ would contradict
$f(u)=w$, and $f(x)=w$ would contradict $f(w)=u$.
They form a four-cycle, contrary to $Q_u=0$.
\end{proof}

\subsection{\texorpdfstring{$C_4$}{C4}-free cores and full-degree surplus}

A \emph{core at deficit $b$} is a $C_4$-free graph $F$ on $n$ vertices
with $e(F)=m_0-b$, where $b\ge0$ is an integer.
An \emph{extremal core} means such a graph with $b=0$.
The degree sum and Lemma~\ref{lem:codegree-identities} give
\[
 \sum_v\delta_v=2q+2b,\qquad u_v=q\delta_v-1+a_v.
\]
For even $q$, Lemma~\ref{lem:good-vertices} gives $a_v\ge2$
at every full-degree vertex. The surplus in
\eqref{eq:eta-definition} is therefore
\[
 \eta(F)=\sum_{v\in H}(a_v-2)\ge0.
\]
When $\Delta(F)\le q+1$, the sets $H$ and $L$ partition
$V(F)$, and all deficits are nonnegative.
For later use, the conditions on an extremal core with this degree bound are
\begin{equation}
 |V(F)|=q^2+q,\qquad e(F)=m_0,\qquad
 F\text{ is }C_4\text{-free},\qquad \Delta(F)\le q+1.
 \label{eq:core-hypotheses}
\end{equation}

\subsection{Polarity graphs and the upper construction}
\label{sec:polarities}

A projective plane of order \(q\) has \(q^2+q+1\) points
and the same number of lines.  Every point lies on \(q+1\)
lines, every line contains \(q+1\) points, and two distinct
points or lines determine a unique common incident object.
A polarity is an incidence-reversing involution that
interchanges points and lines.  A point \(x\) is absolute
if it lies on its polar line.  A polarity is orthogonal when it has
exactly $q+1$ absolute points.

Given a polarity \(\pi\), let \(P\) be its simple polarity
graph. Distinct points \(x,y\) are adjacent precisely when
\(x\in\pi(y)\).  Index the incidence matrix by points,
using \(\pi(y)\) as the line indexed by \(y\).  The resulting
matrix \(B\) is symmetric and satisfies
\begin{equation}
 B\mathbf1=(q+1)\mathbf1,\qquad B^2=qI+J.
 \label{eq:polarity-incidence}
\end{equation}
If \(D=\operatorname{diag}(\alpha_x)\), where \(\alpha_x\)
indicates that \(x\) is absolute, then the adjacency matrix
of \(P\) is \(A=B-D\).  Thus
\begin{equation}
 d_P(x)=q+1-\alpha_x,\qquad
 (A^2)_{xy}=1-A_{xy}(\alpha_x+\alpha_y)\quad(x\ne y).
 \label{eq:polarity-codegrees}
\end{equation}
In particular, \(P\) is \(C_4\)-free, its absolute points
are independent, and every nonadjacent pair has a unique
common neighbour.

\begin{proposition}[Four-cycles created by one edge]
\label{prop:polarity-price}
\label{sharp:puncture-price}
Let $P$ be the simple polarity graph of a projective plane of
order $q\ge2$. For a nonedge $uv$, let $z$ be its unique common
neighbour in $P$, and let $\alpha_x$ indicate that $x$ is absolute.
Then
\begin{equation}
 \Nfour(P+uv)=q+1-\alpha_u-\alpha_v-\alpha_z.
 \label{eq:polarity-edge-count}
\end{equation}
For any point $p\notin\{u,v\}$, put $K=P-p$. Then
\begin{equation}
 \Nfour(K+uv)\ge q-2,
 \qquad
 \Nfour(K+uv)\ge q-1\quad\text{if $p$ is absolute}.
 \label{sharp:arbitrary-puncture-price}
\end{equation}
For each fixed added edge, the old edge sets of the resulting
four-cycles are pairwise disjoint, both in $P$ and in $K$.
\end{proposition}

\begin{proof}
Let $A$ be the adjacency matrix of $P$, put
$D=\operatorname{diag}(\alpha_x)$, and set $B=A+D$.
The incidence identities \eqref{eq:polarity-incidence} apply to $B$.
Since \(uv\) is a nonedge, every length-three walk from
\(u\) to \(v\) has distinct vertices.  Thus
\((A^3)_{uv}=\Nfour(P+uv)\).
Expand \(A^3=(B-D)^3\).  The terms containing \(B_{uv}\)
vanish.  By \eqref{eq:polarity-incidence},
\[
 (B^3)_{uv}=q+1,\qquad
 (B^2D)_{uv}=\alpha_v,\qquad
 (DB^2)_{uv}=\alpha_u.
\]
Moreover \((BDB)_{uv}=\alpha_z\), because \(z\) is the
unique common neighbour and the terms indexed by \(u,v\)
vanish.  This proves \eqref{eq:polarity-edge-count}.

If $z$ is absolute, both endpoints are nonabsolute.
Thus the sum of the three indicators is at most two, and
\eqref{eq:polarity-edge-count} is at least $q-1$.

Suppose first that $p=z$ and $p$ is nonabsolute.
The paths using $p$ as the first internal vertex number
$|N_P(p)\cap N_P(v)|=1-\alpha_v$, and those using it as the
second internal vertex number $1-\alpha_u$, by
\eqref{eq:polarity-codegrees}.  These two path families are
disjoint.  Deleting $p$ therefore removes exactly
$2-\alpha_u-\alpha_v$ paths and leaves exactly $q-1$.
If $p=z$ is absolute, the two corresponding codegrees are zero,
so the deletion removes no path and leaves $q$.

If $p\ne z$, it is adjacent to at most one of $u,v$.
If it is adjacent to neither, it occurs in no such path.
If it is adjacent to exactly one, the codegree bound shows
that it occurs in at most one path.  Thus at most one path
is lost, proving \eqref{sharp:arbitrary-puncture-price}.
When $p$ is absolute, the only case in which the original
count is $q-1$ has both endpoints absolute. Independence
of the absolute points then means no path is lost.
In all other cases the original count is at least $q$.
This proves the stronger bound for an absolute deletion.

Finally, two distinct length-three $u$--$v$ paths in a
$C_4$-free graph cannot share their first or last edge, since
such a shared edge would give two common neighbours to
another pair.  If their middle edge is shared, they either
coincide or traverse it in opposite directions. The latter
possibility also gives a four-cycle.  An end edge of one
path cannot be an end edge of the other at the opposite
endpoint, or its middle edge, because $u,v$ do not occur
internally.  Thus the three-edge sets of these paths are
pairwise disjoint.  Deleting $p$ preserves this property.
\end{proof}

The identity \eqref{eq:polarity-edge-count} is the standard
single-edge count for polarity graphs. Compare
\cite[Lemma~2.5]{HeMaYang2023}.
The point-deletion bounds are used in the construction below and
in the proof of Theorem~\ref{thm:linear-edit-range}.

\begin{proposition}[An attaining construction]
\label{prop:upper-construction}
For every power of two \(q\ge4\), there is a graph \(G\)
on \(q^2+q\) vertices with \(m_0+1\) edges and exactly
\(q-1\) four-cycles.  It has an edge \(e\) such that
\(F=G-e\) satisfies \eqref{eq:core-hypotheses} and
\(\eta(F)=0\).
\end{proposition}

\begin{proof}
Take the points of \(\mathrm{PG}(2,q)\) as vertices,
and join distinct projective points \(x,y\) when
\[
 x_0y_0+x_1y_1+x_2y_2=0.
\]
The nondegenerate symmetric bilinear form defines a
polarity.  In characteristic two its absolute points
form the line
\[
 \mathcal A=\{[x_0:x_1:x_2]:x_0+x_1+x_2=0\}.
\]
There are \(q+1\) absolute points, each of degree \(q\).
The other \(q^2\) points have degree \(q+1\).
The resulting graph \(H_q\) is \(C_4\)-free and has
\[
 e(H_q)=\frac{(q+1)q+q^2(q+1)}2=M.
\]
The point \(c=[1:1:1]\) is not absolute and has
neighbourhood \(\mathcal A\).

Choose distinct \(p,u,v\in\mathcal A\), delete \(p\),
and add the edge \(uv\).  This gives \(n=N-1\) vertices
and \(M-q+1=m_0+1\) edges.
The pair \(u,v\) has common neighbour \(c\).
Equation~\eqref{eq:polarity-edge-count} gives \(q-1\)
four-cycles before deleting \(p\).  Since \(p\) is
adjacent to neither \(u\) nor \(v\), the deletion
does not change this count.

It remains to verify the surplus assertion.
Put \(X=\mathcal A\setminus\{p\}\) and \(Y=N_{H_q}(p)\).
These sets are disjoint and both have size \(q\).
In \(F=H_q-p\), precisely the vertices of \(X\cup Y\)
have degree \(q\). All other vertices have degree \(q+1\).
Every full-degree vertex \(w\) differs from \(c\), because
\(c\in Y\).  It therefore has exactly one absolute
neighbour, since its polar line meets \(\mathcal A\)
in one point.  This neighbour belongs to \(X\), as
\(w\notin N_{H_q}(p)\).  Also \(p,w\) have a unique
common neighbour, which belongs to \(Y\).
Thus \(w\) has exactly two neighbours of deficit one,
and all its other neighbours have deficit zero.
Therefore \(\eta(F)=0\).
\end{proof}

\subsection{Elementary geometric bounds}
\label{sec:geometric-bounds}

\begin{lemma}[Concurrency from a bounded exceptional set]
\label{struct:bounded-pencil}
Let $\mathcal F$ be a family of $r$ distinct lines of a projective
plane. Suppose that the intersection point of every two distinct
lines of $\mathcal F$ belongs to a set $B$, and every line of
$\mathcal F$ has at most $a$ points in
$B$.  If $r-1>a(a-1)$, all lines of $\mathcal F$ are concurrent.
\end{lemma}

\begin{proof}
If the family is not concurrent, fix $\ell\in\mathcal F$.
For every point $p\in\ell\cap B$ used as an intersection,
there is a line $\ell'\in\mathcal F$ not through $p$.
All members of $\mathcal F$ through $p$ meet $\ell'$ in
distinct points of $B$, so at most $a$ of them exist, including
$\ell$.  Partitioning $\mathcal F\setminus\{\ell\}$ by its
intersection with $\ell$ gives $r-1\le a(a-1)$.
\end{proof}

\begin{lemma}[An elementary edge bound for even-order polarities]
\label{struct:even-polarity-bound}
Let $\pi$ be a polarity of a projective plane of even order $q$.
Its loopless graph $P_\pi$ has minimum degree at least $q$ and
at most $M$ edges.  If it has $M$ edges, its absolute points form
a line of $q+1$ points.
\end{lemma}

\begin{proof}
An absolute point has degree $q$ and any other point has degree
$q+1$.  Distinct absolute points cannot be adjacent, since otherwise
their two distinct polar lines both contain both points.
For a nonabsolute vertex $x$, a neighbour $y$ is isolated in the
matching induced by $N(x)$ precisely when $y$ is absolute.
Indeed, the distinct lines $\pi(x),\pi(y)$ meet at a unique point.
This supplies a common neighbour unless that point is $y$ itself,
which is exactly the absolute case.  Since $q+1$ is odd, $x$ has
an odd, positive number of absolute neighbours.

If $a$ is the number of absolute points, counting their edges to
the $N-a$ other points gives $qa\ge N-a$ and thus $a\ge q+1$.
Consequently
\[
 e(P_\pi)=\frac{N(q+1)-a}{2}\le M.
\]
If equality holds, $a=q+1$.
Every line meets the absolute set. An absolute point's polar line
contains that point, and every other polar line contains the positive
odd number of absolute neighbours just proved.
A blocking set of $q+1$ points is a line.  To see this, take a line
through two of its points.  If that line contained a point outside
the set, the other $q$ lines through that outside point would require
at least $q$ additional points of the set off the chosen line,
whereas at most $q-1$ are available.  Hence the chosen line consists
entirely of the $q+1$ absolute points.
\end{proof}

\subsection{Recovering the host from the graph}

\begin{proposition}[Uniqueness up to a linear edge deficit]
\label{prop:recover-host}
Let $q\ge4$ be even, and let $F$ have $n$ vertices and $m_0-b$
edges, where $0\le b\le q-2$. If $P$ is a polarity host for $F$,
then
\begin{equation}
 E(P-p)=E(F)\cup
 \{uv\notin E(F): u\ne v,\ u,v\in V(F),\ \Nfour(F+uv)=0\}.
 \label{eq:identify-host-edges}
\end{equation}
Each pair outside $E(P-p)$ creates at least $q-1-b$ four-cycles
when added to $F$. The graph $P$ is unique on $V(F)\cup\{p\}$.
For each power of two $q\ge4$, uniqueness can fail at $b=q-1$.
\end{proposition}

\begin{proof}
Write $K=P-p$. Restoring any edge in $E(K)\setminus E(F)$ preserves
$C_4$-freeness. For a pair $uv$ outside $E(K)$,
Proposition~\ref{prop:polarity-price} gives at least $q-1$
cycles in $K+uv$ if $p$ is absolute, and at least $q-2$ otherwise.
By Lemma~\ref{struct:even-polarity-bound}, $e(K)\le m_0$ in the
first case and $e(K)\le m_0-1$ in the second. Thus at most $b$
or $b-1$ edges, respectively, are missing from $K$ in $F$.
For this fixed pair $uv$ the three-edge paths supporting the
cycles are edge-disjoint. At least $q-1-b$ cycles survive in
both cases. This count holds for any $b\ge0$. In the stated
range it is positive, proving \eqref{eq:identify-host-edges}.

To recover $N_P(p)$ from $K$, consider the graph $U_K$ on
$V(K)$ in which two vertices are adjacent if they have no common
neighbour in $K$. The set $Y=N_P(p)$ is a clique in $U_K$.
Every edge of $U_K$ outside $\binom Y2$ was already uncovered
in $P$, so by \eqref{eq:polarity-codegrees} it is an edge of
$K$ joining an absolute point to a nonabsolute point. These
edges form a bipartite graph. Thus every triangle of $U_K$
has an edge in $\binom Y2$. Its third vertex must also be in
$Y$, since otherwise the ends of that edge would have a common
neighbour in $K$. As $|Y|\ge q$, the vertices lying in triangles
of $U_K$ are precisely $Y$. This determines $P$.

For sharpness take the classical polarity of
Proposition~\ref{prop:upper-construction}. Let $p,u$ be two
absolute points with common neighbour $c$. In $P-p$ delete
every edge at $u$ except $uc$. This removes $q-1$ edges.
Both $P$ and its relabelling by the transposition of $p,u$
are hosts for the remaining graph. Their restrictions to the
old labels differ, since $p,u$ have only $c$ in common.
\end{proof}

\subsection{Changes to a polarity graph}

The next inequality counts only cycles that contain exactly one
edge outside a given polarity graph. It converts an estimate on
the number of external edges into a lower bound for the number
of cycles.

\begin{theorem}
\label{thm:linear-edit-range}
Let $q\ge4$ be even and suppose that $G$ has $n$ vertices and
$m_0+r$ edges, where $r\ge1$. For a polarity graph $P$ of order
$q$ and a point $p$, identify $V(G)$ with $V(P)\setminus\{p\}$.
Put $K=P-p$ and $a=|E(G)\setminus E(K)|$. Then
\begin{equation}
 a\ge r,\qquad \Nfour(G)\ge a(q-1-a+r).
 \label{eq:edit-host}
\end{equation}
In particular, if $a\le q-1$, then $\Nfour(G)\ge r(q-1)$.
\end{theorem}

\begin{proof}
Let $F=G\cap K$ on the common vertex set. By
Lemma~\ref{struct:even-polarity-bound},
\[
 m_0+r-a=e(F)\le e(K)\le m_0,
\]
so $a\ge r$. The result is immediate if $a-r\ge q-1$.
Otherwise Proposition~\ref{prop:recover-host} applies to $F$
with $b=a-r$. For every $uv\in E(G)\setminus E(K)$ there are
at least $q-1-b$ cycles in $F+uv$. These cycles all contain
$uv$ and no other edge outside $K$, so summing over the $a$
edges proves \eqref{eq:edit-host}. Finally,
\[
 a(q-1-a+r)-r(q-1)=(a-r)(q-1-a).
\]
\end{proof}

\section{From few four-cycles to a small edge transversal}
\label{sec:sparse}

We prove a structural statement for graphs with few four-cycles.
Throughout this section $C\ge1$ is an integer and
\begin{equation}
 q\ \text{is even},\qquad q\ge 2^{40}C^4,\qquad
 |V(G)|=n,\qquad e(G)=m_0+r,\quad r\ge1,\qquad Q\le Cq.
 \label{sp:range}
\end{equation}
We do not impose a degree bound. We first show that all pairs
of vertices with two or more common neighbours meet a set of
at most $172C$ vertices. Applying this to both diagonals of a
four-cycle puts an \emph{edge} of the cycle inside that set.
Deleting the internal edges then leaves a graph to which we can
apply the geometry of Section~\ref{stab:section}.

\subsection{Controlling degrees above the reference degree}

Use the notation of Lemma~\ref{lem:codegree-identities}. Regard
$\delta$ and $a=A\delta$ as column vectors. Write
\[
 T=\{v:d(v)>q+1\},\qquad
 \kappa_v=-\delta_v\quad(v\in T),\qquad
 W=\sum_{v\in T}\kappa_v,\quad W_2=\sum_{v\in T}\kappa_v^2.
\]
For the low and full vertices define
\[
 \chi=\sum_{v\in L}\delta_v(\delta_v-1),\qquad
 \omega=\sum_{v\in L}\delta_v d_L(v),\qquad
 \eta_\pm=\sum_{v\in H}\bigl(\pm(a_v-2)\bigr)_+ .
\]
The deficit sum is $D=\sum_v\delta_v=2q-2r$.

\begin{lemma}[High degrees and the exceptional vertices]
\label{sp:norm}
Under \eqref{sp:range},
\begin{equation}
 W\le43C,\quad
 \chi+\omega+\eta_+\le 8Cq+129C,\quad
 |V(G)\setminus Z_0|\le15Cq,\quad
 \|\delta\|_2^2\le11Cq.
 \label{sp:controls}
\end{equation}
\end{lemma}

\begin{proof}
We first compare the neighbourhood sums on $H$ and $T$.
Since $\sum_L\delta_v=D+W$, counting edges by the deficit at
one endpoint gives
\begin{align*}
 \sum_{v\in H}a_v
 &=q(D+W)-\chi-\omega-\sum_{v\in L}\delta_v d_T(v)
       -\sum_{v\in T}\kappa_v d_H(v)\\
 &=q(D+W)-\chi-\omega-\sum_{v\in T}a_v
       -\sum_{v\in T}\kappa_v(d_T(v)+d_H(v)).
\end{align*}
On $T$, \eqref{eq:local-deficit} gives
$a_v\ge q\kappa_v+1-\varepsilon_v$. On $H$, a positive
$2-a_v$ requires $\varepsilon_v\ge1$ by
Lemma~\ref{lem:good-vertices}, and then $2-a_v\le1+\varepsilon_v
\le2\varepsilon_v$. Using $\sum_Ha_v=2|H|+\eta_+-\eta_-$ yields
\begin{align}
 \chi+\omega+\eta_+
 &\le qD-2|H|-|T|+8Q\notag\\
 &\le 2|L|+|T|-2(r+1)q+8Q
 \le 3W+8Cq. \label{sp:budget}
\end{align}
Here $|L|\le D+W$, $|T|\le W$, and $r\ge1$. Consequently
\begin{equation}
 \|\delta\|_2^2=D+W+\chi+W_2\le10Cq+5W_2.
 \label{sp:degree-square}
\end{equation}

To bound $W_2$ we use the full codegree matrix.
Put $E=A^2-qI-J$. The three terms on the right of
$E=-\operatorname{diag}(\delta)-U+R$ have disjoint supports.
Its squared Frobenius norm is
\begin{equation}
 \|E\|_F^2
 =\|\delta\|_2^2+\sum_vu_v+\sum_{v,w}R_{vw}^2
 =(2q+1)D-n+8Q.
 \label{sp:norm-identity}
\end{equation}
Indeed, $\sum_v a_v=(q+1)D-\|\delta\|_2^2$ in
\eqref{eq:local-deficit}, and $R_{vw}^2+R_{vw}=2\binom{c_{vw}}2$
off the diagonal. Both orientations of both opposite pairs occur in
the sum, giving $8Q$. This identity gives $0<D\le2q$ since $8Q<n$,
and $\|E\|_F^2\le3q^2+(8C+1)q\le4q^2$. Since the operator norm
is bounded by the Frobenius norm,
\begin{align}
 \|a\|_2^2
 &=\delta^{\mathsf T}(qI+J+E)\delta
 \le 4q^2+3q\|\delta\|_2^2
 \le34Cq^2+15qW_2. \label{sp:a-square}
\end{align}
On $T$ we have $0<q\kappa_v\le a_v+\varepsilon_v$, whence
\[
 q^2W_2\le2\|a\|_2^2+2\biggl(\sum_v\varepsilon_v\biggr)^2
 \le (68C+32C^2)q^2+30qW_2.
\]
Thus $W_2\le200C^2$. Substitution in \eqref{sp:degree-square}
and \eqref{sp:a-square} gives
$\|\delta\|_2^2\le11Cq$ and $\|a\|_2^2\le35Cq^2$.
For $v\in T$,
\[
 \kappa_v\le2\kappa_v-1
 \le 2a_v/q-1+2\varepsilon_v/q
 \le a_v^2/q^2+2\varepsilon_v/q .
\]
Summing gives $W\le35C+8C=43C$. Equation~\eqref{sp:budget}
now gives the second bound in \eqref{sp:controls}.
Finally every full vertex outside $Z_0$ either has positive
excess or contributes at least one to $\eta_+$. Thus
\[
 |V(G)\setminus Z_0|
 \le 2q+2W+4Q+\eta_+\le15Cq .
\]
\end{proof}

\subsection{Both diagonals of a four-cycle}

\begin{lemma}[Opposite vertices]
\label{sp:opposite}
In any graph on $n$ vertices with even $q$, if $v\ne w$ and
$c_{vw}\ge2$, then
\begin{equation}
 (\delta_v+R_{vw})d_{Z_0}(w)\le u_v.
 \label{sp:opposite-ineq}
\end{equation}
\end{lemma}

\begin{proof}
Take $x\in N(w)\cap Z_0$. Since $v$ lies on a four-cycle,
$x\ne v$. Also $x$ is not adjacent to $v$, since it would then be
one of two common neighbours of $v,w$ and lie on a four-cycle.
The $(v,x)$ entry of \eqref{eq:codegree-commutator} gives
\[
 \sum_{y:U_{vy}=1}A_{yx}
 =\delta_v+A_{v,f(x)}+\sum_yR_{vy}A_{yx}
 \ge\delta_v+R_{vw}.
\]
Here $x$ has only one uncovered partner and its column in $R$
is zero. Each $y$ in the sum on the left differs from $w$.
It can be adjacent to at most one of the chosen $x$, since two
would form a four-cycle with $y,w$. Sum over $x$ to obtain
\eqref{sp:opposite-ineq}.
\end{proof}

\begin{proposition}[An edge transversal on few vertices]
\label{sp:cover}
Under \eqref{sp:range} there is a set $S$ of at most $172C$
vertices containing $T$ such that every four-cycle has an edge
in $G[S]$.
\end{proposition}

\begin{proof}
Set
\[
 S=T\cup\{w:d_{Z_0}(w)\le3q/4\}
     \cup\{v\in H\cup L:a_v+\varepsilon_v\ge q/4\}.
\]
The first set has size at most $43C$.
The last set has size at most $49C$, since
\[
 \sum_{H}(a_v-2)_++\sum_L(a_v)_++\sum_v\varepsilon_v
 \le\eta_++\omega+4Q\le12Cq+129C
\]
and each of its vertices accounts for at least $q/4-2$.
For the middle set, every vertex has at least
$q+1-\sqrt{11Cq}$ neighbours by Lemma~\ref{sp:norm},
and every two vertices have at most $1+\sqrt{2Cq}$ common
neighbours by \eqref{eq:cycle-codegrees}. If the middle set
contained $80C$ vertices, the union of their neighbourhoods
outside $Z_0$ would have size at least
\[
 80C(q/4-\sqrt{11Cq})-\binom{80C}{2}(1+\sqrt{2Cq})>15Cq,
\]
contrary to \eqref{sp:controls}. For the strict inequality,
$\sqrt{11Cq}\le q/100$ and $1+\sqrt{2Cq}\le q/(1000C)$ by
\eqref{sp:range}.

For $v\notin S$ we have $0\le\delta_v\le2$.
Indeed, if $\delta_v\ge3$, every good neighbour of $v$ would
need a neighbour in $T$ to have neighbourhood deficit two.
This would give
\[
 d_{Z_0}(v)\le\sum_{y\in T}c_{vy}
 \le43C(1+\sqrt{2Cq})<3q/4.
\]
If $v,w\notin S$ and $c_{vw}\ge2$, Lemma~\ref{sp:opposite} gives
\[
 (\delta_v+1)3q/4 < u_v
 =q\delta_v-1+a_v+\varepsilon_v < q\delta_v+q/4,
\]
impossible for $\delta_v\le2$. Thus each opposite pair on a
four-cycle meets $S$. Picking one vertex of $S$ from each pair
gives adjacent vertices of that cycle.
\end{proof}

\subsection{Recovering a polarity graph after deleting edges}

Deleting all edges of $G[S]$ may cost order $C^2$ edges. Applying
Theorem~\ref{stab:main} directly at this edge deficit would require
a bound of order $C^8$ on $q$. Instead we count the vertices at
which a degree changes. This keeps the parameter $t$ in the
incidence theorem linear in $C$.

\begin{proposition}[A polarity graph for the remaining edges]
\label{sp:recovery}
Under \eqref{sp:range}, there is an orthogonal polarity graph $P$
of order $q$ with a point $p$ such that $K=P-p$ on $V(G)$ satisfies
\[
 |E(G)\setminus E(K)|\le 2^{14}C^2 .
\]
\end{proposition}

\begin{proof}
Delete the edges of $G[S]$. As long as some degree exceeds $q+1$,
delete an edge at such a vertex. Each further deletion reduces
the sum of the positive degree excesses by at least one. At most
$W$ further deletions are needed, each incident with a vertex in
$T\subseteq S$. The resulting spanning graph $F$ is $C_4$-free
by Proposition~\ref{sp:cover}. Let $I$ consist of the vertices
whose degrees have changed. Then
\begin{equation}
 |I|\le |S|+W\le215C,\qquad
 e(G)-e(F)\le\binom{172C}{2}+43C\le2^{14}C^2 .
 \label{sp:changed}
\end{equation}
Write $e(F)=m_0-b$. The extremal bound gives $b\ge0$, and
$b+1\le b+r\le2^{14}C^2$. In particular $q\ge100(b+1)^2$.
Corollary~\ref{cor:core-individual-deficit} gives minimum degree
at least $q-b-2$ in $F$, so \eqref{stab:degree-hypotheses} holds.
Use subscripts $F$ for degrees, sets and deficits in $F$. Put
$\sigma_F=\sum_{v\in L_F}(\delta_{F,v}-1)$. This measures how
much of the deficit remains after assigning one unit to each
low vertex. Lemma~\ref{stab:sigma-dichotomy} separates two cases.
If $\sigma_F$ is small, we delete one more vertex to obtain a
system of neighbourhoods that determines the plane. If it is
large, there are already enough full vertices once we take
account of the unchanged degrees.

\paragraph{Small excess deficit.}
Suppose $\sigma_F<4(b+1)$. Counting full vertices gives
\[
 |H_F|\ge |H|-|I|\ge n-2q-2W-|I|\ge q^2-q-301C
\]
because $|L|\le D+W$ and $|T|\le W$.
By Proposition~\ref{stab:deletions} some
vertex $v$ has at most one full-degree neighbour in $F$.
After deleting $v$, at least $q^2-q-303C$ full-degree vertices
remain. All of them avoided $v$ in $F$, since $\Delta(F)\le q+1$.
Apply Lemma~\ref{stab:reinsert} with $t=303C$ and $k=303C+2$.
Indeed $k+1\le512C$ gives $q\ge16(k+1)^4$, and
\[
 q-b-3>k(k-1),\qquad q-b-2>k
\]
by $b+1\le2^{14}C^2$ and \eqref{sp:range}.
Thus $F$ has a polarity host.

\paragraph{Large excess deficit.}
Otherwise Lemma~\ref{stab:sigma-dichotomy} gives
$|L_F|\le q+4b$. We improve this to $|L_F|\le q+490C$.
This improvement matters because $b$ can have order $C^2$.
Write $\ell_i$ for the number of vertices outside $I$ with
deficit $i$ in $G$ and hence in $F$. Then
\begin{equation}
 \ell_1+2\ell_2\le D+W\le2q+43C,\qquad \ell_1\le q+4b .
 \label{sp:unchanged}
\end{equation}
Let $Z$ be the good vertices of $G$ outside $I\cup N_G(I)$,
where $N_G(I)=\bigcup_{v\in I}N_G(v)$. Since
$\sum_{v\in I}d_G(v)\le(q+1)|I|+W$,
\[
 |Z|\ge n-15Cq-(q+2)|I|-W\ge q^2-231Cq.
\]
Every member of $Z$ is still good in $F$, and all its neighbours
have unchanged degrees. By Lemma~\ref{stab:exceptional-capacity},
its partner in $F$ lies in $L_F$. Let $X_F$ be the image of all good vertices under the
partner map in $F$. Each vertex in $Z$ with two low neighbours
determines a pair of unchanged unit-deficit vertices, one in $X_F$
and one outside it. As in the proof of that lemma these pairs
are distinct. If $j$ of the $\ell_1$ unchanged vertices belong
to $X_F$, there are at most $j(\ell_1-j)\le\ell_1^2/4$ pairs.
A sole low neighbour has deficit two and serves at most $q-1$
good vertices. Thus
\begin{equation}
 q^2-231Cq\le |Z|\le q\ell_2+\ell_1^2/4.
 \label{sp:capacity}
\end{equation}
Set $d=q-\ell_2$. First use both inequalities in
\eqref{sp:unchanged} to get $\ell_1^2\le(q+4b)(2d+43C)$.
Substitution in \eqref{sp:capacity} yields
\[
 (q-4b)d\le462Cq+(q+4b)43C/2.
\]
Since $q\ge1024b$, we have $d\le500C$. Now
$\ell_1\le1043C$, so $\ell_1^2/4\le Cq$.
A second application of \eqref{sp:capacity} gives $d\le232C$.
The sum of positive deficits in $G$ is $D+W$, hence
\[
 |L_F|\le |I|+D+W-\ell_2\le q+490C.
\]
We may now apply Theorem~\ref{inc:intrinsic-many-full-recognition}
directly to $F$ with $s=1$ and $t=490C$. Here too $s+t+1\le512C$.

In either case $F\subseteq P-p$ and $e(P)\ge M-b$.
Since $q>4b^2$, Lemma~\ref{stab:orthogonal-host} shows that the
polarity is orthogonal. The bound on the number of edges outside
$P-p$ follows from \eqref{sp:changed}.
\end{proof}

\subsection{The unique minimum transversal}

\begin{theorem}[Graphs with few four-cycles]
\label{thm:few}
Under \eqref{sp:range}, $G$ has a unique minimum four-cycle edge
transversal $D_0$. Its size $a$ and the number of four-cycles satisfy
\begin{equation}
 r\le a\le C,\qquad
 Q\ge a(q-1-a+r)=r(q-1)+(a-r)(q-1-a).
 \label{eq:gap}
\end{equation}
The graph $G-D_0$ has a unique polarity host $P$, which is
orthogonal, and $D_0=E(G)\setminus E(P-p)$.
\end{theorem}

\begin{proof}
Take $P,p$ from Proposition~\ref{sp:recovery}. Set $K=P-p$,
$D_0=E(G)\setminus E(K)$ and $a=|D_0|$. Then
$r\le a\le2^{14}C^2$ and Theorem~\ref{thm:linear-edit-range}
gives the lower bound in \eqref{eq:gap}. Since $q>2^{15}C^2$,
$x\mapsto x(q-1-x+r)$ is increasing on $[0,2^{14}C^2]$.
If $a\ge C+1$, then
\[
 Q\ge(C+1)(q-C-1)>Cq,
\]
since $q>(C+1)^2$. Thus $a\le C$.

The set $D_0$ is a transversal. Each of its edges belongs to at
least $q-1-a+r>C$ cycles with all three other edges in $G-D_0$.
For a fixed edge these triples are pairwise edge-disjoint by
Proposition~\ref{prop:polarity-price}. A transversal of size at most
$C$ must therefore contain every edge of $D_0$. This proves
uniqueness and minimality. Proposition~\ref{prop:recover-host}
with $b=a-r$ makes $P$ unique.
\end{proof}

\section{Sharpness and equality}
\label{sec:exact}

The lower bound in \eqref{eq:gap} counts each external edge
separately. To attain it we must arrange for every missing old
edge to destroy one path for each added edge, while preventing
four-cycles that use several added edges. The next construction uses a star at an absolute point.

\subsection{Prescribing the size of a minimum transversal}

\begin{proof}[Proof of Theorem~\ref{intro:transversal}]
The lower bound and uniqueness follow from Theorem~\ref{thm:few}.
For sharpness take the classical polarity graph $P=H_q$ of
Proposition~\ref{prop:upper-construction} and delete an absolute
point $p$. Choose another absolute point $x$ and let $c$ be the
nucleus. Add the edges $xy_i$ to $a$ distinct points
$y_i\in N_P(p)\setminus\{c\}$, and delete $a-r$ distinct edges
$xw_j$ with $w_j\in N_P(x)\setminus\{c\}$. Both sets of choices
have size $q-1$ and they are disjoint, since $p,x$ have only
$c$ as a common neighbour.

Before the deletions, each $xy_i$ closes $q-1$ old paths.
Indeed, it closes $q$ in $P$ by \eqref{eq:polarity-edge-count},
one of which is $x,c,p,y_i$. Each deletion $xw_j$ destroys
exactly one of the remaining paths for each $i$. The nonabsolute
points $w_j,y_i$ have exactly one common neighbour by
\eqref{eq:polarity-codegrees}, and it cannot be $p$.
The paths lost for distinct $j$ have distinct first edges.
No four-cycle can use two new edges, since two distinct $y_i$ lost
their only common neighbour when $p$ was deleted and thus have
only $x$ in common after the additions. We obtain exactly
$a(q-1-a+r)$ cycles. The $q-1-a+r>C$ paths for each new edge
are pairwise edge-disjoint, so the new edges form the unique
minimum transversal.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
First suppose $e(G)=m_0+r$. If $Q>rq$, then $Q>r(q-1)$.
Otherwise take $C=r$ in Theorem~\ref{thm:few}. Then $a=r$,
so $Q\ge r(q-1)$. Moreover $G-D_0$ has $m_0$ edges, and the
host $P$ must satisfy $G-D_0=P-p$ with $p$ absolute, since
$e(P)\le M$ and $d_P(p)\ge q$.
For more than $m_0+r$ edges, take a spanning subgraph with exactly
that many. Equality is impossible in this case, since we can first
delete an edge of a four-cycle, strictly reducing the count.

Conversely, given an orthogonal polarity of order $q$, delete an
absolute point $p$ and add a matching of $r$ edges on the $q$
remaining absolute points. This is possible since $2r\le q$.
By Proposition~\ref{prop:polarity-price} and independence of the
absolute points, each added edge creates exactly $q-1$ cycles
using no other new edge. A four-cycle with two matching edges
would require old edges between absolute points. Thus the bound
is attained. For powers of two the classical polarity in
Proposition~\ref{prop:upper-construction} exists, and
$\ex(n,C_4)=m_0$ gives the stated formula for $h(n)$.
\end{proof}

\begin{corollary}[Graphs containing no extremal core]
\label{cor:gap}
Let $r\ge1$ be an integer and let $q\ge2^{40}(r+1)^4$ be even.
If $G$ has $n$ vertices and $m_0+r$ edges and contains no
extremal core, then $Q\ge(r+1)(q-2)$. For powers of two the
bound is attained.
\end{corollary}

\begin{proof}
A transversal of size $r$ would leave an extremal core.
If $Q<(r+1)(q-2)$, Theorem~\ref{intro:transversal} with $C=r+1$
therefore gives $a=r+1$ and $Q\ge(r+1)(q-2)$, a contradiction.
The construction in its proof with $a=r+1$ attains this count.
\end{proof}

\subsection{Which added edges attain equality?}
\label{sec:equality}

Fix an orthogonal polarity graph $P$ of even order $q\ge4$.
Write $\mathcal A$ for its line of absolute points and $c$ for the
nucleus, so $N_P(c)=\mathcal A$. Delete $p\in\mathcal A$, put
$K=P-p$, and partition $V(K)\setminus\{c\}$ into
\[
 X=\mathcal A\setminus\{p\},\qquad
 Y=N_P(p)\setminus\{c\},\qquad
 W=V(P)\setminus(\mathcal A\cup N_P(p)).
\]
The set $X\cup Y$ is independent in $K$. Indeed, no two members
of $Y$ can be adjacent since $p$ is absolute, and a vertex of
$Y$ has $p$ as its only absolute neighbour. For $w\in W$ let
$x(w)$ and $y(w)$ be its unique neighbours in $X$ and $Y$.
They exist because the polar line of $w$ meets $\mathcal A$
once and $w,p$ have exactly one common neighbour, different
from $c$.

\begin{theorem}[Equality configurations]
\label{thm:equality}
Let $D_0$ be a set of $r\ge1$ nonedges of $K$.
Then $\Nfour(K+D_0)=r(q-1)$ if and only if all the following
conditions hold.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item Each new edge joins two points of $X$, joins $X$ to $Y$,
or joins $c$ to $W$.
\item The new edges within $X$ form a matching. The new edges
from $X$ to $Y$ avoid the vertices of this matching and have
distinct endpoints in $Y$.
\item At most one new edge joins $c$ to $W$. If $cw$ is added,
the matching avoids $x(w)$ and the new edges from $X$ to $Y$
avoid $y(w)$.
\end{enumerate}
For $q\ge2^{40}r^4$ these describe every graph attaining equality
in Theorem~\ref{thm:main}. Whenever $r\le q-2$, the resulting
graph determines both the set of added edges and the labelled
polarity host of the remaining graph.
\end{theorem}

\begin{proof}
By Proposition~\ref{prop:polarity-price} each new edge contributes
at least $q-1$ cycles using no other new edge. Equality requires
exactly $q-1$ for each, and no four-cycle using two or more new edges.

\paragraph{A single edge.}
In $P$ the count for a nonedge $uv$ is $q+1-\alpha_u-\alpha_v-
\alpha_z$, where $z$ is the common neighbour. Removing the absolute
point $p$ destroys at most one path, and none if $z=p$. A count
of $q-1$ before deletion occurs exactly for two absolute endpoints,
which gives the first type. A count of $q$ occurs either with one
absolute endpoint or with $z$ absolute and both endpoints
nonabsolute. In the first case the other endpoint must neighbour
$p$ to lose a path, so it lies in $Y$ since $c$ is adjacent to
all of $X$. Conversely every such pair loses one path through $p$
and $c$. In the second case $z\ne p$ is necessary. An endpoint
adjacent to $p$ is also adjacent to $z$, hence is $c$. The other
endpoint then lies in $W$. Conversely, for $cw$ with $w\in W$ the
path through $p,y(w)$ is lost. This proves precisely condition
\textup{(i)}.

\paragraph{Two or more new edges.}
Two incident new edges lie on a four-cycle with two old edges exactly
when their other endpoints have a common neighbour in $K$.
For distinct points in $X$ this neighbour is $c$. For a pair in
$X\times Y$ it is their unique common neighbour in $P$, which
survives. For two points in $Y$ it was $p$ and has been deleted.
Two points in $W$ have a common neighbour even when adjacent,
by \eqref{eq:polarity-codegrees}, and it survives. In all cases
with a common neighbour it differs from the shared endpoint of
the new edges, since both added pairs were nonedges.
This proves \textup{(ii)} and the first part of \textup{(iii)}.

Two disjoint new edges inside $X\cup Y$ cannot be opposite on
a four-cycle with two old edges, by independence. The edge $cw$ can
be opposite an edge within $X$ exactly when that edge meets
$x(w)$, and opposite an edge from $X$ to $Y$ exactly when its
$Y$-endpoint is $y(w)$. This gives the rest of \textup{(iii)}.
Under these conditions the added edges form a disjoint union of
stars and single edges. They contain neither a path of length
three nor a four-cycle. This proves sufficiency as well.
The proof of Theorem~\ref{thm:main} shows that all minimizers
attaining the stated bound have this form when $q\ge2^{40}r^4$.
For $r\le q-2$, each added edge has $q-1>r$ supporting paths
with pairwise disjoint edge sets in $K$. Any transversal of size
$r$ must therefore contain that edge. This recovers all added
edges and hence $K$. Proposition~\ref{prop:recover-host} with
$b=0$ then recovers $P$.
\end{proof}

The uniqueness range is sharp. For $x\in X$ add all $q-1$
edges from $x$ to $Y$. Interchanging the labels $p,x$ in $P$
gives a second polarity graph. After deleting $p$ from this
second graph, adding the edges from $x$ to the original
$N_P(x)\setminus\{c\}$ gives the same graph. In both descriptions
the neighbours of $x$ are $N_P(x)\cup N_P(p)$, and all edges
avoiding $x$ agree.

For $r=1$ there are
$\binom q2+q(q-1)+q(q-1)=5q(q-1)/2$
nonedges attaining equality for each fixed $K$.

\begin{corollary}[Maximum number of additions to a fixed graph]
\label{cor:max-add}
For every such $K$, the exact minimum over sets of $r$ added
edges is $r(q-1)$ for $1\le r\le 3q/2-2$. Beyond this range
every set of $r$ added edges gives strictly more four-cycles.
\end{corollary}

\begin{proof}
Join a fixed point of $X$ to all of $Y$ and add a matching of
size $q/2-1$ on the remaining points of $X$. Every subset of
these $3q/2-2$ edges satisfies Theorem~\ref{thm:equality}.
Conversely, in any equality case with an edge from $X$ to $Y$,
the matching has size at most $q/2-1$. The remaining new edges
number at most $q-1$, since the use of $cw$ excludes $y(w)$.
If there is no edge from $X$ to $Y$, there are at most $q/2$
new edges in total, since $cw$ excludes $x(w)$ from the matching.
The lower bound follows by counting cycles with a single new edge.
\end{proof}

\section{Degree bounds for near-extremal cores}
\label{struct:global-degree-cap-section}

We derive the degree restrictions for a core at edge deficit $b$.
We first bound individual deficits. Neighbourhood counts then leave at most one vertex of degree $q+2$.
The incidence-completion theorem in
Appendix~\ref{inc:general-incidence-section} excludes that last vertex
when $q\ge16(2b+6)^4$.

We use the notation of Section~\ref{sec:counting} and the parameters
in \eqref{eq:parameters}. For a $C_4$-free graph on $n$ vertices,
\begin{equation}
 u_v=q\delta_v-1+a_v.
 \label{struct:local-identity}
\end{equation}
When $q$ is even and $d(v)=q+1$, neighbourhood parity gives
$u_v\ge1$ and hence $a_v\ge2$.

\subsection{Deficit concentration below the extremal bound}

The following estimate permits vertices of degree $q+2$ and does
not require an embedding into a polarity graph.

\begin{lemma}[Deficit concentration]
\label{lem:core-concentration}
Let $q\ge2$ be even, and let $F$ be a $C_4$-free graph on $q^2+q$
vertices with $\Delta(F)\le q+2$.  Put
$T=\{v:d_F(v)=q+2\}$ and $h=|T|$.
For a nonempty set $Z\subseteq L$, write
\[
 k=|Z|,\qquad
 W=\sum_{z\in Z}\delta_z,\qquad
 R=\sum_{v\in L\setminus Z}\delta_v,\qquad
 \chi_R=\sum_{v\in L\setminus Z}\delta_v(\delta_v-1).
\]
Then
\begin{align}
 (q+k+2)(W-R)+\chi_R
 &\le -2q^2+(k^2+2k-2)q+2k(k+2)
       +(k+2)h+e_F(Z,T) \notag\\
 &\le -2q^2+(k^2+2k-2)q+2k(k+2)+2(k+1)h.
 \label{eq:core-concentration}
\end{align}
\end{lemma}

\begin{proof}
Set
\[
 B=L\cup T\cup\bigcup_{z\in Z}N_F(z),
 \qquad X=V(F)\setminus B.
\]
Every vertex of $X$ has degree $q+1$ and has no neighbour in $Z$.
The graph induced by a neighbourhood in a $C_4$-free graph is a
matching together with isolated vertices.  Since $q+1$ is odd,
each $v\in X$ has an uncovered partner in $N_F(v)$, and this
partner does not belong to $Z$.  Thus
\[
 |\{z\in Z:N_F(v)\cap N_F(z)=\varnothing\}|
 \le u_v-1=a_v-2.
\]
On summing over $X$, the positive-deficit contributions come only
from $L\setminus Z$.  Discarding the negative contributions from
$T$ gives
\[
 \sum_{v\in X}(a_v-2)
 \le \sum_{w\in L\setminus Z}\delta_wd_F(w)-2|X|
 =qR-\chi_R-2|X|.
\]
For each $z\in Z$, at most $|B|-1$ uncovered partners lie in $B$.
Also $a_z\ge-d_T(z)$.  Hence
\[
 -k+qW-e_F(Z,T)
 \le\sum_{z\in Z}u_z
 \le qR-\chi_R-2|X|+k(|B|-1).
\]
Using $|X|=n-|B|$, we obtain
\begin{equation}
 q(W-R)+\chi_R+2n\le(k+2)|B|+e_F(Z,T).
 \label{eq:core-concentration-intermediate}
\end{equation}
Every positive deficit is an integer, so
\[
 |B|\le |L|+h+\sum_{z\in Z}d_F(z)
 \le k+R+h+k(q+1)-W
 =kq+2k+h-(W-R).
\]
Substitution in \eqref{eq:core-concentration-intermediate}, together
with $n=q^2+q$, proves the first inequality in
\eqref{eq:core-concentration}.  The second follows from
$e_F(Z,T)\le kh$.
\end{proof}

\begin{corollary}[An individual deficit bound]
\label{cor:core-individual-deficit}
Under the hypotheses of Lemma~\ref{lem:core-concentration}, suppose
$e(F)=m_0-b$, where $b\ge0$.  Every $z\in L$ satisfies
\begin{equation}
 2\delta_z\le 2b+h+7+\frac{4h-15}{q+3}.
 \label{eq:core-individual-deficit}
\end{equation}
In particular, if $e(F)=m_0$ and $\Delta(F)\le q+1$, then
$d_F(v)\ge q-2$ for every vertex.  For even $q\le10$, the latter
bound improves to $d_F(v)\ge q-1$.
\end{corollary}

\begin{proof}
The degree sum gives
\[
 \sum_v\delta_v=2q+2b,\qquad
 \sum_{v\in L}\delta_v=2q+2b+h.
\]
Take $Z=\{z\}$ in Lemma~\ref{lem:core-concentration}.
Then $W-R=2\delta_z-2q-2b-h$.  After discarding $\chi_R\ge0$,
we obtain
\[
 (q+3)(2\delta_z-2q-2b-h)\le-2q^2+q+6+4h.
\]
The identity
$-2q^2+q+6=(-2q+7)(q+3)-15$ yields
\eqref{eq:core-individual-deficit}.
When $b=h=0$, its right side is strictly less than $7$, so
the integer $\delta_z$ is at most three.  For $q\le10$ the
right side is strictly less than $6$, giving $\delta_z\le2$.
\end{proof}

\subsection{Paths outside one or two neighbourhoods}
\label{sec:jensen}

We use the following form of the neighbourhood-complement argument
of Firke et al.~\cite[Lemma~1]{FirkeEtAl2013}.

\begin{lemma}
\label{lem:neighbourhood-complement}
Let $G$ be a graph on $\nu\ge3$ vertices with $m$ edges and
$Q$ four-cycles.  If a vertex $u$ has degree $D$, put
\[
 s=2m-D-(\nu-1)-Q.
\]
If $s/(\nu-1)\ge1/2$, then
\begin{equation}
 (\nu-1)\binom{s/(\nu-1)}2
 \le\binom{\nu-D}{2}+2Q.
 \label{eq:neighbourhood-complement}
\end{equation}
Here $\binom{x}{2}=x(x-1)/2$ for real $x$.
\end{lemma}

\begin{proof}
Set $S=N(u)$ and $B=V(G)\setminus S$.
For $v\ne u$, put
\[
 p_v=|N(v)\cap S|=c_{uv},\qquad
 b_v=|N(v)\cap B|=d(v)-p_v.
\]
Counting four-cycles containing $u$ gives
$\sum_{v\ne u}\binom{p_v}{2}=Q_u\le Q$.
Consequently
\[
 \sum_{v\ne u}p_v
 \le(\nu-1)+\sum_{v\ne u}(p_v-1)_+
 \le(\nu-1)+Q,
\]
and $\sum_{v\ne u}b_v\ge s$.

Since $N(u)\cap B=\varnothing$, the number of two-edge paths
with endpoints in $B$ is
\[
 \sum_{v\ne u}\binom{b_v}{2}
 =\sum_{\{x,y\}\subseteq B}c_{xy}.
\]
It is at most
\begin{align*}
 \binom{|B|}{2}
 +\sum_{\{x,y\}\subseteq B}(c_{xy}-1)_+
 &\le\binom{|B|}{2}
 +\sum_{\{x,y\}\subseteq V(G)}\binom{c_{xy}}2\\
 &=\binom{\nu-D}{2}+2Q.
\end{align*}
Jensen's inequality, together with the monotonicity of
$x(x-1)/2$ on $[1/2,\infty)$, bounds the same number below by
$(\nu-1)\binom{s/(\nu-1)}2$.
\end{proof}

The next estimate applies both below $m_0$, where we use it to
control degrees, and at $m_0+1$, where we count four-cycles in
Section~\ref{sup:multiple-section}. In a pair of
degree-$q+2$ vertices, a large codegree has two effects. It changes
the size of the neighbourhood union, and the cycles with that pair
as opposite vertices reduce the excess available at other pairs.

\begin{lemma}[Two neighbourhoods]
\label{sup:two-neighbourhood-jensen}
Let $q\ge8$, and let $G$ have $n$ vertices, $m\ge m_0-q/16$
edges and $Q\le q/4$ four-cycles. For distinct vertices $u,v$
of degree $q+2$, put
\[
 C=N(u)\cap N(v),\qquad c=|C|,\qquad W=\sum_{x\in C}\delta_x,
\]
\[
 \xi=\varepsilon_u+\varepsilon_v-2(c-1)_+,\qquad
 \lambda=\xi+2(m_+-m),\qquad
 \Theta=(2-c)q+c+W+\lambda.
\]
Then
\begin{equation}
 0\le\xi\le2\left(Q-\binom c2\right),
 \label{sup:pair-cycle-budget}
\end{equation}
and
\begin{equation}
 \begin{split}
 (2q-3)W\ge{}&q^2+(5-3c)q-c^2+12c-24\\
 &-(2q-3)\lambda-4Q+\frac{\Theta^2}{n-2}.
 \end{split}
 \label{sup:common-deficit}
\end{equation}
\end{lemma}

\begin{proof}
Removing the contribution of $\{u,v\}$ from
\eqref{eq:cycle-codegrees} gives
\[
 0\le\varepsilon_u-(c-1)_+
 \le Q_u-\binom c2\le Q-\binom c2.
\]
Adding the corresponding estimate at $v$ proves
\eqref{sup:pair-cycle-budget}.

Let $S=N(u)\cup N(v)$ and $B=V(G)\setminus S$, so
$|B|=q^2-q-4+c$. For $w\ne u,v$, put $b_w=|N(w)\cap B|$.
By inclusion--exclusion,
\[
 b_w=d(w)-c_{uw}-c_{vw}+|N(w)\cap C|.
\]
The sum of $c_{uw}+c_{vw}$ over these $w$ is at most
$2(n-2)+\xi$. Each $x\in C$ has two neighbours among $u,v$.
Consequently
\begin{align*}
 \sum_{w\ne u,v}b_w
 &\ge 2m-2(q+2)-2(n-2)-\xi+\sum_{x\in C}(d(x)-2)\\
 &=(q-1)(n-2)-\Theta=:s.
\end{align*}
Here $s\ge q^3-5q-q/8-q/2>(q-2)(n-2)$, since $d(x)\ge2$
on $C$ and $\xi\le q/2$. No two-edge path with both endpoints
in $B$ has middle vertex $u$ or $v$. As in
Lemma~\ref{lem:neighbourhood-complement}, Jensen's inequality gives
\begin{equation}
 (n-2)\binom{s/(n-2)}2
 \le\sum_{w\ne u,v}\binom{b_w}2
 \le\binom{q^2-q-4+c}{2}+2Q.
 \label{sup:two-path-jensen}
\end{equation}
Expanding twice the difference of the outer expressions gives
\eqref{sup:common-deficit}.
\end{proof}

\subsection{At most one high vertex in a linear edge window}

\begin{lemma}[A near-extremal maximum-degree bound]
\label{struct:maximum-degree-two}
Let $q\ge8$ be an integer and $0\le b\le q/16$.
If $F$ is $C_4$-free with $n$ vertices and $m_0-b$ edges, then
$\Delta(F)\le q+2$.
\end{lemma}

\begin{proof}
Suppose a vertex has degree $D\ge q+3$, and put $a=n-1$ and
$m=m_0-b$.  Applying Lemma~\ref{lem:neighbourhood-complement} with $Q=0$ gives
\begin{equation}
 a\binom{(2m-D-a)/a}{2}\le\binom{n-D}{2}.
 \label{struct:single-neighbourhood-jensen}
\end{equation}
The lemma applies since, for
$D\le n-1$, the argument's numerator is at least
\[
 2m-2(n-1)=q^3-3q+2-2b
          >(q-2)(n-1),
\]
because the difference is $q^2-2b>0$.

Let $J(D)$ be the left side of
\eqref{struct:single-neighbourhood-jensen} minus its right side.
It is concave as a function of $D$, since its quadratic coefficient
is $1/(2a)-1/2<0$.
At the first endpoint, direct expansion gives
\[
 2J(q+3)=q^2-(4b+1)q+2b-10
          +\frac{4(q+b+1)^2}{q^2+q-1}>0.
\]
Indeed, its polynomial part is at least
$3q^2/4-q-10>0$.
At $D=n-1$, the right side of
\eqref{struct:single-neighbourhood-jensen} is zero, while its left
side is positive.  Concavity makes $J$ positive on the entire
interval, a contradiction.
\end{proof}

\begin{lemma}[Two high vertices force a large common deficit]
\label{struct:high-common-deficit}
Let $q\ge8$ and $0\le b\le q/16$, and let $F$ be as in
Lemma~\ref{struct:maximum-degree-two}.
Any two vertices of degree $q+2$ have exactly one common neighbour
$z$, and
\begin{equation}
 \delta_z\ge\frac{3q}{8}-1.
 \label{struct:high-overlap-lower}
\end{equation}
\end{lemma}

\begin{proof}
Apply Lemma~\ref{sup:two-neighbourhood-jensen} to the two
vertices, with $m=m_0-b$, $Q=0$, $\xi=0$ and $\lambda=2b+2$.
Since $F$ is $C_4$-free, their codegree $c$ is zero or one.
For $c=0$ we would have $W=0$, whereas the right side of
\eqref{sup:common-deficit} is at least
\[
 q^2+(1-4b)q+6b-18\ge3q^2/4+q-18>0.
\]
Thus $c=1$. For the unique common neighbour $z$ write $w=\delta_z$.
Now \eqref{sup:common-deficit} becomes
\begin{equation}
 (2q-3)w\ge q^2-(4b+2)q+6b-7
       +\frac{(q+3+2b+w)^2}{n-2}.
 \label{struct:exact-high-overlap}
\end{equation}
For $q\ge8$ and $b\le q/16$, the polynomial on the right is
at least $3q^2/4-13q/8-7$.
Subtracting $(2q-3)(3q/8-1)$ from this lower bound gives
$3q/2-10>0$.
Discarding the square term proves \eqref{struct:high-overlap-lower}.
\end{proof}

\begin{lemma}[Signed deficit-square budget]
\label{struct:signed-square-budget}
Let $q$ be even and suppose $F$ is $C_4$-free with $n$ vertices,
$m_0-b$ edges, and maximum degree at most $q+2$.
Let $T,H,L$ be the vertices of degree $q+2$, degree $q+1$, and
degree at most $q$, respectively.  Put $h=|T|$ and
$\alpha=\sum_{v\in L}\delta_v^2$.
Then
\begin{equation}
 \sum_{v\in L}\delta_v=2q+2b+h,
 \qquad
 \alpha\le 2bq+6b+4q+4h.
 \label{struct:signed-square-bound}
\end{equation}
\end{lemma}

\begin{proof}
Let $D=\sum_v\delta_v=2q+2b$ and $k_v=|N(v)\cap T|$.
Equation~\eqref{struct:local-identity} gives
$u_v\ge q\delta_v-1-k_v$ on $L$.
On $H$, neighbourhood parity gives $u_v\ge1\ge1-k_v$.
On $T$, use $u_v\ge0\ge-k_v$.
Since $\sum_vk_v=(q+2)h$, summation gives
\[
 \sum_vu_v\ge qD-n+2|H|-h.
\]
On the other hand, summing the exact local identity gives
\[
 \sum_vu_v=(2q+1)D-n-(\alpha+h),
\]
because
$\sum_va_v=\sum_v\delta_vd(v)=(q+1)D-\sum_v\delta_v^2$.
Comparison yields $\alpha\le(q+1)D-2|H|$.
Finally $|H|=n-h-|L|$ and
$|L|\le\sum_L\delta_v=D+h$, so
\[
 \alpha\le(q+3)D-2n+4h=2bq+6b+4q+4h.
\]
The first identity in \eqref{struct:signed-square-bound} follows
directly from the negative deficit $-1$ at each member of $T$.
\end{proof}

\begin{theorem}[One-edge degree reduction in a linear window]
\label{struct:at-most-one-high}
Let $q\ge2048$ be even, and let $0\le b\le q/16$ be an integer.
If $F$ is $C_4$-free with $n$ vertices and $m_0-b$ edges, then
\[
 \Delta(F)\le q+2,
 \qquad |\{v:d(v)=q+2\}|\le1.
\]
In particular, deleting at most one edge gives a spanning
$C_4$-free graph of maximum degree at most $q+1$ and with at least
$m_0-b-1$ edges.  Every vertex of $F$ has degree at least $q-b-2$.
\end{theorem}

\begin{proof}
The maximum-degree assertion is
Lemma~\ref{struct:maximum-degree-two}.
Suppose $h\ge2$.  Since $q\ge24$, every pair of high vertices
has its unique common neighbour in
$L_*:=\{v:\delta_v\ge q/3\}$.
The positive deficit sum bounds
$|L_*|\le3(2q+2b+h)/q$.
Every vertex of $L_*$ has degree at most $2q/3+1\le q$, so it
serves as the common neighbour of at most $q^2/2$ high pairs.
Therefore
\[
 \binom h2\le\frac32q(2q+2b+h)
             \le\frac{51}{16}q^2+\frac32hq.
\]
It follows that $h<5q$. At $h=5q$ the left side minus the final
right side is $29q^2/16-5q/2>0$, and that difference increases
for $h\ge5q$.
Lemma~\ref{struct:signed-square-budget} consequently gives
\[
 \alpha<\frac18q^2+\frac{195}{8}q.
\]
Choose any high pair and its common neighbour $z$.
Equation~\eqref{struct:high-overlap-lower} gives
\[
 \alpha\ge\delta_z^2\ge
       \left(\frac{3q}{8}-1\right)^2.
\]
The last lower bound minus the preceding strict upper bound is
\[
 \frac{q^2}{64}-\frac{201q}{8}+1>0
 \qquad(q\ge2048),
\]
a contradiction.

The edge-deletion assertion is immediate.
For the minimum degree, Corollary~\ref{cor:core-individual-deficit} gives
\[
 2\delta_v\le 2b+h+7+\frac{4h-15}{q+3}.
\]
Since $h\le1$, this is strictly less than $2b+8$.
The integer $\delta_v$ is therefore at most $b+3$.
\end{proof}

\subsection{Excluding the last high vertex}

\begin{theorem}[Automatic degree cap]
\label{struct:automatic-fixed-deficit-cap}
Let $b\ge0$ be an integer and suppose $q$ is even with
\begin{equation}
 q\ge16(2b+6)^4.
 \label{struct:explicit-degree-threshold}
\end{equation}
If $F$ is $C_4$-free with $q^2+q$ vertices and $m_0-b$ edges, then
\begin{equation}
 \Delta(F)\le q+1.
 \label{struct:automatic-cap}
\end{equation}
\end{theorem}

\begin{proof}
The bound \eqref{struct:explicit-degree-threshold} implies $q\ge2048$
and $b\le q/16$. By Theorem~\ref{struct:at-most-one-high}, only one
vertex can violate \eqref{struct:automatic-cap}, and then it has
degree $q+2$. Suppose such a vertex $y$ exists.
Let $H$ be the degree-$(q+1)$ vertices, $L$ the positive-deficit
vertices, and put
\[
 \sigma=\sum_{v\in L}(\delta_v-1),\qquad
 \tau=\sum_{v\in N(y)\cap L}(\delta_v-1),\qquad
 k=|N(y)\cap H|.
\]
The degree sum gives
\[
 \sum_{v\in L}\delta_v=2q+2b+1,\qquad
 |H|=q^2-q-2-2b+\sigma.
\]
Because $y$ is the only high vertex, its neighbourhood consists of
$k$ full vertices and $q+2-k$ low vertices.  Its local identity is
\begin{equation}
 u_y=-q-1+a_y
     =-q-1+(q+2-k+\tau)=1-k+\tau.
 \label{struct:single-high-low-service}
\end{equation}
Thus $k\le1+\tau\le1+\sigma$.

Delete $y$ and call the resulting graph $F_0$.
It has $N-2$ vertices.  Every full vertex outside $N(y)$ remains
of degree $q+1$, so $F_0$ has at least
\begin{equation}
 |H|-k\ge q^2-q-3-2b
       =N-2(q+1)+\binom22-(2b+3)
 \label{struct:clean-full-count}
\end{equation}
full-degree vertices.
Choose a set $C$ of exactly $q^2-q-3-2b$ such vertices.

Take $C$ as the point set and
\[
 S_v=N_{F_0}(v)\cap C\qquad(v\in V(F_0))
\]
as the indexed lines. Every point lies on exactly $q+1$ lines,
and distinct indexed lines meet in at most one point by
$C_4$-freeness. The parameters of
Theorem~\ref{inc:fixed-parameter-completion} are
\begin{equation}
 s=2,\qquad t=2b+3,\qquad K=s+t=2b+5.
 \label{struct:completion-parameters}
\end{equation}
Thus \eqref{struct:explicit-degree-threshold} gives precisely the
required lower bound $q\ge16(K+1)^4$. The theorem supplies a
projective plane of order $q$ and distinct lines $\ell_v$ with
$\ell_v\cap C=S_v$. Each $\ell_v$ contains at most $K$ points
outside $C$, by Lemma~\ref{inc:general-packing}.

Now take the $q+2$ distinct indexed lines
\[
 \mathcal F=\{\ell_v:v\in N_F(y)\}.
\]
They intersect pairwise outside $C$.
Indeed, a point $x\in C$ on both $\ell_v$ and $\ell_w$ would
give the four-cycle $y,v,x,w$ in $F$.
Since $q+1>K(K-1)$, Lemma~\ref{struct:bounded-pencil} forces all
$q+2$ lines to be concurrent.
But a point of a plane of order $q$ lies on exactly $q+1$ lines.
The contradiction proves the theorem.
\end{proof}

\section{Polarity stability at a prescribed edge deficit}
\label{stab:section}

We prove Theorem~\ref{stab:main}. Put $B=b+1$.
With the degree bounds from Section~\ref{struct:global-degree-cap-section},
the excess deficit has two possible ranges. In one range there are
enough full-degree vertices to complete the incidence structure
directly. In the other, a second moment and a local estimate on
neighbourhoods identify one vertex whose deletion permits completion.

\subsection{A dichotomy for the total excess deficit}

In this and the next subsection let $b\ge0$ be an integer and let
$F$ be a $C_4$-free graph satisfying
\begin{equation}
 \begin{gathered}
 q\text{ even},\quad q\ge100B^2,\quad |V(F)|=N-1,\\
 e(F)=m_0-b,\qquad q-b-2\le d_F(v)\le q+1.
 \end{gathered}
 \label{stab:degree-hypotheses}
\end{equation}
Set
\[
 \begin{gathered}
 \delta_v=q+1-d_F(v),\quad
 H=\{v:\delta_v=0\},\quad L=\{v:\delta_v>0\},\\
 r_v=|N_F(v)\cap L|,\qquad
 a_v=\sum_{w\in N_F(v)}\delta_w.
 \end{gathered}
\]
Write $u_v$ for the number of other vertices having no common neighbour
with $v$, and $u_{HH}$ for the number of uncovered unordered pairs
inside $H$.  Define
\[
 \sigma=\sum_{v\in L}(\delta_v-1),\quad
 \chi=\sum_{v\in L}\delta_v(\delta_v-1),\quad
 \Omega=\sum_{v\in L}\delta_vr_v,\quad
 \eta=\sum_{v\in H}(a_v-2).
\]
The degree sum, the local two-path identity, and weighted counting
between $L$ and $H$ give
\begin{align}
 \sum_{L}\delta_v&=2q+2b,&
 |L|&=2q+2b-\sigma,&
 |H|&=q^2-q-2b+\sigma,\label{stab:sizes}\\
 u_v&=q\delta_v-1+a_v,\label{stab:local}\\
 \eta+\chi+2\sigma+\Omega&=2Bq+4b.
 \label{stab:budget}
\end{align}
Indeed, $\sum_Ha_v=q(2q+2b)-\chi-\Omega$, and subtracting
$2|H|$ proves the budget.  The neighbourhood of each full vertex $v$ has odd order and induces
a matching together with isolated vertices. At least one neighbour is
uncovered from $v$, so $a_v\ge2$.  In particular all terms
on the left side of \eqref{stab:budget} are nonnegative.

A full vertex is good if $a_v=2$ and bad otherwise.  A good vertex
has exactly one uncovered partner $f(v)$, and $vf(v)$ is an edge.
For good vertices $v,w$, the common-neighbour matrix identity yields
\begin{equation}
 A_{v,f(w)}=A_{f(v),w}.
 \label{stab:good-commutator}
\end{equation}
This is the special case of \eqref{eq:good-commutator} in which
all codegrees of distinct vertices are at most one.

\begin{lemma}[A local weighted count]
\label{stab:local-weight}
For each $h\in H$, let $U(h)$ be its set of uncovered partners.
Then
\begin{equation}
 \sum_{y\in N_F(h)}a_y
 =2q+2b-\sum_{z\in U(h)}\delta_z\le2q+2b.
 \label{stab:local-weight-identity}
\end{equation}
For each $v\in V(F)$,
\begin{equation}
 d_H(v)\left(\frac{a_v}{2}-b\right)\le |L|.
 \label{stab:disjoint-low-neighbours}
\end{equation}
\end{lemma}

\begin{proof}
The left side of \eqref{stab:local-weight-identity} is the $h$-entry
of $A^2\delta$. The diagonal term vanishes because $\delta_h=0$.
Each other vertex contributes its deficit exactly once unless it
is uncovered from $h$, proving the identity.
If $v$ is adjacent to $h\in H$, the other neighbours of $h$ include
$q-r_h+\mathbf1_L(v)$ full-degree vertices. Each contributes at
least two to the sum. Thus
\[
 |N_F(h)\cap(L\setminus\{v\})|
 =r_h-\mathbf1_L(v)\ge a_v/2-b.
\]
As $h$ ranges over the full-degree neighbours of $v$, these sets
are pairwise disjoint, for any intersection would give a second
common neighbour besides $v$. Summing proves
\eqref{stab:disjoint-low-neighbours}.
\end{proof}

\begin{lemma}[The partners of good vertices]
\label{stab:exceptional-capacity}
Every good vertex has its partner in $L$. If $G_0$ is the set of
good vertices and $p=|H\setminus G_0|$, then
\begin{equation}
 p\le\eta,\qquad u_{HH}\le\eta.
 \label{stab:exceptional-bounds}
\end{equation}
If $t=|\{v:\delta_v=2\}|$ and
$A_*=\sum_{\delta_v\ge3}\delta_v$, then
\begin{equation}
 |G_0|\le(q+b-t-A_*/2)^2+t(q-1).
 \label{stab:support-capacity}
\end{equation}
\end{lemma}

\begin{proof}
Suppose $x$ is good and $f(x)=z\in H$. Write $s_z=a_z-2$.
Since $x$ has at most two low neighbours, \eqref{stab:local-weight-identity}
at $x$ gives $2(q-1)+s_z\le2q+2b$, hence $s_z\le2b+2$.
Every good neighbour $v$ of $z$ has $f(v)=z$. Indeed, if
$v\ne x$ and $f(v)\ne z$, \eqref{stab:good-commutator} gives
$xf(v)\in E(F)$, producing the four-cycle $x,z,v,f(v)$.
In particular $z$ has at most $u_z=s_z+1$ good neighbours.
At least $q+1-a_z=q-1-s_z$ of its neighbours are full.
Applying \eqref{stab:local-weight-identity} at $z$ now gives
\[
 2q+2b\ge3(q-1-s_z)-(s_z+1)\ge3q-8b-12,
\]
contrary to $q\ge100B^2$.
Each bad vertex contributes at least one to $\eta$, and both
endpoints of every uncovered pair in $H$ are bad. Summing $u_z=a_z-1$
over the bad vertices gives $2u_{HH}\le\eta+p\le2\eta$ and proves
\eqref{stab:exceptional-bounds}.

Put $X=f(G_0)$.  A vertex $v\in G_0$ cannot have a second neighbour
in $X$, since applying \eqref{stab:good-commutator} to $v$ and a vertex
partnered to that neighbour would produce a four-cycle.
If $\delta_{f(v)}=1$, the two low neighbours of $v$ are unit-deficit
vertices, one in $X$ and one outside $X$.  Different such full
vertices give different pairs by $C_4$-freeness. The $2q+2b-2t-A_*$
unit-deficit vertices therefore support at most
$(q+b-t-A_*/2)^2$ such full vertices.  If $\delta_{f(v)}=2$, then $f(v)$
is the only low neighbour of $v$ and has degree $q-1$.
It therefore supports at most $q-1$ good vertices.
No deficit at least three can neighbour a good full vertex.
This proves \eqref{stab:support-capacity}.
\end{proof}

\begin{lemma}[Small or nearly full excess deficit]
\label{stab:sigma-dichotomy}
Under \eqref{stab:degree-hypotheses}, either
\begin{equation}
 \sigma<4B\qquad\text{or}\qquad\sigma>q-2b.
 \label{stab:sigma-dichotomy-formula}
\end{equation}
In the second case, $F$ has at least $q^2-4b+1$ full-degree vertices.
\end{lemma}

\begin{proof}
The definitions imply $t+A_*\ge\sigma$ and
$\sigma/2\le t+A_*/2\le\sigma$.
For $\sigma\ge2b$, expansion of \eqref{stab:support-capacity} gives
\begin{align*}
 p&\ge(t+A_*-2b-1)q-(t+A_*/2-b)^2-2b+\sigma+t\\
  &\ge(\sigma-2b-1)q-(\sigma-b)^2-2b.
\end{align*}
Since $\chi\ge2\sigma$, \eqref{stab:budget} and
\eqref{stab:exceptional-bounds} give $p\le2Bq+4b-4\sigma$.
Consequently
\begin{equation}
 (\sigma-4b-3)q-(\sigma-b)^2+4\sigma\le6b.
 \label{stab:sigma-quadratic}
\end{equation}
On $[4B,q-2b]$ the left side is concave. Its endpoint values are
\[
 q-(3b+4)^2+16B,\qquad q-9b^2-8b.
\]
Both exceed $6b$ since $q\ge100B^2$. This excludes the whole
interval. If $\sigma>q-2b$, the assertion about full-degree
vertices follows from \eqref{stab:sizes} and integrality.
\end{proof}

\subsection{Signed moments and a single deletion}

Define
\[
 w_v=\begin{cases}
 r_v+\delta_v-1,&v\in L,\\
 r_v-2,&v\in H,
 \end{cases}
 \qquad T=\sum_{v\in L}(\delta_v-1)r_v.
\]
For every vertex,
\begin{equation}
 d_H(v)=q-w_v-\mathbf1_H(v).
 \label{stab:weight-service}
\end{equation}

\begin{lemma}[General signed moments]
\label{stab:moments}
Under \eqref{stab:degree-hypotheses},
\begin{align}
 \sum_vw_v&=2Bq+4b-(q+2)\sigma,
 \label{stab:first-moment}\\
 \sum_vw_v^2
 &=q^2+(6b+1-\sigma)q+(2b-\sigma)^2+2b+\sigma\notag\\
 &\hspace{9mm}-2\chi-2\eta-2T-2u_{HH}.
 \label{stab:second-moment}
\end{align}
If $\sigma<4B$ and $w_v^+=\max\{w_v,0\}$, then
\begin{equation}
 \sum_vw_v^+\le(2B+1)q,\qquad
 \sum_v(w_v^+)^2\ge q^2-20Bq.
 \label{stab:positive-moments}
\end{equation}
\end{lemma}

\begin{proof}
Write $\ell=|L|$, $h=|H|$, and $e_L=e(F[L])$.
Since $\sum_vr_v=\sum_Ld(v)=q\ell-\sigma$, summing the definitions
of $w_v$ gives $\sum w_v=q\ell-2h$, which is
\eqref{stab:first-moment}.

Let $u_{LL}$ and $u_{LH}$ count uncovered pairs of the indicated
types.  Summing \eqref{stab:local} over the two layers gives
\[
 2u_{LL}+u_{LH}=q(2q+2b)-\ell+\Omega,
 \qquad 2u_{HH}+u_{LH}=h+\eta.
\]
Hence
\begin{equation}
 2u_{LL}=q^2+(2b-1)q+\Omega-\eta+2u_{HH}.
 \label{stab:low-holes}
\end{equation}
Counting covered pairs in $L$ by their unique common neighbour yields
\[
 \sum_vr_v^2=q\ell-\sigma+\ell(\ell-1)-2u_{LL}.
\]
Now $\sum_L(\delta_v-1)^2=\chi-\sigma$,
$\sum_Hr_v=q\ell-\sigma-2e_L$, and $\Omega=2e_L+T$.
Replacing $r_v$ by its defining weight therefore gives
\begin{align*}
 \sum_vw_v^2
 &=q\ell-\sigma+\ell(\ell-1)-2u_{LL}
       +2T+\chi-\sigma-4(q\ell-\sigma-2e_L)+4h\\
 &=\ell(\ell-1)-3q\ell+2\sigma+\chi+4\Omega-2T+4h-2u_{LL}.
\end{align*}
Substitute \eqref{stab:low-holes}, \eqref{stab:budget}, and
\eqref{stab:sizes}.  Direct expansion gives
\eqref{stab:second-moment}.

Every low weight is nonnegative.  A full vertex has $r_v\ge1$, so
the only negative value is $-1$.  Such a vertex has just one low
neighbour, of deficit at least two.  If $a_-$ counts the negative
weights, then
\[
 a_-\le\sum_{\delta_v\ge2}d_H(v)\le\sigma q.
\]
Thus $\sum w_v^+\le2Bq+4b\le(2B+1)q$.
Also $\sum(w_v^+)^2=\sum w_v^2-a_-$.
The budget gives
\[
 2\eta+2T+2u_{HH}\le6\eta+2\Omega\le12Bq+24b.
\]
Also $\chi\le(B+2)\sigma$ because $\delta_v\le b+3$.
Using these bounds and dropping the nonnegative constant terms
in \eqref{stab:second-moment}, we get
\begin{align*}
 \sum_v(w_v^+)^2
 &\ge q^2-(6b+11+2\sigma)q-2(B+2)\sigma-24b\\
 &\ge q^2-19Bq-48B^2
 \ge q^2-20Bq,
\end{align*}
where $\sigma<4B$ and $q\ge100B^2$.
\end{proof}

\begin{proposition}[A single deletion]
\label{stab:deletions}
Suppose \eqref{stab:degree-hypotheses} holds and $\sigma<4B$.
There is a vertex $v$ with at most one full-degree neighbour.
In particular $F_0=F-v$ has at least
\begin{equation}
 q^2-q-2b-2=N-2(q+1)+\binom22-(2b+2)
 \label{stab:clean-full-count}
\end{equation}
vertices of degree $q+1$ that were nonadjacent to $v$ in $F$.
\end{proposition}

\begin{proof}
Let $W=\{v:w_v\ge q/(5B)\}$. By \eqref{stab:positive-moments},
\[
 \max_v w_v^+
 \ge\frac{\sum_v(w_v^+)^2}{\sum_v w_v^+}
 \ge\frac{q-20B}{2B+1}\ge\frac{q}{5B},
\]
so $W\ne\varnothing$.
For $v\in W$, the degree bounds and the definition of $w_v$ give
\[
 a_v\ge r_v\ge w_v-(B+1)\ge q/(6B).
\]
Here $q/(30B)\ge B+1$ since $q\ge100B^2$.
Applying \eqref{stab:disjoint-low-neighbours} yields
\[
 d_H(v)\le\frac{2q+2b}{q/(12B)-b}\le30B,\qquad
 r_v\ge q-b-2-30B\ge q-32B.
\]
The bound $d_H(v)\le30B$ follows from $b\le q/(100B)$.
If $W$ contained three vertices, their low neighbourhoods would
have union of size at least $3(q-32B)-3>2q+2b$, impossible.
Thus $|W|\le2$.

For $v\in W$ and $h\in N_F(v)\cap H$, the local count in
Lemma~\ref{stab:local-weight} gives
\[
 w_h=r_h-2\ge a_v/2-b-2
 \ge q/2-17B-2\ge q/(5B).
\]
Hence every full-degree neighbour of $v$ also lies in $W$.
There is at most one such neighbour. Deleting $v$ therefore
leaves at least $|H|-2$ full-degree vertices that avoided $v$,
which proves \eqref{stab:clean-full-count} by \eqref{stab:sizes}.
\end{proof}

\subsection{Completion and reinsertion}

\begin{lemma}[A polarity with few extra absolute points]
\label{stab:orthogonal-host}
Let $P$ be the graph of a polarity of a plane of even order $q$.
If $e(P)\ge M-b$ and $q>4b^2$, then its absolute points form a line
of exactly $q+1$ points, and $e(P)=M$.
\end{lemma}

\begin{proof}
The elementary even-order polarity lemma shows that its absolute set
$\mathcal A$ is a blocking set, that distinct absolute points are
nonadjacent, and that $|\mathcal A|\ge q+1$.
The exact edge formula gives $|\mathcal A|\le q+1+2b$.
Write $|\mathcal A|=q+d$, so $1\le d\le2b+1$.
We recall the standard counting argument for the blocking-set bound
of Bruen~\cite{Bruen1970}.

Suppose no whole line lies in $\mathcal A$, and put
$r_\ell=|\ell\cap\mathcal A|$.
Choose a point of $\ell$ outside $\mathcal A$.
The other $q$ lines through that point each require a different
point of $\mathcal A$ outside $\ell$, so $1\le r_\ell\le d$.
Counting incidences and ordered collinear pairs gives
\[
 \sum_\ell r_\ell=(q+d)(q+1),\qquad
 \sum_\ell r_\ell(r_\ell-1)=(q+d)(q+d-1).
\]
Consequently
\[
 0\ge\sum_\ell(r_\ell-1)(r_\ell-d)
   =q\{q-(d-1)^2\}>0,
\]
a contradiction.  Thus $\mathcal A$ contains a line.
There is no additional absolute point $x$ outside it, since the polar line
of $x$ would meet this absolute line at another absolute point,
making two distinct absolute points adjacent.  It follows that
$|\mathcal A|=q+1$, and the edge formula gives $e(P)=M$.
\end{proof}

\begin{lemma}[Reinserting a vertex]
\label{stab:reinsert}
Let $F$ be $C_4$-free on $n$ vertices. Suppose $F-v$ has at least
$q^2-q-t$ vertices of degree $q+1$ which are not adjacent to $v$
in $F$, where $t\ge0$ is an integer. Put $k=t+2$. If
\[
 q\ge16(k+1)^4,\qquad d_F(v)-1>k(k-1),\qquad d_F(v)>k,
\]
then $F$ has a polarity host.
\end{lemma}

\begin{proof}
Choose a set $C_0$ of exactly $q^2-q-t$ such vertices.
Apply Theorem~\ref{inc:intrinsic-many-full-recognition} to
$F-v$ with $s=2$ and the given $t$, using $C_0$ as the prescribed
points. Its proof gives a polarity $\pi$ with graph $P$ and a set
$Q'$ of two omitted points. Identify the old vertices with their
images in $P-Q'$. By \eqref{geo:old-line-density},
\[
 \pi(x)\cap C_0=N_{F-v}(x)\cap C_0,\qquad
 |\pi(x)\cap C_0|\ge q+1-k
\]
for every old vertex $x$. Write $D_v=N_F(v)$, disjoint from $C_0$.
The lines $\pi(x)$ for $x\in D_v$ meet pairwise outside $C_0$,
since an intersection in $C_0$ would give two vertices of $D_v$
a second common neighbour besides $v$. Each line has at most $k$
points outside $C_0$. Lemma~\ref{struct:bounded-pencil} makes these
lines concurrent at a point $p_v$ outside $C_0$.
If $p_v$ were an old vertex, its at least $q+1-k$ neighbours in
$C_0$ would give additional polar lines through it with indices
outside $D_v$. Since $|D_v|>k$, this would give more than $q+1$
lines. Hence $p_v\in Q'$. Sending $v$ to $p_v$ respects all its
incident edges and leaves exactly one omitted point.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{stab:main}]
Write $B=b+1$ and $R=\max\{2b+6,4b+1\}$.
The hypothesis $q\ge16R^4$ implies $q\ge100B^2$,
$q\ge2048$ and $b\le q/16$.
Theorems~\ref{struct:at-most-one-high} and
\ref{struct:automatic-fixed-deficit-cap} give
\eqref{stab:degree-hypotheses}. We apply
Lemma~\ref{stab:sigma-dichotomy}.

If $\sigma>q-2b$, the graph has at least $q^2-4b+1$ full-degree
vertices. Apply Theorem~\ref{inc:intrinsic-many-full-recognition}
with $s=1$ and $t=\max\{0,4b-1\}$. Here $s+t+1\le R$,
so we obtain a polarity graph $P$ with $F\subseteq P-p$ for
a point $p$.

If $\sigma<4B$, choose $v$ and $F_0$ as in
Proposition~\ref{stab:deletions}. By \eqref{stab:clean-full-count},
we can apply Lemma~\ref{stab:reinsert} with $t=2b+2$ and
$k=2b+4$. Indeed $k+1\le R$, and the degree bound gives
$d_F(v)\ge q-b-2>k$ and $d_F(v)-1\ge q-b-3>k(k-1)$.
This again gives $F\subseteq P-p$.

For either branch, $e(P)\ge e(F)+d_P(p)\ge M-b$.
Lemma~\ref{stab:orthogonal-host} therefore makes the host orthogonal.
If $p$ is absolute, then $e(P-p)=M-q=m_0$. Otherwise
$e(P-p)=M-q-1=m_0-1$.
The asserted numbers of deleted edges follow by subtracting
$e(F)=m_0-b$. Proposition~\ref{prop:recover-host} gives uniqueness,
since \eqref{eq:stable-range} implies $b\le q-2$.
\end{proof}

\begin{remark}
For $b\ge1$ we have $\max\{2b+6,4b+1\}\le4(b+1)$.
Thus $q\ge4096(b+1)^4$ suffices in this range. For $b=0$
the direct proof of Theorem~\ref{intro:extremal} applies for
every even $q\ge10$.
\end{remark}

\section{Deficit sums and the missing absolute point}
\label{sec:extremal-cores}

In this section and the next, $F$ is an extremal core, so that
$F$ is $C_4$-free, $|V(F)|=n$ and $e(F)=m_0$. We assume that
$q\ge4$ is even. We first describe how the uncovered pairs
determine the missing point when $\Delta(F)\le q+1$ and the
surplus vanishes. In Section~\ref{struct:extremal-core-recognition-section}
we deduce both conditions from the edge count for $q\ge10$.

\subsection{Two local identities}

Write $U(v)=\{w\ne v:c_{vw}=0\}$, so that $u_v=|U(v)|$.
An uncovered pair may be an edge. Recall that
$\sum_v\delta_v=2q$. Counting walks of length two from $v$ gives
\begin{align}
 u_v&=q\delta_v-1+a_v, \label{eq:core-local-deficit}\\
 \sum_{w\in N(v)}a_w
 &=2q+(d(v)-1)\delta_v-\sum_{y\in U(v)}\delta_y.
 \label{eq:core-weighted-walk}
\end{align}
The first identity is \eqref{eq:local-deficit} with
$\varepsilon_v=0$. For the second, assign each walk the deficit
of its last vertex. Exactly $d(v)$ walks return to $v$, and each
vertex outside $\{v\}\cup U(v)$ occurs once as a last vertex.

For $h\in H$ put $s_h=a_h-2$, so that $u_h=1+s_h$ and
$\eta=\sum_{h\in H}s_h$. Each $s_h$ is nonnegative by
Lemma~\ref{lem:good-vertices}. We call $h$ good if $s_h=0$ and
bad otherwise. The unique uncovered partner $f(x)$ of a good
vertex $x$ is adjacent to $x$. For every $h\in H$ and good $x$,
the $(h,x)$ entry of \eqref{eq:codegree-commutator} gives
\begin{equation}
 A_{h,f(x)}=\sum_{z\in U(h)} A_{x,z}.
 \label{eq:core-partner-row}
\end{equation}
In particular, if $f(x)=a$, then every good neighbour $y$ of
$a$ has $f(y)=a$. Indeed, if $f(y)\ne a$, then $y\ne x$ and
\eqref{eq:core-partner-row} with $h=y$ gives $xf(y)\in E(F)$.
Also $f(y)\ne x$, since otherwise $f(x)=y$ by symmetry and
$y=a$ would be its own neighbour. Thus $x,a,y,f(y)$ form a
four-cycle.

Call a vertex $a\in L$ \emph{active} if $a=f(x)$ for some
good $x$. Its fibre $Z_a=\{x\in Z_0:f(x)=a\}$ therefore
consists of all its good neighbours.

\begin{lemma}[Low neighbours of a good vertex]
\label{lem:core-support}
Suppose that $\Delta(F)\le q+1$. If $x$ is good and $a=f(x)$
lies in $L$, then $x$ has precisely two low neighbours $a,y$.
Both have deficit one, $y$ is inactive, and
\begin{equation}
 a_a+a_y+\sum_{h\in N(x)\cap H}s_h=1.
 \label{eq:core-unit-remainder}
\end{equation}
Different such vertices $x$ give different pairs $(a,y)$.
\end{lemma}

\begin{proof}
All deficits are nonnegative and $a_x=2$. If $\delta_a=2$,
the other $q$ neighbours of $x$ are full and contribute at least
$2q$ to the left side of \eqref{eq:core-weighted-walk}, whereas
the right side is $2q-2$. Thus $\delta_a=1$, and there is one
further low neighbour $y$ of deficit one. It is inactive, since
otherwise $f(x)=y$. Subtracting $2(q-1)$ from
\eqref{eq:core-weighted-walk} at $x$ gives
\eqref{eq:core-unit-remainder}. A repeated pair would give a
four-cycle.
\end{proof}

\subsection{Completion at zero surplus}

\begin{theorem}[Zero surplus and unique polarity completion]
\label{thm:zero-surplus-completion}
Let $q\ge4$ be even. Suppose that $F$ satisfies
\eqref{eq:core-hypotheses} and $\eta(F)=0$. Then all degrees
belong to $\{q,q+1\}$. There is a partition $L=X\sqcup Y$ with
$|X|=|Y|=q$ and a vertex $c\in Y$ such that the edges of
$F[L]$ are exactly $ca$ for $a\in X$. The sets $N(h)\cap L$
for $h\in H$ are precisely the pairs in
$X\times(Y\setminus\{c\})$, each occurring once.
Adjoining a vertex $p$ with neighbourhood $Y$ gives the unique
one-point polarity completion on the labelled vertex set
$V(F)\cup\{p\}$. Its absolute points are $X\cup\{p\}$.
\end{theorem}

\begin{proof}
Every full vertex is good. It has at least $q-1$ full neighbours
since its neighbourhood deficit is two. A full partner would be
its only good neighbour by Lemma~\ref{lem:good-vertices}, so all
partners lie in $L$. Let $X=f(H)$ and $Y=L\setminus X$.
By Lemma~\ref{lem:core-support}, each full vertex determines
a different pair of deficit-one vertices across $X,Y$.
If any deficit were at least two, there would be at most $2q-2$
vertices of deficit one, hence at most $(q-1)^2$ pairs. But
$|L|\le2q$ gives $|H|\ge q(q-1)$. Thus all positive deficits
are one, $|L|=2q$ and $|H|=q(q-1)$.

For $a\in X$ put $j_a=d_L(a)=a_a$. All $q-j_a$ full neighbours
of $a$ have partner $a$, so \eqref{eq:core-local-deficit} gives
\[
 q-j_a\le u_a=q-1+j_a.
\]
Thus $j_a\ge1$. Equation~\eqref{eq:core-unit-remainder} now
gives $j_a=1$ and $d_L(y)=0$ for every pair $(a,y)$ arising
from a full vertex. Each fibre has size $q-1$, whence
$|X|=|Y|=q$. Counting the edges from $H$ to $Y$ gives
\[
 \sum_{y\in Y}d_L(y)=q^2-|H|=q.
\]
Any $c\in Y$ with $d_L(c)>0$ has no full neighbour and hence
$d_L(c)=q$. It is the only such vertex in $Y$, and its
neighbours are all of $X$. This proves the star description.
Counting the $q(q-1)$ distinct pairs proves the assertion about
the full vertices.

The uncovered pairs in $F$ are exactly
\begin{equation}
 \binom{Y}{2},\qquad \{ca:a\in X\},\qquad
 \{hf(h):h\in H\}.
 \label{eq:core-uncovered-structure}
\end{equation}
Indeed, no two vertices of $Y$ have a common neighbour, the
star edges lie in no triangle, and the pairs within $X$ and
across $X,Y\setminus\{c\}$ are covered by $c$ and the full
vertices, respectively. A new vertex preserves $C_4$-freeness
exactly when all pairs of its neighbours are uncovered.
By \eqref{eq:core-uncovered-structure}, any such neighbourhood
of size at least three lies in $Y$. Since every vertex of a
polarity graph of order $q$ has degree at least $q$, the only
possible choice is $N(p)=Y$.

With this choice the new graph $\widehat F$ has degree $q$
on $\mathcal A=X\cup\{p\}$ and $q+1$ elsewhere. Adjoining
$p$ covers the pairs within $Y$. The new point has a common
neighbour with every vertex of $X$ through $c$ and with every
full vertex through its neighbour in $Y$. Hence the remaining
uncovered pairs are exactly the edges incident with the
independent set $\mathcal A$. If $\widehat A$ is the adjacency
matrix and $D_{\mathcal A}$ is the diagonal indicator of
$\mathcal A$, it follows that
\begin{equation}
 B=\widehat A+D_{\mathcal A},\qquad B^2=qI+J.
 \label{eq:core-completion-design}
\end{equation}
All rows and columns have size $q+1$ and two distinct rows or
columns meet in one position. They define a projective plane
of order $q$. Symmetry gives a polarity by exchanging the point
and line of each index. Its $q+1$ absolute points are the
diagonal ones, which form the line indexed by $c$. The degree-$q$
vertices determine these diagonal entries in every polarity
completion, proving uniqueness.
\end{proof}

\section{Graphs attaining the extremal bound}
\label{struct:extremal-core-recognition-section}

We consider the equality case of the bound of Firke, Kosek,
Nash and Williford \cite[Theorems~1 and~2]{FirkeEtAl2013}.
The local identities of Section~\ref{sec:extremal-cores}
will determine the missing point.
We first exclude vertices of degree above $q+1$. We then show
that every full vertex is good, so that the uncovered pairs
determine the completion.

\Needspace{10\baselineskip}
\begin{theorem}[Recognition of all extremal cores]
\label{struct:all-extremal-core-recognition}
Let $q\ge10$ be even. Every $C_4$-free graph $F$ with
\[
 |V(F)|=q^2+q,\qquad e(F)=\frac12q(q+1)^2-q
\]
is obtained by deleting an absolute point from an orthogonal
polarity graph of a projective plane of order $q$. Its degrees
belong to $\{q,q+1\}$, its surplus $\eta(F)$ is zero, and the
completion by the missing absolute point is unique on the
labelled vertex set.
\end{theorem}

\subsection{An identity allowing vertices of degree \texorpdfstring{$q+2$}{q+2}}

Assume $q\ge10$ throughout the proof. Lemma~\ref{struct:maximum-degree-two}
at $b=0$ gives $\Delta(F)\le q+2$. Write
$T=\{v:d(v)=q+2\}$, $r=|T|$, and put
\begin{align*}
 \sigma&=\sum_{v\in L}(\delta_v-1),&
 \chi&=\sum_{v\in L}\delta_v(\delta_v-1),\\
 \omega&=\sum_{uv\in E(F[L])}(\delta_u+\delta_v),&
 \tau&=\sum_{z\in T}\ \sum_{v\in N(z)\cap L}(\delta_v-1).
\end{align*}
Since $\delta_v=-1$ on $T$, the degree sum gives
\[
 \sum_{v\in L}\delta_v=2q+r,\qquad
 |L|=2q+r-\sigma,\qquad |H|=q^2-q-2r+\sigma.
\]
Counting the contributions to $a_h$ for $h\in H$ yields
\begin{align*}
 \sum_{h\in H}a_h
 &=\sum_{v\in L}\delta_v d_H(v)-e(H,T)\\
 &=q(2q+r)-\chi-\omega-\tau-e(L,T)-e(H,T).
\end{align*}
Using $e(L,T)+e(H,T)=(q+2)r-2e(F[T])$ and subtracting
$2|H|$ gives
\begin{equation}
 \eta+\chi+2\sigma+\omega+\tau=2q+2r+2e(F[T]).
 \label{eq:core-weighted-budget}
\end{equation}
In particular $\chi\ge2\sigma$ since the deficits on $L$ are
positive integers.

Suppose $r\ge2$. By Lemma~\ref{struct:high-common-deficit},
any two vertices in $T$ have a unique common neighbour $w$.
The two-neighbourhood Jensen bound
\eqref{struct:exact-high-overlap} at $b=0$ gives
\[
 (2q-3)\delta_w
 \ge q^2-2q-7+\frac{(q+3+\delta_w)^2}{n-2}
 >(2q-3)(q/2-1).
\]
Hence $\delta_w\ge q/2$. In particular, no vertex of $T$ has
two neighbours in $T$, and every vertex of $T$ has a low neighbour
of deficit at least $q/2$. Thus $2e(F[T])\le r$ and
$\tau\ge(q/2-1)r$. By \eqref{eq:core-weighted-budget},
\[
 \chi+2\sigma\le2q+(4-q/2)r\le2q.
\]
Yet $w$ alone contributes at least $(q/2-1)(q/2+2)>2q$ to the
left side. This proves $r\le1$.

\subsection{Excluding the last high vertex}

\begin{lemma}
\label{lem:recognition-one-high}
An extremal core with even $q\ge10$ has maximum degree at most $q+1$.
\end{lemma}

\begin{proof}
Suppose $T=\{z\}$. Put $k=d_H(z)$ and $P=N(z)\cap L$.
Then $a_z=q+2-k+\tau$, so \eqref{eq:core-local-deficit} gives
\begin{equation}
 u_z=1-k+\tau,\qquad a_z=q+1+u_z,\qquad
 k\le1+\tau\le1+\sigma.
 \label{eq:recognition-high-row}
\end{equation}
Every neighbourhood induces a matching and isolated vertices,
since two neighbours of a vertex in this induced graph would
give a four-cycle. At most $u_z$ vertices are isolated in
$F[N(z)]$, and at most $2k$ vertices belong to matched edges
meeting $H$. Therefore
\[
 \omega\ge2e(F[P])\ge q+2-u_z-2k=q+1-k-\tau.
\]
Equations \eqref{eq:core-weighted-budget}
and~\eqref{eq:recognition-high-row} imply
\begin{equation}
 \eta\le q+1+k-4\sigma\le q+2-3\sigma.
 \label{eq:recognition-one-surplus}
\end{equation}

\paragraph{The case $k=0$.}
Here $\sum_{y\in U(z)}\delta_y\le u_z+\sigma=1+\tau+\sigma$.
Equation~\eqref{eq:core-weighted-walk} at $z$ gives
\[
 q-2-\tau-\sigma\le\sum_{y\in P}a_y\le\omega-(q+2).
\]
For the upper bound, $z$ contributes $-1$ at each vertex of $P$,
and all contributions from low neighbours sum to at most $\omega$.
Thus $\omega\ge2q-\tau-\sigma$, and
\eqref{eq:core-weighted-budget} gives $3\sigma\le2$.
Consequently $\sigma=\tau=0$ and $u_z=1$. The matching on
$P=N(z)$ is perfect, since $|P|$ is even and there is at most
one isolated vertex. Every $y\in P$ satisfies
$a_y=d_{L\setminus P}(y)$, as the matched neighbour cancels
the contribution of $z$. Hence at least $q-2$ edges join
$P$ to $L\setminus P$, giving
$\omega\ge q+2+2(q-2)>2q+2$, a contradiction.

\paragraph{Full neighbours of $z$.}
Assume $k\ge1$, choose $b\in H\cap N(z)$, and put $j=d_H(b)$.
The weighted walk identity gives
\begin{equation}
 2q+u_z\ge\sum_{y\in N(b)}a_y\ge q+1+u_z-1+2j.
 \label{eq:recognition-high-neighbour}
\end{equation}
Indeed, the only possible negative summand in
$\sum_{y\in U(b)}\delta_y$ comes from $z$, and $z\in U(b)$
implies $u_z\ge1$. For the lower bound, $z$ contributes
$q+1+u_z$, each full neighbour contributes at least two, and
at most one low neighbour of $b$ belongs to $P$. Only this last
vertex can have negative neighbourhood sum, which is at least
$-1$. Thus
\[
 j\le q/2,\qquad s_b\ge q-3-j\ge q/2-3.
\]
In particular every full neighbour of $z$ is bad.

In fact $b$ has no good neighbour. Suppose $x$ were such a
neighbour. Then $x$ is not adjacent to $z$, and any neighbour
of $x$ in $P$ would complete a four-cycle through $z,b,x$.
Thus $a_y\ge0$ for all low neighbours $y$ of $x$, and $x$
has at least $q-1$ full neighbours. Since $f(x)\ne z$,
\eqref{eq:core-weighted-walk} gives
\[
 2q\ge2q-\delta_{f(x)}
 =\sum_{y\in N(x)}a_y\ge2(q-1)+s_b.
\]
This is impossible for $q\ge12$. For $q=10$ equality forces
$s_b=2$ and $j=5$. Equality in
\eqref{eq:recognition-high-neighbour} then makes all five full
neighbours of $b$ good. For each such $x$, equality at $x$
shows that $f(x)$ is full and that the only bad vertex in
$N(x)$ is $b$.
A good partner would be the only good neighbour of $x$ by
Lemma~\ref{lem:good-vertices}, whereas $x$ has at least $q-2$
good neighbours. Thus all five have partner $b$, contradicting
$u_b=3$.

It follows that $\eta\ge s_b+j\ge q-3$, so
\eqref{eq:recognition-one-surplus} gives $\sigma\le1$ and
$k\le2$. If $k=2$, the two full neighbours $b_1,b_2$ of $z$
have disjoint sets of full neighbours, since they already
share $z$. All these full neighbours are bad. Counting
$b_1,b_2$ separately gives
\[
 \eta\ge\sum_{i=1}^2\bigl(s_{b_i}+d_H(b_i)\bigr)-2\ge2q-8.
\]
But $k=2$ requires $\sigma=1$ and hence $\eta\le q-1$,
a contradiction.

\paragraph{The case $k=1$.}
Now $b$ is the only full neighbour of $z$. Put $Y=L\setminus P$,
so $|P|=q+1$ and $|Y|=q-\sigma$. Since $u_z=\tau\le1$,
the matching in $N(z)$ is perfect. Write $p_0$ for the vertex
paired with $b$. Thus $p_0$ is its only neighbour in $P$ and
$e(F[P])=q/2$.

If $\sigma=1$, there is one vertex $w$ of deficit two and
all other positive deficits are one. The identity
\eqref{eq:core-weighted-budget} becomes
$\eta+\omega+\tau=2q-2$, so $\omega+\tau\le q+1$.
The $q/2$ matched edges in $P$ already contribute at least $q$,
so these are all the low edges. If $\tau=1$, then $w\in P$
and $\omega=q$, forcing $w=p_0$. Thus $s_b=q-2-j$ and
$\eta\ge s_b+j=q-2$, contrary to $\eta=q-3$.
If $\tau=0$, then $w\in Y$ and $u_z=0$. Every vertex of $Y$
must be adjacent to $b$, since it has a common neighbour with
$z$ and no neighbour in $P$. Hence $j=0$ and $s_b=q-2=\eta$.
All full vertices other than $b$ are good. Yet $w$ has $q-2$
such neighbours, each of which needs a neighbour in $P$ to
cover its pair with $z$. Together with $w$ this gives a
neighbourhood deficit of at least three, a contradiction.

Finally let $\sigma=0$. Then $u_z=0$, so each $y\in Y$ has
exactly one neighbour in $P\cup\{b\}$. The vertex $b$ has
$q-j-1$ neighbours in $Y$. Consequently $Y_0=Y\setminus N(b)$
has $j+1$ vertices, each with exactly one neighbour in $P$,
and there are no other edges between $P$ and $Y$. Writing
$e=e(F[Y])$, we obtain
\[
 \omega=q+2(j+1)+2e,\qquad
 \eta=q-2j-2e\ge q-3,\qquad s_b=q-3-j.
\]
Thus $j+e\le1$ and $\eta-s_b\le3$.
Fix $y\in Y_0$. It has at least $q-2$ full neighbours, of
which at least $q-5$ are good, since $b$ is not among them.
For each such good $x$, its common neighbour with $z$ lies
in $P$ because $b$ has no good neighbour. This vertex and
$y$ are the only low neighbours of $x$. Also $x$ and $b$
are nonadjacent, so $b\ne f(x)$ and they have a common
neighbour. This common neighbour lies in
$\{p_0\}\cup(N(b)\cap H)$, since $y\notin N(b)$ and
$z\notin N(x)$. Each of these $j+1$ candidates can serve
at most one $x$, as two would give a four-cycle through $y$.
Thus $q-5\le j+1\le2$, a contradiction.
\end{proof}

\Needspace{13\baselineskip}
\subsection{Active vertices with no low neighbour}

By Lemma~\ref{lem:recognition-one-high}, all deficits are now
nonnegative. Let $\mathcal B$ be the set of bad full vertices
and write $B_0=|\mathcal B|$. The identity
\eqref{eq:core-weighted-budget} gives
\begin{equation}
 B_0\le\eta=2q-\chi-2\sigma-\omega\le2q.
 \label{eq:recognition-capped}
\end{equation}

\begin{lemma}
\label{lem:recognition-active}
At most two active vertices have no low neighbour.
\end{lemma}

\begin{proof}
Let $a$ be active with $a_a=0$, and put $g_a=|Z_a|$.
By Lemma~\ref{lem:core-support}, $\delta_a=1$.
All $q$ neighbours of $a$ are full, yet $u_a=q-1$.
Consequently some edge incident with $a$ lies in a triangle
$a,c,d$. Both $c$ and $d$ are bad, since all good neighbours
of $a$ have partner $a$.

Fix $h\in\{c,d\}$. For each $x\in Z_a$,
\eqref{eq:core-partner-row} gives a vertex $z\in U(h)\cap N(x)$.
Since $a\notin U(h)$, these vertices $z$ are distinct for
different $x$, by the codegree bound for $a,z$. None belongs
to $N(h)$, since otherwise $h,a,x,z$ form a four-cycle.
The odd neighbourhood of $h$ contains at least one uncovered
partner of $h$. Hence $1+s_h=u_h\ge g_a+1$.

Suppose there were three such active vertices $a_1,a_2,a_3$,
and put $g_i=g_{a_i}$. The three corresponding pairs
$\{c_i,d_i\}$ are distinct by $C_4$-freeness.
Choose distinct representatives $h_i\in\{c_i,d_i\}$.
Indeed, after choosing distinct representatives for the first
two pairs, if both belong to the third pair, the first can be
replaced by its other member outside the third pair.
Now $d_{\mathcal B}(a_i)=q-g_i$ and any two neighbourhoods
intersect in at most one vertex. Thus
\[
 B_0\ge3q-\sum_{i=1}^3g_i-3,\qquad
 \eta\ge B_0+\sum_{i=1}^3(g_i-1)\ge3q-6>2q.
\]
This contradicts \eqref{eq:recognition-capped}.
\end{proof}

\subsection{Vanishing of the surplus}

\begin{proof}[Proof of Theorem~\ref{struct:all-extremal-core-recognition}]
Each good vertex $x$ has at least $q-1$ full neighbours.
Suppose $f(x)=h\in H$. By \eqref{eq:core-weighted-walk} at $x$,
\[
 2q=\sum_{y\in N(x)}a_y\ge2(q-1)+s_h.
\]
Thus $s_h\le2$. All good neighbours of $h$ have partner $h$
by \eqref{eq:core-partner-row} and its consequence in
Section~\ref{sec:extremal-cores}, so there are at most
$1+s_h$ of them. Since $d_H(h)\ge q-1-s_h$, applying
\eqref{eq:core-weighted-walk} at $h$ gives
\begin{equation}
 2q\ge\sum_{y\in N(h)}a_y\ge3(q-1-s_h)-(1+s_h).
 \label{eq:recognition-full-partner}
\end{equation}
For $q\ge10$ this forces $s_h=2$. Equality at $x$ shows that
$h$ is the only bad neighbour of $x$.

We next exclude $s_b=1$ for any $b\in H$. Such a vertex has
at least $q-2$ full neighbours, and
\eqref{eq:core-weighted-walk} gives
\[
 \sum_{h\in N(b)\cap H}s_h\le2q-2(q-2)=4.
\]
It therefore has at least $q-6$ good neighbours $x$.
By the preceding paragraph none can have a full partner.
For each such $x$, equation~\eqref{eq:core-unit-remainder}
gives $a_{f(x)}=0$, since $s_b=1$ already accounts for the
right side. The active vertices $f(x)$ are distinct, since
otherwise two of the $x$ would be common neighbours of $b$
and the same low vertex. This contradicts
Lemma~\ref{lem:recognition-active}.

Every bad vertex now has neighbourhood deficit at least four.
A full partner $h$ of a good vertex would have $s_h=2$ and at
most three good neighbours. Repeating
\eqref{eq:recognition-full-partner} with the stronger lower
bound yields
\[
 2q\ge4(q-3)-2\cdot3=4q-18,
\]
which is impossible. Thus every good vertex has a low partner.
Equation~\eqref{eq:core-unit-remainder} then excludes all edges
between good and bad vertices.

For each bad $b$, every full neighbour is bad, so
$4d_H(b)\le2q$ by \eqref{eq:core-weighted-walk}.
Hence $s_b\ge q/2-1$ and
\[
 B_0\le\frac{2q}{q/2-1}\le5.
\]
Also $d_H(b)\le B_0-1$, so $s_b\ge q-B_0$.
For $3\le B_0\le5$ and $q\ge10$ this would give
$\eta\ge B_0(q-B_0)\ge3(q-3)>2q$. Thus $B_0\le2$.

By Lemma~\ref{lem:core-support}, the good vertices determine
distinct pairs of deficit-one vertices across the active and
inactive sets. If any deficit were at least two, there would
be at most $(q-1)^2$ such pairs, whereas
$|H|-B_0\ge q^2-q-2>(q-1)^2$. Hence all positive deficits
are one and $\eta=2q-2e(F[L])$ is even.
If $B_0=1$, the only bad vertex has all its neighbours in $L$,
giving $\eta=q-1$, a contradiction. If $B_0=2$, then
$\eta\ge2q-4$, so $e(F[L])\le2$. Since every active vertex
has degree $q$, there are at least
$\lceil(q^2-q-2)/q\rceil=q-1$ active vertices. At most four
of them meet edges in $F[L]$. This leaves at least $q-5$ with
no low neighbour, contrary to Lemma~\ref{lem:recognition-active}.
Therefore $B_0=0$, and
Theorem~\ref{thm:zero-surplus-completion} proves the result.
Any host must agree with $F$ on the old labels, since
$e(P-p)\le m_0$ by Lemma~\ref{struct:even-polarity-bound}.
This also proves Theorem~\ref{intro:extremal}.
\end{proof}

\begin{corollary}[Minimum degree under a degree bound]
\label{thm:minimum-degree}
\label{thm:core-min}
If $q\ge4$ is even and $F$ satisfies \eqref{eq:core-hypotheses},
then $d_F(v)\ge q-1$ for every vertex $v$.
\end{corollary}

\begin{proof}
For $q\le8$ this is Corollary~\ref{cor:core-individual-deficit}.
For $q\ge10$ Theorem~\ref{struct:all-extremal-core-recognition}
gives $d_F(v)\ge q$ even without the maximum-degree assumption.
\end{proof}

\section{Zero full-degree surplus}
\label{sec:zero-depth}

For a $C_4$-free graph $F$ on $q^2+q$ vertices with maximum degree
at most $q+1$, recall the notation
\[
 \delta_v=q+1-d(v),\qquad
 H=\{v:\delta_v=0\},\qquad L=V(F)\setminus H,\qquad
 a_v=\sum_{w\in N(v)}\delta_w.
\]
When $q$ is even, each $h\in H$ has $a_h\ge2$ by
Lemma~\ref{lem:good-vertices}. Thus the surplus
$\eta(F)=\sum_{h\in H}(a_h-2)$ vanishes exactly when every
full-degree vertex is good. We classify this case in a linear
range of edge deficits.

\begin{theorem}[Classification at zero surplus]
\label{thm:zero-depth-classification}
Let $b\ge0$ be an integer and let $q\ge4(b+1)$ be even.
Suppose $F$ is $C_4$-free and
\[
 |V(F)|=q^2+q,\qquad e(F)=m_0-b,\qquad
 \Delta(F)\le q+1,\qquad \eta(F)=0.
\]
Then exactly one of the following holds.
\begin{enumerate}
\item $b=0$ and $F$ is obtained by deleting an absolute point
from the graph of an orthogonal polarity of a projective plane
of order $q$.
\item $b=1$ and $F$ is obtained by deleting the nucleus of an
orthogonal polarity of a projective plane of order $q$, that is,
the point whose polar line consists of the $q+1$ absolute points.
\end{enumerate}
In both cases the one-point polarity completion is unique on the
labelled vertex set.
\end{theorem}

Theorem~\ref{thm:zero-surplus-completion} settles $b=0$.
For the rest of the proof let $b\ge1$ and retain the hypotheses
of Theorem~\ref{thm:zero-depth-classification}.

\subsection{Partners and the low-degree identities}

Let $U$ be the adjacency matrix of the uncovered pairs, with
zero diagonal, and let $u_v$ be its row sums. Counting two-edge
paths and summing degrees give
\begin{equation}
 u_v=q\delta_v-1+a_v,\qquad \sum_{v\in L}\delta_v=2q+2b.
 \label{eq:depth-local}
\end{equation}
For $h\in H$, the only uncovered partner $f(h)$ is adjacent
to $h$. It belongs to $L$. Indeed, a full-degree partner would
be the only good neighbour of $h$ by Lemma~\ref{lem:good-vertices},
whereas at least $q-1$ neighbours are full and all are good.
Call a vertex of $L$ \emph{active} if it belongs to $f(H)$.
For $h,h'\in H$, the identity
\begin{equation}
 A_{h,f(h')}=A_{f(h),h'}
 \label{eq:depth-partner-commutator}
\end{equation}
shows that $f(h)$ is the only active neighbour of $h$.
Indeed, if $f(h')\ne f(h)$ were also adjacent to $h$,
then $h,f(h'),h',f(h)$ would form a four-cycle.

\begin{lemma}
\label{lem:depth-small-deficits}
Every positive deficit is one or two. Every vertex of deficit two
is active.
\end{lemma}

\begin{proof}
A vertex $w$ of deficit at least three has no full-degree neighbour,
as $a_h=2$ for each $h\in H$. It also has no uncovered partner in
$H$, since such a partner would have to be adjacent to it.
Thus
\[
 3q-1\le u_w\le |L|-1\le2q+2b-1,
\]
a contradiction. If a vertex $w$ of deficit two is inactive,
it too has no neighbour in $H$. Otherwise it would be the only
low neighbour of a full-degree vertex and hence its partner.
Now $a_w\ge q-1$ and $u_w\ge3q-2$, again exceeding $|L|-1$.
\end{proof}

Write $X_1$ for the active vertices of deficit one, $X_2$ for
the vertices of deficit two, and $Y$ for the inactive vertices.
Put
\[
 X=X_1\cup X_2,\quad
 x=|X_1|,\quad t=|X_2|,\quad y=|Y|,\quad
 s=2b-t,\quad k=x+t-q.
\]
All vertices of $Y$ have deficit one. Write $J=F[L]$,
$j_v=d_J(v)$ and $\lambda_v=j_v+\delta_v-1$ for $v\in L$.
For $w\in X$ its fibre $Z_w=f^{-1}(w)$ is exactly $N(w)\cap H$.
In particular
\begin{equation}
 x+y=2q+2b-2t,\qquad |H|=q^2-q-2b+t,\qquad
 |Z_w|=q-\lambda_w \quad(w\in X).
 \label{eq:depth-sizes}
\end{equation}

Each $h\in H$ has either a single low neighbour $w\in X_2$ or
two low neighbours $a\in X_1$ and $v\in Y$. In the second case
$f(h)=a$, and $av\notin E(J)$ since $h,a$ are uncovered.
The pairs $(a,v)$ are distinct by $C_4$-freeness. They define
a bipartite graph $T$ on $X_1,Y$, in which
\begin{equation}
 d_T(u)=q-j_u\qquad(u\in X_1\cup Y).
 \label{eq:depth-support-degrees}
\end{equation}

\begin{lemma}[Counts at low and full vertices]
\label{lem:depth-low-identities}
We have
\begin{align}
 \sum_{u\in N_J(a)}\lambda_u&=q+s &&(a\in X_1),
 \label{eq:depth-active-unit}\\
 \sum_{u\in N_J(v)}(\lambda_u-1)&=s &&(v\in Y).
 \label{eq:depth-inactive-unit}
\end{align}
For each edge $av\in E(T)$, with $a\in X_1$ and $v\in Y$,
\begin{equation}
 a_a+a_v=2b+1,\qquad d_X(a)+d_X(v)=k.
 \label{eq:depth-pair-equalities}
\end{equation}
For each $w\in X_2$,
\begin{equation}
 a_w=2b-2,\qquad d_X(w)=k-1.
 \label{eq:depth-double-fibre-degree}
\end{equation}
\end{lemma}

\begin{proof}
For $u\in X_1\cup Y$, the number of other vertices of $L$
covered from $u$ equals
\[
 q-j_u+\sum_{z\in N_J(u)}(j_z-1).
\]
Each full neighbour accounts for one such vertex, and each low
neighbour $z$ accounts for $j_z-1$. No vertex is counted twice.
By \eqref{eq:depth-local}, $u$ has $q-1+a_u$ uncovered partners
in total. Of these, $q-j_u$ are full if $u\in X_1$, and none
are full if $u\in Y$. Adding the covered and uncovered counts
in $L$ gives $|L|-1=2q+s-1$. Since
$\sum_{z\in N_J(u)}\lambda_z=\sum_{z\in N_J(u)}(j_z-1)+a_u$,
this proves \eqref{eq:depth-active-unit} and
\eqref{eq:depth-inactive-unit}.

For $h\in H$ the $h$-entry of $A^2\delta$ gives
\[
 \sum_{u\in N(h)}a_u=2q+2b-\delta_{f(h)}.
\]
Indeed, the diagonal term is zero and each vertex other than
$h,f(h)$ contributes its deficit once. If $h$ represents $av$,
the $q-1$ full neighbours contribute $2(q-1)$, giving
$a_a+a_v=2b+1$. If $h\in Z_w$ for $w\in X_2$, there are $q$
full neighbours and $a_w=2b-2$.

Finally every member of $X\setminus\{f(h)\}$ is covered from $h$
exactly once. Each full neighbour $h'$ of $h$ covers just
$f(h')$ in $X$. Each low neighbour $u$ covers $d_X(u)$ members
of $X$, since none of these is $f(h)$. These contributions
are disjoint. For a pair $av$ this gives
\[
 x+t-1=q-1+d_X(a)+d_X(v),
\]
and for $h\in Z_w$ with $w\in X_2$ it gives
$x+t-1=q+d_X(w)$. Every such fibre is nonempty, so the remaining
equalities follow.
\end{proof}

\subsection{Connectivity of the support graph}

We exclude $Y\ne\varnothing$. In this case
\eqref{eq:depth-inactive-unit} gives $s\ge0$ since every neighbour
has $\lambda_u\ge1$. Thus $t\le2b$. We first show
\begin{equation}
 j_a\ge2\quad(a\in X_1),\qquad j_v\le s+1\quad(v\in Y).
 \label{eq:depth-active-min}
\end{equation}
Equation~\eqref{eq:depth-active-unit} rules out $j_a=0$.
If $j_a=1$, the unique neighbour has $\lambda=q+s$.
All low vertices have $\lambda\le q$, with equality possible
only in $Y$ by \eqref{eq:depth-sizes}. Hence $s=0$, $t=2b$
and the neighbour is an inactive vertex of $J$-degree $q$.
By \eqref{eq:depth-inactive-unit}, all its $q$ neighbours have
$\lambda=1$, so they are leaves of deficit one. None is inactive,
as the same identity at an inactive leaf would give $q-1=0$.
The $q$ active leaves then have fibres of size $q-1$, exhausting
$H$ by \eqref{eq:depth-sizes}. This leaves no fibre for the $2b$
vertices of $X_2$, a contradiction.

If $v\in Y$ had $j_v>s+1$, it could have no neighbour with
$\lambda=1$. An active leaf has just been excluded, and an inactive
leaf adjacent to $v$ would give $j_v-1=s$ by
\eqref{eq:depth-inactive-unit}. Thus every summand in that identity
at $v$ is at least one, giving $j_v\le s$. This proves
\eqref{eq:depth-active-min}.

\begin{lemma}
\label{lem:depth-connected}
If $Y\ne\varnothing$, then $T$ is connected and so is $T-v$
for each $v\in Y$.
\end{lemma}

\begin{proof}
Every $a\in X_1$ has positive degree in $T$ by the definition of
activity, and \eqref{eq:depth-pair-equalities} gives
$j_a\le a_a\le2b+1$. For $v\in Y$,
\eqref{eq:depth-active-min} gives $j_v\le2b+1$.
Thus every degree in $T$ is at least $q-2b-1\ge2$.
Each edge $av$ satisfies
\[
 d_T(a)+d_T(v)=2q-j_a-j_v\ge2q-2b-1.
\]
After deletion of one vertex of $Y$ the sum on each surviving
edge drops by at most one. Neither graph has an isolated vertex.
The two neighbourhoods at an edge of a bipartite graph are
disjoint, so each component of either graph has at least
$2q-2b-2$ vertices. Two components are impossible, since
\[
 2(2q-2b-2)>2q+2b\ge x+y
\]
for $q\ge4(b+1)$.
\end{proof}

\subsection{Excluding the mixed case}

Still suppose $Y\ne\varnothing$.
For $v\in Y$ and $h\in H$, the $(v,h)$ entry of
\eqref{eq:codegree-commutator} gives
\begin{equation}
 \sum_{u\in N(h)\cap L}U_{vu}
 =A_{v,f(h)}+1-A_{vh}.
 \label{eq:depth-inactive-row}
\end{equation}
Indeed $U_{vh'}=0$ for every $h'\in H$, and $d(v)-d(h)=-1$.
Taking $h\in Z_w$ for $w\in X_2$ yields $U_{vw}=1+A_{vw}$.
Consequently $v,w$ are nonadjacent and have no common neighbour.

If $h$ represents $av'\in E(T)$ with $v'\ne v$, then
\begin{equation}
 U_{va}+U_{vv'}=1+A_{va}.
 \label{eq:depth-inactive-propagation}
\end{equation}
For fixed $v$, the values $U_{vv'}$ agree for all $v'$ joined
to the same $a$ in $T-v$. By Lemma~\ref{lem:depth-connected},
they are constant on $Y\setminus\{v\}$. Choose an edge $av$ of
$T$. Then $U_{va}=A_{va}=0$, since $a,v$ have a common full
neighbour and are nonadjacent in $J$. The vertex $a$ has a second
neighbour in $T$, so \eqref{eq:depth-inactive-propagation} shows
that the constant is one. Every $a\in X_1$ has a neighbour in
$T-v$, hence
\[
 U_{vv'}=1\quad(v'\in Y\setminus\{v\}),\qquad
 U_{va}=A_{va}\quad(a\in X_1).
\]
In particular $d_Y(u)\le1$ for every vertex $u$.

Counting uncovered partners of $v$ now gives
\[
 q-1+j_v=u_v=y-1+t+d_{X_1}(v),
\]
because no vertex of $Y$ is adjacent to $X_2$.
Thus $d_Y(v)=y+t-q=2b-k$ has a common value $d\in\{0,1\}$ on $Y$.
In particular,
\begin{equation}
 k=2b-d,\qquad x=q-t+2b-d,\qquad y=q-t+d.
 \label{eq:depth-size-rigidity}
\end{equation}
The first equality in \eqref{eq:depth-pair-equalities} and
connectivity of $T$ show that $a_u$ is constant on each side.
On $Y$ we have $a_v=j_v$, so $d_{X_1}(v)=j_v-d$ also has a
common value, say $\rho$. As $d_Y(a)\le1$,
\[
 \rho y=e_F(X_1,Y)\le x<2y.
\]
The strict inequality follows from $x-y=2b-2d$ and
$y\ge q-2b>2b$. Thus $\rho\in\{0,1\}$.

For every $a\in X_1$, \eqref{eq:depth-pair-equalities} gives
\[
 d_X(a)=k-\rho,\qquad a_a=2b+1-(\rho+d)=k+1-\rho.
\]
Since $a_a=j_a+d_{X_2}(a)$, we obtain
$d_{X_2}(a)=1-d_Y(a)$.

For any $v\in Y$, each of its $\rho$ neighbours in $X_1$ has
$J$-degree $k-\rho+1$. Its $d$ neighbours in $Y$ have degree
$\rho+d$ in $J$. By \eqref{eq:depth-inactive-unit},
\[
 2b-t=s=\rho(k-\rho)+d(\rho+d-1)=\rho(2b-\rho).
\]
Thus $t=2b$ if $\rho=0$, and $t=1$ if $\rho=1$.
In either case $X_2$ is nonempty. For each $w\in X_2$,
\eqref{eq:depth-double-fibre-degree} and the absence of edges
between $X_2$ and $Y$ give
\[
 j_w=d_X(w)=k-1,\qquad
 d_{X_2}(w)=a_w-j_w=2b-2-(k-1)=d-1.
\]
Hence $d=1$ and $k=2b-1$ is odd.

If $\rho=0$, there are no edges between $X$ and $Y$.
Then $j_a=k$ for $a\in X_1$ and $\lambda_u=k$ for all $u\in X$.
Since $s=0$, \eqref{eq:depth-active-unit} gives $q=k^2$,
contrary to the evenness of $q$.

Suppose $\rho=1$. Write $X_2=\{w\}$ and put $m=k-1=2b-2$.
Then $s=m+1$, $y=q$ and $x=q+m$.
Let $A_1$ consist of the vertices of $X_1$ adjacent to $Y$,
and put $A_0=X_1\setminus A_1$. The edges between $X_1$ and
$Y$ form a matching covering $Y$, so $|A_1|=q$ and $|A_0|=m$.
The neighbours of $w$ in $L$ form exactly $A_0$,
since $d_{X_2}(a)=1-d_Y(a)$ on $X_1$.
The $J$-degrees on $A_1,A_0,Y$ are respectively $m+1,m,2$.
Counting the edges of $T$ from both sides using
\eqref{eq:depth-support-degrees} gives
\[
 q(q-2)=q(q-m-1)+m(q-m),
 \qquad\text{hence}\qquad q=m^2.
\]
In particular $m>0$, since $m=2b-2\ge0$ and $q>0$.
For $a\in A_1$, the neighbours of $a$ in $J$ consist of one
point of $Y$ and $m$ points of $X_1$.
Equation~\eqref{eq:depth-active-unit} now reads
\[
 m^2+m+1=2+m(m+1)-d_{A_0}(a).
\]
Thus each member of $A_1$ has exactly one neighbour in $A_0$.
But each member of $A_0$ already has $w$ as a neighbour, so
\[
 m^2=|A_1|=e_F(A_1,A_0)\le m(m-1)<m^2.
\]
This contradiction excludes $Y\ne\varnothing$.

\subsection{The pure deficit-two case}
\label{subsec:depth-pure}

\begin{proof}[Conclusion of the proof of Theorem~\ref{thm:zero-depth-classification}]
We have proved $Y=\varnothing$. Thus $X_1=\varnothing$,
since a full vertex with a deficit-one partner would require
a second low neighbour in $Y$. Now $L=X_2$ and $t=q+b$.
Equation~\eqref{eq:depth-double-fibre-degree} gives $j_w=b-1$
for every $w\in X_2$, and each fibre has size $q-b$. Therefore
\[
 q^2-b=|H|=(q+b)(q-b)=q^2-b^2.
\]
Since $b\ge1$, we conclude $b=1$.
The $q+1$ low vertices are independent and have degree $q-1$.
All other vertices have degree $q+1$.

Adjoin a vertex $p$ adjacent to all of $L$. No two low vertices
have a common neighbour in $F$, so the resulting graph
$\widehat F$ is $C_4$-free and has $M$ edges.
Its degree-$q$ vertices are exactly $L$. Every edge incident
with $L$ has codegree zero, by the partner property and the
independence of $L$. The number of uncovered pairs is
\[
 \binom N2-q^2\binom{q+1}2-(q+1)\binom q2=q(q+1),
\]
equal to the number of edges incident with $L$.
Thus for the adjacency matrix $\widehat A$ of the extension,
\[
 B=\widehat A+\operatorname{diag}(\mathbf1_L)
 \quad\text{satisfies}\quad B^2=qI+\mathbf1\mathbf1^{\mathsf T}.
\]
Its rows give the lines of a projective plane of order $q$.
Symmetry defines a polarity with absolute set $L$, which is
the polar line of $p$. Any one-point polarity completion must
raise each degree in $L$ to at least $q$, forcing all $q+1$
edges at $p$. The degree-$q$ set then fixes the diagonal of
the incidence matrix, proving uniqueness.
\end{proof}

\begin{corollary}[Nucleus completion one edge below the bound]
\label{thm:nucleus-completion}
Let $q\ge8$ be even. If $F$ is $C_4$-free on $q^2+q$ vertices
with $m_0-1$ edges, $\Delta(F)\le q+1$ and $\eta(F)=0$, then
the vertices of degree $q-1$ form an independent set of size
$q+1$ and all other vertices have degree $q+1$. Adjoining a
vertex with this set as its neighbourhood gives the unique
one-point polarity completion. The new point is the nucleus.
\end{corollary}

\begin{proof}
Apply Theorem~\ref{thm:zero-depth-classification} with $b=1$.
The degree and independence assertions follow from the pure
deficit-two case above.
\end{proof}

\section{Bounds for graphs close to an extremal core}
\label{sec:applications}

The exact count in Theorem~\ref{thm:main} holds for arbitrary
graphs once $q$ is sufficiently large relative to $r$.
For smaller orders one can use the same path count if the graph
is close to a given extremal core or has a small edge transversal.

\begin{corollary}[Distance from extremal graphs]
\label{cor:counterexample-distance}
Let $q\ge10$ be even and suppose $G$ has $n$ vertices and
$m_0+r$ edges for some $r\ge1$. If $F$ is a $C_4$-free graph
on the same vertices with $m_0$ edges, put
$c=|E(F)\setminus E(G)|$. Then
\[
 \Nfour(G)\ge(c+r)(q-1-c).
\]
Consequently, if $\Nfour(G)<r(q-1)$, then $c\ge q-r$ for
every such $F$.
\end{corollary}

\begin{proof}
By Theorem~\ref{intro:extremal}, $F=P-p$ for an absolute point
$p$. Now $a=c+r$ in Theorem~\ref{thm:linear-edit-range}.
\end{proof}

\paragraph{Minimum edge transversals.}

Recall that $\tau_4(G)$ is the minimum size of an edge set meeting
every four-cycle of $G$. If $|V(G)|=n$ and $e(G)=m_0+r$ with $r\ge1$, then
$\tau_4(G)\ge r$ for even $q$ by the extremal bound. We obtain a sharp
count when the difference $\tau_4(G)-r$ is small.

\begin{corollary}[Four-cycles and edge transversals]
\label{sharp:small-transversal}
Let $q\ge10$ be even, let $G$ have $n$ vertices and $m_0+r$
edges with $r\ge1$, and put $t=\tau_4(G)$ and $b=t-r$.
If $t\le q-1$ and either $b=0$ or \eqref{eq:stable-range} holds,
then
\begin{equation}
 \Nfour(G)\ge t(q-1-b)
   =r(q-1)+b(q-1-t)\ge r(q-1).
 \label{eq:transversal-intro}
\end{equation}
For every power of two $q\ge16$ and $1\le r\le q-1$ there are
examples with $t=r$ and exactly $r(q-1)$ four-cycles.
\end{corollary}

\begin{proof}
Choose a minimum edge transversal $T$ and let $F=G-T$. Then
$F$ is $C_4$-free, $|T|=t$, and $e(F)=m_0-b$.
By Theorem~\ref{intro:extremal} when $b=0$, or by
Theorem~\ref{stab:main} when $b>0$, the graph $F$ has a polarity host $P$. No edge of $T$ belongs to $P-p$. Indeed, such an edge
could be restored to $F$ while preserving $C_4$-freeness,
contradicting the minimality of $T$. Thus $a=t$ in
Theorem~\ref{thm:linear-edit-range}. This proves
\eqref{eq:transversal-intro}.

For the examples use Corollary~\ref{cor:max-add} with the
classical polarity. The $r$ added edges form a transversal,
and the extremal bound excludes smaller ones.
\end{proof}

The construction also works for $q=4,8$. For even $q\ge10$
and $t=r$, the lower bound uses only the extremal classification
and the count for a single new edge.

\begin{corollary}
\label{sharp:counterexample-transversal}
Let $q\ge10$ be even. If $G$ has $n$ vertices, $m_0+1$ edges
and fewer than $q-1$ four-cycles, then
\[
 \tau_4(G)>\left(\frac{q}{4096}\right)^{1/4}
 \qquad\text{and}\qquad \tau_4(G)\ge2.
\]
\end{corollary}

\begin{proof}
Write $t=\tau_4(G)$. Choosing an edge from each four-cycle gives
$t\le q-2$. The case $t=1$ contradicts
Corollary~\ref{sharp:small-transversal} with $b=0$.
If $q\ge4096t^4$, then \eqref{eq:stable-range} holds for
$b=t-1$ since $\max\{2b+6,4b+1\}\le4t$ for $t\ge2$. This again contradicts
Corollary~\ref{sharp:small-transversal}.
\end{proof}

\section{An elementary bound for \texorpdfstring{$q\ge256$}{q at least 256}}
\label{sec:supersaturation}

The argument for Theorem~\ref{thm:main} uses incidence completion,
which requires a large order. Here we prove
Theorem~\ref{thm:finite} by a direct count, starting at $q=256$.
We work first with $m_+=m_0+1$ edges and write $Q=\Nfour(G)$.
In the counting arguments below, all cycles under consideration
have length four.
We use the neighbourhood estimates in Section~\ref{sec:jensen}
and the opposite-pair inequality of Lemma~\ref{sp:opposite}. If a vertex
has degree at least $q+3$, or if two vertices have degree $q+2$,
we count paths outside their neighbourhoods. In the remaining
cases, we use the commutator to locate the vertices opposite a
full-degree vertex on a four-cycle. The restricted choice of
opposite vertices lets us bound the contribution of each cycle
to the degree deficits.

\begin{table}[htbp]
\centering
\begin{tabular}{@{}p{0.56\linewidth}l@{}}
\toprule
Degree configuration & Lower bound for $Q$\\
\midrule
$\Delta(G)\ge q+3$ & $Q>q/2$\\
$\Delta(G)=q+2$ attained at least twice
 & $4Q\ge q-2$\\
$\Delta(G)=q+2$ attained once, or $\Delta(G)\le q+1$
 & $4Q\ge q-2$\\
\bottomrule
\end{tabular}
\caption{Bounds at $m_+$ edges for even $q\ge256$.}
\label{sup:bounds-table}
\end{table}

\subsection{Vertices of degree at least \texorpdfstring{$q+3$}{q+3}}
\label{sec:large-degree}

\begin{theorem}
\label{thm:large-degree}
Let $q\ge8$ be an integer.  If $G$ has $q^2+q$ vertices,
at least $m_+$ edges, and maximum degree at least $q+3$, then
\[
 \Nfour(G)>q/2.
\]
\end{theorem}

\begin{proof}
Suppose that $Q\le q/2$, and choose a vertex of degree
$D\ge q+3$.  Put $a=n-1=q^2+q-1$.
For $D\le n-1$ and $e(G)\ge m_+$, the quantity $s$ in
Lemma~\ref{lem:neighbourhood-complement} satisfies
\[
 s\ge2m_+-2(n-1)-Q=q^3-3q+4-Q.
\]
Moreover,
\[
 q^3-3q+4-Q-(q-2)a=q^2+2-Q>0.
\]
Thus $s/a>q-2\ge6$, and
Lemma~\ref{lem:neighbourhood-complement} implies
\begin{equation}
 F(D,Q):=
 a\binom{(2m_+-D-a-Q)/a}{2}
 -\binom{n-D}{2}-2Q\le0.
 \label{eq:large-degree-F}
\end{equation}
The replacement of $e(G)$ by $m_+$ is valid by the same
monotonicity.

For fixed $Q$, the coefficient of $D^2$ in $F(D,Q)$ is
$1/(2a)-1/2<0$.  Its minimum on $[q+3,n-1]$ is therefore
attained at an endpoint.  Expanding at the first endpoint gives
\begin{equation}
 2F(q+3,Q)
 =q^2+3q-12-(2q+3)Q+\frac{(2q+Q)^2}{a}.
 \label{eq:large-degree-endpoint}
\end{equation}
The polynomial part is at least $3q/2-12\ge0$.
The positive last term gives \mbox{$F(q+3,Q)>0$}.
At the other endpoint,
\[
 F(n-1,Q)
 \ge a\binom{q-2}{2}-2Q
 \ge a\binom{q-2}{2}-q>0.
\]
This contradicts \eqref{eq:large-degree-F}.
\end{proof}

\subsection{Several vertices of degree \texorpdfstring{$q+2$}{q+2}}
\label{sup:multiple-section}

Throughout this subsection suppose $e(G)=m_+$ and
$\Delta(G)\le q+2$. Write $T=\{v:d(v)=q+2\}$, $t=|T|$, and
$\alpha=\sum_{v\in L}\delta_v^2$.

\begin{lemma}[Positive deficits]
\label{sup:multiple-inputs}
For even $q\ge8$,
\begin{equation}
 \sum_{v\in L}\delta_v=2q-2+t,
 \qquad \alpha\le2q+4t-6+8Q.
 \label{sup:squared-budget}
\end{equation}
If $Q\le q/4$, every two distinct vertices $u,v$ of $T$ have
$c\ge1$ common neighbours, whose total deficit satisfies
\begin{equation}
 W\ge\frac q2-\varepsilon_u-\varepsilon_v,\qquad
 W>\frac q2-2Q+2c-3.
 \label{sup:pair-deficit}
\end{equation}
\end{lemma}

\begin{proof}
Write $h=|H|$, $\ell=|L|$, and $k_v=d_T(v)$.
The degree sum gives $\sum_v\delta_v=2q-2$, while each member
of $T$ has deficit $-1$. This proves the first assertion.
For $v\in L$, the local identity gives
$u_v\ge q\delta_v-1-k_v$.
For $v\in H$, parity gives $u_v\ge1-\varepsilon_v$, since
if $\varepsilon_v=0$, the graph on its odd neighbourhood is
a matching with an isolated vertex.
We weaken this to $u_v\ge1-k_v-\varepsilon_v$.
For $v\in T$, use $u_v\ge0\ge-k_v$.
Since $\sum_vk_v=(q+2)t$, summation yields
\[
 \sum_vu_v\ge q(2q-2)-n+2h-t-\sum_{v\in H}\varepsilon_v.
\]
If $P_2=\sum_v\binom{d(v)}2$, then
\[
 P_2=\binom n2-\frac12\sum_vu_v
       +\sum_{\{x,y\}}(c_{xy}-1)_+
 \le q m_+-h+\frac t2+4Q.
\]
Here $\sum_{\{x,y\}}(c_{xy}-1)_+\le2Q$ and
$\sum_{v\in H}\varepsilon_v\le4Q$.
Expanding $2P_2-2q m_+$ gives
\[
 \alpha+t-(q+1)(2q-2)\le-2h+t+8Q.
\]
Substitute $h=n-\ell-t$ and
$\ell\le2q-2+t$ to obtain \eqref{sup:squared-budget}.

Now suppose $Q\le q/4$. If $c=0$ for a pair in $T$, then $W=0$
and $\lambda=\xi\le2Q$ in \eqref{sup:common-deficit}. This gives
\[
 0\ge q^2+5q-24-(4q-2)Q\ge 11q/2-24>0.
\]
Thus $c\ge1$. Drop the square in \eqref{sup:common-deficit}.
Using $\lambda=\varepsilon_u+\varepsilon_v-2(c-1)$ gives
\begin{align*}
 (2q-3)(W-q/2+\varepsilon_u+\varepsilon_v)
 &\ge(c+5/2)q-c^2+6c-18-4Q\\
 &\ge c(q-c)+3q/2+6c-18\ge0,
\end{align*}
since $1\le c\le1+\sqrt{2Q}\le q$.
Next use $\lambda=\xi\le2Q-c(c-1)$. After subtracting
$(2q-3)(q/2-2Q+2c-3)$, the resulting lower bound becomes
\begin{align*}
 &(2c^2-9c+25/2)q-4c^2+21c-33-4Q\\
 &\qquad\ge(q-8)(2c^2-9c+23/2)+12c^2-51c+59>0,
\end{align*}
since $4Q\le q$ and both quadratics in $c$ are positive.
This proves \eqref{sup:pair-deficit}.
\end{proof}

\begin{theorem}
\label{sup:multiple-explicit}
Let $q\ge256$ be even. If $G$ has $n$ vertices, $m_+$ edges
and maximum degree $q+2$ attained at least twice, then
\[
 4Q\ge q-2.
\]
\end{theorem}

\begin{proof}
Assume $Q\le q/4$. By \eqref{eq:cycle-codegrees} and
\eqref{sup:squared-budget}, we have
\[
 c_{xy}\le K:=1+\sqrt{2Q}\le q/20\quad(x\ne y),\qquad
 \alpha<4q+4t.
\]
We first show that $t\le9$. By \eqref{eq:excess-budget},
at most $16$ members of $T$ have $\varepsilon_v>q/16$.
For each pair among the others, \eqref{sup:pair-deficit}
gives $W\ge3q/8$. If the common neighbour is unique, its
deficit is therefore at least $3q/8$. At most $64\alpha/(9q^2)$
vertices have such a deficit, and each has degree at most $q$.
At most $2Q$ pairs have codegree at least two by
\eqref{eq:cycle-codegrees}.

If $t\ge q/2$, these counts give
\[
 \binom{t-16}2\le2Q+\frac{32}9\alpha
 < t+\frac{32}9\cdot12t<44t,
\]
which is impossible for $t\ge128$. Hence $t<q/2$ and $\alpha<6q$.

Suppose $t\ge10$. Use bars for averages over pairs in $T$.
By~\eqref{sup:pair-deficit},
\[
 \overline W\ge\frac q2-\frac2t\sum_{v\in T}\varepsilon_v
 \ge\frac q2-\frac{8Q}t\ge\frac{3q}{10}.
\]
As $(c-1)^2\le2\binom c2$ for $c\ge1$,
\eqref{eq:cycle-codegrees} and Cauchy--Schwarz give
\[
 \overline c\le1+\sqrt{4Q/\tbinom t2}
 \le1+\sqrt{q/45}\le q/72.
\]
The last inequality holds at $q=256$ and its left side divided
by $q$ decreases with $q$. For each pair we have
$W\le\sqrt{c\alpha}$ by dropping negative deficits and applying
Cauchy--Schwarz on the common neighbourhood. Averaging again,
\[
 (\overline W)^2\le\alpha\,\overline c
 <q^2/12<9q^2/100,
\]
a contradiction. Thus $t\le9$.

We next show that the positive deficits satisfy
\begin{equation}
 \sum_{x\in L}(\delta_x-2)_+\le1.
 \label{sup:above-two}
\end{equation}
Put
\begin{align*}
 \chi&=\sum_{x\in L}\delta_x(\delta_x-1),
 &\omega&=\sum_{x\in L}\delta_xd_L(x),\\
 D_-&=\sum_{v\in H}(2-a_v)_+,
 &D_+&=\sum_{v\in H}(a_v-2)_+.
\end{align*}
By Lemma~\ref{lem:good-vertices}, a vertex $v\in H$ with $a_v<2$
has $\varepsilon_v\ge1$. For such a vertex,
$2-a_v\le1+\varepsilon_v\le2\varepsilon_v$ by
\eqref{eq:local-deficit}. Fix any two distinct vertices $u,v\in T$. The excess at these two vertices is excluded from
$\sum_{x\in H}\varepsilon_x$. Thus \eqref{sup:pair-deficit} gives
\[
 D_-\le2\sum_{x\in H}\varepsilon_x
 \le8Q-2(\varepsilon_u+\varepsilon_v)\le q+2W.
\]
On the other hand,
\begin{align*}
 \sum_{v\in H}a_v
 &=\sum_{x\in L}\delta_xd_H(x)-\sum_{w\in T}d_H(w)\\
 &=q(2q-2+t)-\chi-\omega
   -\sum_{x\in L}\delta_xd_T(x)-\sum_{w\in T}d_H(w)\\
 &\le q(2q-2+t)-\chi-\omega-(q+2)t+2e(G[T]).
\end{align*}
Here the last two sums in the second line count every edge from
$T$ to its complement at least once. Since
$|H|\ge n-(2q-2+t)-t$ and $D_+-D_-=\sum_{v\in H}a_v-2|H|$,
we obtain
\begin{equation}
 D_++\chi+\omega
 \le D_-+2t+2e(G[T])-4\le q+2W+86.
 \label{sup:positive-surplus}
\end{equation}

Let $X=\{x\in L:\delta_x\ge3\}$ and
$s=\sum_{x\in X}(\delta_x-2)$. Then $|X|\le s$ and
$W\le 2c+s\le2K+s$. For each $x\in X$ we have
\[
 \sum_{h\in N(x)\cap H}d_T(h)
 \le\sum_{w\in T}c_{xw}
 \le t+\sqrt{2tQ_x}\le t+\sqrt{tq/2}.
\]
Here we used $(c_{xw}-1)_+^2\le2\binom{c_{xw}}2$ and
Cauchy--Schwarz. For $h\in H$ adjacent to $X$,
\[
 (a_h-2)_+\ge\sum_{x\in X\cap N(h)}(\delta_x-2)-d_T(h).
\]
Summing over these $h$ and using
$d_H(x)\ge q+1-\delta_x-d_L(x)-t$ gives
\begin{align*}
 D_++\chi+\omega
 &\ge s(q-t)-|X|\bigl(t+\sqrt{tq/2}\bigr)
        +\sum_{x\in X}\bigl(2\delta_x-2+2d_L(x)\bigr)\\
 &\ge s\bigl(q-2t-\sqrt{tq/2}\bigr).
\end{align*}
Combining this with \eqref{sup:positive-surplus}, we find
\[
 s\bigl(q-2t-2-\sqrt{tq/2}\bigr)\le q+4K+86.
\]
The coefficient of $s$ is positive. If $s\ge2$, then
$t\le9$ and $K\le1+\sqrt{q/2}$ would give
\[
 q\le130+5\sqrt{2q}<q\qquad(q\ge256).
\]
Indeed $130/q+5\sqrt{2/q}$ decreases and is less than one at
$q=256$. This proves \eqref{sup:above-two}.

We now use the cycles through both high vertices to remove the
last possible unit in \eqref{sup:above-two}. For every distinct
$u,v\in T$ we have
\[
 (c-1)(c-2)\le q/2-\varepsilon_u-\varepsilon_v\le W\le2c+1.
\]
The first inequality follows from \eqref{sup:pair-cycle-budget}
and $2Q\le q/2$. Thus $c\le4$, and every member of $T$ has
excess at least $q/4-9$. Since $5(q/4-9)>q\ge4Q$, this gives
$t\le4$.

Fix one such pair $u,v$ and write $j=2Q-Q_u-Q_v$.
Then $0\le j\le q/2-\varepsilon_u-\varepsilon_v\le9$.
At most $j$ cycles omit one or both of $u,v$, with those
omitting both counted twice in $j$. On $H$,
\[
 (2-a_x)_+\le\varepsilon_x+\mathbf1_{\{u_x=0\}}.
\]
If $u_x=0$, parity of $\sum_{y\in N(x)}c_{xy}$ forces a
neighbour $y$ with $c_{xy}\ge2$. Choose a cycle with $x,y$
opposite. On this cycle $x$ is adjacent in $G$ to all three
other vertices. If it contains both $u,v$, then $x$ is one of
their $c$ common neighbours. Cycles omitting one of $u,v$ have
at most three full vertices, and those omitting both have at
most four. Hence at most $c+3j$ vertices of $H$ have $u_x=0$.
As $\sum_{x\in H}\varepsilon_x\le4Q-Q_u-Q_v=2Q+j$, we get
\[
 D_-\le 2Q+4j+c\le q/2+40.
\]
The first bound in \eqref{sup:positive-surplus} now gives
$D_++\chi+\omega\le q/2+56$. If $s\ge1$, the lower bound above
would give at least $q-8-\sqrt{2q}>q/2+56$. Therefore $s=0$ and
$W\le2c$.

Finally suppose $4Q\le q-4$. In \eqref{sup:two-path-jensen}
we can use the integer bound
\[
 2\binom{b_w}{2}\ge2(q-2)b_w-(q-1)(q-2),
\]
since $(b_w-q+1)(b_w-q+2)\ge0$.
Summing and using the same lower bound on $\sum b_w$ gives
\eqref{sup:common-deficit} with $\Theta$ in place of
$\Theta^2/(n-2)$. Substitute $\Theta=(2-c)q+c+W+\lambda$
and move the left side to the right. Using
$W+\lambda\le2c+q/2-2-c(c-1)$ and $4Q\le q-4$ yields
\[
 0\ge(2q-5)(c-2)(c-3)+2>0,
\]
because $c$ is an integer. Since $q$ is even, $4Q\ge q-2$.
\end{proof}

\subsection{At most one vertex of degree \texorpdfstring{$q+2$}{q+2}}
\label{sec:capped}
\label{sup:one-high-section}

Throughout this subsection $q\ge2$ is even, $e(G)=m_+$,
$\Delta(G)\le q+2$, and $r\in\{0,1\}$ is the number of vertices
of degree $q+2$. Here $r$ counts high vertices only.
If $r=1$, denote this vertex by $z$.
If $r=0$, sets of neighbours of $z$ are understood to be empty,
and quantities counting edges or excess at $z$ are zero.

We first relate the number of full-degree vertices outside $Z_0$
to a sum over the full-degree vertices on four-cycles. The key
estimate will be a bound on how much a single cycle can contribute
to this sum.

\subsubsection{Counting full-degree vertices}

Put $h=|H|$, $B=H\setminus Z_0$, $b=|B|$, and
$C=\{v\in H:\varepsilon_v>0\}$. Define
\begin{align*}
 \sigma&=\sum_{v\in L}(\delta_v-1),
 &\chi&=\sum_{v\in L}\delta_v(\delta_v-1),\\
 \omega&=\sum_{v\in L}\delta_vd_L(v),
 &\tau&=\sum_{v\in N(z)\cap L}(\delta_v-1),\\
 \beta&=\sum_{v\in H}\varepsilon_v,
 &k&=d_H(z).
\end{align*}
Write $\mathcal D=4-2r+2\sigma+\chi+\omega+\tau$.
We have
\begin{align}
 \sum_{v\in L}\delta_v&=2q-2+r,
 & h&=q(q-1)+2-2r+\sigma,\label{sup:parts}\\
 k&\le 1+\tau+\varepsilon_z,
 &\beta+\varepsilon_z&\le4Q,\label{sup:high-budget}\\
 \mathcal D&=\sum_{v\in H}(2-a_v),
 &\sum_{v\in B}u_v&=b-\mathcal D+\beta.\label{sup:bad-mass}
\end{align}
Indeed, \eqref{sup:parts} follows from \eqref{eq:total-deficit},
and \eqref{sup:high-budget} follows from \eqref{eq:excess-budget}
and, for $r=1$, the identity $u_z=1-k+\tau+\varepsilon_z$.
To see \eqref{sup:bad-mass}, count the weighted edges from $L$
to $H$ to obtain
\[
 \sum_{v\in H}a_v
 =\sum_{w\in L}\delta_wd_H(w)-k
 =q(2q-2+r)-\chi-\omega-r(q+2)-\tau.
\]
Subtract this from $2h$ and sum \eqref{eq:local-deficit} over $B$.

Let
\[
 D_-=\sum_{v\in H}(2-a_v)_+,\qquad
 D_+=\sum_{v\in H}(a_v-2)_+,\qquad
 \rho_v=(3-a_v)_+\quad(v\in C).
\]
Only vertices in $C$ contribute to $D_-$, by
Lemma~\ref{lem:good-vertices}. Since $a_v\ge-1$ and
$2-a_v\le1+\varepsilon_v$ on $H$,
\begin{equation}
 \rho_v\le\min\{4,3\varepsilon_v\}\quad(v\in C),
 \qquad D_+=D_--\mathcal D\le2\beta-\mathcal D.
 \label{sup:rho}
\end{equation}
Every vertex of $B\setminus C$ has $a_v\ge3$. In particular
$b\le |C|+D_+\le3\beta-\mathcal D$. We shall also need to count
$b$ together with selected neighbourhood deficits. For $H'\subseteq H$,
\begin{equation}
 b+\sum_{v\in H'}a_v
 \le\sum_{v\in C\setminus H'}\rho_v-\mathcal D+3|H'|.
 \label{sup:marked-bound}
\end{equation}
Indeed, counting $B$ first in $H'$, then in $C\setminus H'$,
and finally outside both sets gives
\[
 b\le |H'|+|C\setminus H'|+\sum_{v\in H\setminus(H'\cup C)}(a_v-2).
\]
In the last sum, each vertex of $B$ contributes at least one
and every other vertex contributes zero. By \eqref{sup:bad-mass},
\[
 \sum_{v\in H\setminus(H'\cup C)}(a_v-2)
 =-\mathcal D+\sum_{v\in H'}(2-a_v)
              +\sum_{v\in C\setminus H'}(2-a_v).
\]
Substitution gives \eqref{sup:marked-bound}.

The commutator restricts the good neighbours of a vertex opposite
a member of $C$ on a four-cycle. Specifically,
\begin{equation}
 v\in C,\quad R_{vw}>0\quad\Longrightarrow\quad d_{Z_0}(w)\le u_v.
 \label{sup:outside-witness}
\end{equation}
This is Lemma~\ref{sp:opposite} with $\delta_v=0$ and $R_{vw}\ge1$.

\subsubsection{Counting the fibres of the partner map}

The next lemma separates the use of good vertices from the
estimates on the remaining full-degree vertices. We shall apply it
twice, with different upper bounds on their number and on $a_v$.

\begin{lemma}
\label{sup:fibre-criterion}
Suppose that $P_0,P_1$ satisfy
\begin{equation}
 b\le P_0-\mathcal D,\qquad
 b+a_x\le P_0-\mathcal D+3,\qquad
 a_x\le P_1-\mathcal D+2\quad(x\in H).
 \label{sup:fibre-hypotheses}
\end{equation}
Then
\begin{equation}
 q\le
 \begin{cases}
 \max\{P_0-2,\ P_0+P_1+Q-6\},& r=0,\\
 \max\{P_0+2,\ P_0+P_1+Q,\ P_0+2Q+1\},& r=1.
 \end{cases}
 \label{sup:fibre-conclusion}
\end{equation}
\end{lemma}

\begin{proof}
Suppose first that a good vertex has a good partner. By
Lemma~\ref{lem:good-vertices}, this is its only good neighbour.
It has at most $2+r$ low neighbours and at most $r$ neighbours
outside $H\cup L$. Thus $q+1\le b+3+2r$ and
$q\le P_0-2+4r$.

Next suppose $f(v)=x\in B$ for some good $v$. Every good neighbour
$y$ of $x$ has $f(y)=x$. Otherwise \eqref{eq:good-commutator}
would give $vf(y)\in E(G)$, producing the four-cycle
$x,y,f(y),v,x$. Its vertices are distinct, since $f(y)=v$
would imply $f(v)=y$, contrary to $x\in B$.
It follows that $d_{Z_0}(x)\le u_x$. As $d_L(x)\le a_x+r$,
\begin{align*}
 q+1
 &\le b-1+a_x+2r+u_x=b+2a_x+\varepsilon_x+2r-2\\
 &\le P_0+P_1+Q+3+2r-2\mathcal D.
\end{align*}
Using $\mathcal D\ge4-2r$ gives $q\le P_0+P_1+Q-6+6r$.

It remains to consider the case $f(Z_0)\cap H=\varnothing$.
Put
\[
 Z=Z_0\setminus N(z),\qquad \mu=h-|Z|,\qquad
 X=f(Z)\subseteq L,\qquad Y=L\setminus X.
\]
Then
\begin{equation}
 \mu\le b+k\le
 \begin{cases}
 P_0-4,&r=0,\\
 P_0+Q-1,&r=1,
 \end{cases}
 \label{sup:improved-fibre-deficit}
\end{equation}
by \eqref{sup:high-budget} and $\mathcal D\ge4-2r+\tau$.
Every $u\in Z$ has exactly one neighbour in $X$, namely $f(u)$.
Indeed, if $u$ is adjacent to $f(v)\ne f(u)$ for some $v\in Z$,
then $v$ is adjacent to $f(u)$ by \eqref{eq:good-commutator}.
This creates a four-cycle through $u$.

The low neighbours of $u\in Z$ have total deficit two.
If $\delta_{f(u)}=1$, then $u$ has one further low neighbour,
of deficit one in $Y$. No two such vertices use the same pair
in $X\times Y$. If $\delta_{f(u)}=2$, its partner has degree
$q-1$, so at most $q-1$ vertices belong to that fibre. With
$x_i=|\{a\in X:\delta_a=i\}|$ and $y_1=|\{a\in Y:\delta_a=1\}|$,
we obtain
\begin{equation}
 |Z|\le x_1y_1+(q-1)x_2,\qquad x_1+y_1+2x_2\le2q-2+r.
 \label{sup:fibre-capacity}
\end{equation}
If $r=0$, this gives
\[
 |Z|\le(q-1-x_2)^2+(q-1)x_2
       =(q-1)^2-x_2(q-1-x_2)\le(q-1)^2.
\]
Hence $\mu\ge q+1$ and $q\le P_0-5$.

Assume henceforth that $r=1$. If $\sigma\ge1$ and $x_2\ge1$,
the integer product bound in \eqref{sup:fibre-capacity} gives
\[
 |Z|\le(q-x_2)(q-1-x_2)+(q-1)x_2
      =q(q-1)-x_2(q-x_2)\le q(q-1)-(q-1).
\]
If $\sigma\ge1$ and $x_2=0$, some vertex of $Y$ has deficit
at least two, so $x_1+y_1\le2q-3$ and
$|Z|\le(q-1)(q-2)$. In either case $\mu\ge q$ by
\eqref{sup:parts}. Whenever $\mu\ge q$,
\eqref{sup:improved-fibre-deficit} yields $q\le P_0+Q-1$.

We may therefore take $\sigma=0$ and $\mu<q$.
Now $|L|=2q-1$, $h=q(q-1)$ and $k\le1+\varepsilon_z$.
The pairs corresponding to $Z$ are the edges of a simple
bipartite graph on $X,Y$, with maximum degree at most $q$.
If either part had size at most $q-2$, then $|Z|\le q(q-2)$,
contrary to $\mu<q$. Thus the part sizes are $q$ and $q-1$,
and $\mu$ counts the missing pairs.

Put $i=|N(z)\cap X|$ and $j=|N(z)\cap Y|$. All $ij$ pairs
between these two sets are missing, since a vertex of $Z$
supporting such a pair would lie on a four-cycle with $z$.
If $i,j\ge1$, then
\[
 \mu\ge ij\ge i+j-1=q+1-k\ge q-Q,
\]
which gives $q\le P_0+2Q-1$.

Finally suppose at most one part meets $N(z)$. Then
$q+2-k=i+j\le q$, so $k\ge2$. Choose $w\in N(z)\cap H$.
The pairs corresponding to $N(w)\cap Z$ form a matching,
since two with a common coordinate would give a four-cycle
through a good vertex. Neither coordinate can lie in $N(z)$,
since a neighbour $u\in Z$ of $w$ with such a coordinate $a$
would give the cycle $z,w,u,a,z$. The part containing all
$i+j$ neighbours of $z$ in $L$ has at most $q$ vertices. Hence
$d_Z(w)\le q-(i+j)=k-2$. As $w\notin Z$ and $d_L(w)=a_w+1$,
\begin{align*}
 q+1&\le (\mu-1)+1+d_L(w)+d_Z(w)\\
    &\le b+a_w+2k-1
     \le P_0-\mathcal D+3+2(1+Q)-1
     \le P_0+2Q+2.
\end{align*}
This proves \eqref{sup:fibre-conclusion}.
\end{proof}

\subsubsection{Bounds for all even orders}

\begin{proposition}
\label{thm:capped}
\label{sup:one-high}
For even $q\ge2$ and $r\in\{0,1\}$ as above,
\begin{equation}
 12Q\ge q+5-6r.
 \label{eq:capped-bound}
\end{equation}
\end{proposition}

\begin{proof}
Suppose that $u_v\le1$ for some $v\in B$, and that $R_{vw}>0$
for some $w\in H\cup L$. Then $d_{Z_0}(w)\le1$ by
\eqref{sup:outside-witness}. If $w\in H$, then $w\in C$.
Taking $H'=\{w\}$ in \eqref{sup:marked-bound} gives
$b+a_w\le3(\beta-\varepsilon_w)-\mathcal D+3\le3\beta-\mathcal D$.
Thus
\[
 q+1\le 1+(b-1)+a_w+2r\le12Q-4+4r,
\]
as needed. If $w\in L$, we have
$\delta_w+d_L(w)\le1+2\sigma+\chi+\omega\le\mathcal D-3+2r$.
Using $b\le3\beta-\mathcal D$ and $\beta\le4Q-1$ gives
\[
 q+1\le1+b+\delta_w+d_L(w)+r\le12Q-5+3r.
\]

We may now assume that all excess at any $v\in B$ with $u_v\le1$
comes from $z$. Such a $v$ necessarily belongs to $C$, since
$\varepsilon_v=0$ would force $a_v\le2$ and make it good.
Consequently
\[
 \lambda:=\sum_{v\in B}(2-u_v)_+\le2\varepsilon_z.
\]
Summing $u_v\ge2-(2-u_v)_+$ over $B$ and over $B\setminus\{x\}$
for $x\in B$, respectively, and using \eqref{sup:bad-mass}, gives
\[
 b\le\beta+\lambda-\mathcal D,\qquad
 b+u_x\le\beta+\lambda-\mathcal D+2.
\]
Since $\beta+\lambda\le(4+r)Q$ and $a_x\le u_x+1$, these imply
the first two inequalities of \eqref{sup:fibre-hypotheses} with
$P_0=(4+r)Q$. For $x\in Z_0$ the second follows from $a_x=2$.
Also $b\ge1$ because $\mathcal D>0$, so we may take $P_1=P_0$.
Lemma~\ref{sup:fibre-criterion} now gives
\[
 q\le
 \begin{cases}
 \max\{4Q-2,9Q-6\},&r=0,\\
 \max\{5Q+2,11Q,7Q+1\},&r=1.
 \end{cases}
\]
Here $Q\ge1$ since $\mathcal D\le2\beta\le8Q$.
Both estimates imply \eqref{eq:capped-bound}.
\end{proof}

\subsubsection{Locating opposite vertices}

The weight $\rho_v$ vanishes at a full-degree vertex on a
four-cycle if its neighbourhood deficit is at least three.
By \eqref{eq:local-deficit}, a vertex $v\in C$ with positive
weight has $u_v\le Q+1$. Thus \eqref{sup:outside-witness}
restricts the vertices opposite $v$ to a small set.

\begin{theorem}
\label{sup:few-high}
Suppose that $q\ge256$ is even and $G$ has $n$ vertices, $m_+$
edges and maximum degree at most $q+2$, with at most one vertex of
degree $q+2$. Then
\[
 4Q\ge q-2.
\]
\end{theorem}

\begin{proof}
We may assume $Q\le q/4$. By \eqref{eq:cycle-codegrees} every
codegree is at most $K=1+\sqrt{2Q}\le q/20$.
For any $J\subseteq H\cup L$ with $j=|J|$ we have
\begin{equation}
 j(q+1)\le
 \sum_{v\in C\setminus J}\rho_v+4j-1
 +\sum_{w\in J}d_{Z_0}(w)+\binom j2 K.
 \label{sup:packing}
\end{equation}
Indeed, writing $J_H=J\cap H$ and $J_L=J\cap L$,
the first two terms of inclusion--exclusion give
\[
 j(q+1)-\sum_{w\in J_L}\delta_w-\binom j2 K
 \le\left|\bigcup_{w\in J}N(w)\right|.
\]
The union contains at most $b$ vertices of $B$ and at most one
vertex outside $H\cup L$. Thus its size is at most
\[
 b+1+\sum_{w\in J}d_{Z_0}(w)
     +\sum_{w\in J_H}(a_w+1)+\sum_{w\in J_L}d_L(w).
\]
Use \eqref{sup:marked-bound} with $H'=J_H$ and the inequality
\[
 \sum_{w\in J_L}\bigl(\delta_w+d_L(w)\bigr)
 \le |J_L|+2\sigma+\chi+\omega\le |J_L|+\mathcal D-2
\]
to obtain \eqref{sup:packing}.

Define
\[
 S=\{w\in H\cup L:d_{Z_0}(w)\le Q+1\},\qquad
 E=\{v\in B:u_v>Q+1\},\qquad s=|S|,\quad e=|E|.
\]
For $v\in E$ we have $a_v=u_v+1-\varepsilon_v\ge3$,
so every vertex of $C\cap E$ has weight zero.
If $S$ contained five vertices, \eqref{sup:packing} applied to
those five, together with $\sum_{v\in C}\rho_v\le3\beta\le3q$,
would give
\[
 5(q+1)\le3q+19+5(Q+1)+10K\le3q+19+5(q/4+1)+q/2,
\]
which is impossible. Hence $s\le4$.

\paragraph{How much can one cycle contribute?}
Put $P=C\setminus(S\cup E)$ and let $T$ consist of $S$ together
with $z$ if $r=1$. By \eqref{sup:outside-witness}, every vertex
opposite a member of $P$ on a four-cycle belongs to $T$.
As $P\cap T=\varnothing$, no four-cycle contains more than two
vertices of $P$. Also, any two distinct vertices of $P$ have at
most one common neighbour, since otherwise they would be opposite
on a four-cycle.

We claim that
\begin{equation}
 \sum_{v\in P}\rho_v\le4Q+\binom{s+1}2.
 \label{sup:weight-by-cycle}
\end{equation}
If $\varepsilon_v\ge2$ then $\rho_v\le4\le2Q_v$.
If $\varepsilon_v=1$ and $u_v\ge1$, then $a_v=u_v\ge1$ and
again $\rho_v\le2Q_v$. The only remaining case has
$\varepsilon_v=1$ and $u_v=0$. Such a vertex $v$ has $\rho_v=3$
and lies in a unique four-cycle. If $t$ is opposite $v$ on that
cycle, all codegrees at $v$ are one except $c_{vt}=2$. Since
$\sum_{x\in N(v)}c_{vx}$ is even whereas $q+1$ is odd, $v$ is
adjacent to $t$.

For every $v\in P$ distribute $\rho_v$ equally among its $Q_v$
cycles. A cycle containing just one member of $P$ receives at
most three. A cycle with two receives at most four plus one
for each of its members of $P$ with $\varepsilon_v=1$ and $u_v=0$.
Each such member is adjacent to both distinct opposite vertices
in $T$, one by the parity argument and the other by a cycle edge.
No pair in $T$ can be used in this way by two vertices of $P$,
since those two vertices would have two common neighbours.
There are at most $\binom{s+1}{2}$ pairs in $T$, proving
\eqref{sup:weight-by-cycle}.

\paragraph{A nonempty set $S$.}
If $s\ge1$, apply \eqref{sup:packing} with $J=S$. Since
$\rho_v=0$ on $C\cap E$, \eqref{sup:weight-by-cycle} gives
\begin{equation}
 s(q+1)\le4Q+\binom{s+1}2+4s-1
       +\sum_{w\in S}d_{Z_0}(w)+\binom s2K.
 \label{sup:packing-S}
\end{equation}
For $2\le s\le4$, this gives
$3sq/4\le q+10+15+6q/20$, which is impossible.
Thus $S=\{w\}$. We can save one unit in
\eqref{sup:packing-S}. If $w\in B$, then $w$ has at most $b-1$
neighbours in $B$, so the bound in \eqref{sup:packing} becomes
$q+1\le\sum_{v\in P}\rho_v+d_{Z_0}(w)+2$.
If $w\in L$, its proof already gives
$q+1\le\sum_{v\in P}\rho_v+d_{Z_0}(w)$ since
$\delta_w+d_L(w)\le\mathcal D-1$. If $w\in Z_0$, it lies on
no cycle, so the extra unit for a pair in $T$ in
\eqref{sup:weight-by-cycle} never occurs. Thus in every case
\[
 q+1\le4Q+3+d_{Z_0}(w).
\]
If $d_{Z_0}(w)\le1$, this gives $q\le4Q+3$.

Suppose $d_{Z_0}(w)\ge2$. Any $v\in P$ with
$R_{vw}>0$ has $u_v\ge2$ by \eqref{sup:outside-witness}. Hence
\[
 \rho_v=(2+\varepsilon_v-u_v)_+\le\varepsilon_v\le Q_v.
\]
Such a vertex contributes at most one per cycle. A cycle with
two vertices of $P$ must have $w$ opposite one of them, since
its two opposite vertices in $T$ are distinct. The other member
of $P$ contributes at most two, except for the possible extra
unit in the proof of \eqref{sup:weight-by-cycle}. Since $s=1$,
at most one such extra unit occurs in total, and none occurs if
$w\in Z_0$. A cycle with only
one member of $P$ still receives at most three. We conclude that
$\sum_{v\in P}\rho_v\le3Q+1$. Using the same one-unit saving as above gives
\[
 q+1\le3Q+3+(Q+1)=4Q+4.
\]
Thus $q\le4Q+3$ whenever $S$ is nonempty. As $q$ is even,
this gives $q\le4Q+2$.

\paragraph{An empty set $S$.}
Now $P=C\setminus E$. Every four-cycle through a member of $P$
has $z$ as the opposite vertex, so $\sum_{v\in P}Q_v\le Q$.
In particular, $P$ is empty if $r=0$.

Consider a vertex $v\in P$ with $u_v=0$. We have
$a_v=1-\varepsilon_v\ge-1$, so $\varepsilon_v\le2$.
All codegrees at $v$ equal one except $c_{vz}=1+\varepsilon_v$.
Neighbourhood parity forces $vz$ to be an edge and
$\varepsilon_v$ to be odd. Thus $\varepsilon_v=1$ and $a_v=0$.
As $z$ contributes $-1$ to $a_v$, the vertex $v$ has just one low
neighbour. Among the two common neighbours of $v,z$ there must
therefore be some $x\in H$. On the resulting four-cycle, $x$ is
opposite the other common neighbour, which differs from $z$.
Thus $x\in C\setminus P\subseteq E$. Distinct vertices $v$ require
distinct choices of $x$, since otherwise two members of $P$ would
share both $z$ and $x$. At most $e$ vertices of $P$ have $u_v=0$.

For $v\in P$, the local deficit identity gives
$(2-a_v)_+\le\varepsilon_v+\mathbf1_{\{u_v=0\}}$.
Put $\beta_E=\sum_{v\in E}\varepsilon_v$. Since $S$ is empty,
\begin{equation}
 D_-=\sum_{v\in P}(2-a_v)_+
 \le\sum_{v\in P}\varepsilon_v+e=\beta-\beta_E+e.
 \label{sup:empty-negative}
\end{equation}
Every $v\in E$ has $u_v\ge Q+2$ and $a_v\ge3$. Summing
\eqref{eq:local-deficit} over $E$ therefore gives
\begin{align*}
 (Q+2)e\le\sum_{v\in E}u_v
 &= e+\beta_E+\sum_{v\in E}(a_v-2)\\
 &\le e+\beta_E+D_+
 \le 2e+\beta-\mathcal D
 \le 2e+4Q-\mathcal D.
\end{align*}
Since $\mathcal D>0$, we have $e\le3$.

In fact $e\le1$. The last display gives $Qe+\mathcal D\le\beta$.
If $e=3$, a cycle meeting $P$ contains $z$ and hence at most
three full vertices, and a cycle avoiding $P$ has all its full
vertices in $E$. Thus $\beta\le3Q$, a contradiction.
If $e=2$, the only cycles with more than two full vertices consist
of $z$, a member of $P$ opposite $z$, and both vertices of $E$.
There is at most one such cycle. Indeed, two different members
of $P$ cannot have both vertices of $E$ as common neighbours,
and a fixed member of $P$ with these two common neighbours
determines just one such cycle. Thus $\beta\le2Q+1$, impossible
since $\mathcal D\ge2$.

By \eqref{sup:empty-negative} and $\sum_{v\in P}Q_v\le Q$,
we have $D_-\le Q+e$ and
\[
 \sum_{v\in C}\rho_v=\sum_{v\in P}\rho_v
 \le |P|+D_-\le2Q+e.
\]
Apply \eqref{sup:marked-bound} first with $H'=\varnothing$ and
then with $H'=\{x\}$. Together with $a_x\le D_++2$ these bounds
give \eqref{sup:fibre-hypotheses} with $P_0=2Q+e$ and $P_1=Q+e$.
Since $\mathcal D\le2\beta\le8Q$ we have $Q\ge1$.
Lemma~\ref{sup:fibre-criterion} yields
\[
 q\le\max\{2Q+e+2,\ 4Q+2e,\ 4Q+e+1\}\le4Q+2.
\]
This proves the theorem.
\end{proof}

\subsection{Combining the degree cases}
\label{sup:global-section}

\begin{proof}[Proof of Theorem~\ref{thm:finite}]
Take a spanning subgraph $G_0$ with exactly $m_+$ edges.
If $\Delta(G_0)\ge q+3$, Theorem~\ref{thm:large-degree} gives
$\Nfour(G_0)>q/2$. Otherwise $4\Nfour(G_0)\ge q-2$ by
Theorem~\ref{sup:multiple-explicit} if at least two vertices have
degree $q+2$ and by Theorem~\ref{sup:few-high} if at most one does.
Every four-cycle in $G_0$ is present in $G$, giving the first
assertion. If $q$ is a power of two, $4$ divides $q$ and
$\lceil(q-2)/4\rceil=q/4$. Apply the extremal bound with
equality and Proposition~\ref{prop:upper-construction} to obtain
the stated bounds on $h(n)$.
\end{proof}

\section{Further questions}
\label{sec:questions}

\begin{question}
\label{question:sharp}
For which powers of two $4\le q<2^{40}$ does $h(q^2+q)=q-1$?
\end{question}

Theorem~\ref{thm:finite} gives $h(q^2+q)\ge q/4$ for the powers
of two starting at $256$. A counterexample to equality for
$q\ge16$ would have to omit at least $q-1$ edges of every
extremal graph, by Corollary~\ref{cor:counterexample-distance}.
The obstruction in the proof of Theorem~\ref{thm:main} at small
orders is the need to recover the plane after deleting edges.

\begin{question}
For powers of two $q$, how far can the exact minimum $r(q-1)$
at $m_0+r$ edges extend as $r$ grows with $q$?
\end{question}

Theorem~\ref{thm:main} covers $1\le r\le q^{1/4}/1024$.
Corollary~\ref{cor:max-add} supplies examples up to $3q/2-2$.
For $a>r$ edges outside a given host, the difference between the
lower bound of Theorem~\ref{thm:linear-edit-range} and $r(q-1)$
is $(a-r)(q-1-a)$. It is positive only for $r<a<q-1$.
Once $r\ge q-2$ there is no integer in this interval.

\begin{question}
For powers of two $q$, how large can $b_0(q)$ be if every $C_4$-free
graph on $q^2+q$ vertices with $m_0-b$ edges must have a
polarity host whenever $0\le b\le b_0(q)$?
\end{question}

Theorem~\ref{stab:main} gives a range of order $q^{1/4}$.
Proposition~\ref{prop:recover-host} gives uniqueness whenever a
host exists up to $b=q-2$. A stronger existence result could
reduce the order required for the exact count, since the proof of
Proposition~\ref{sp:cover} already supplies a transversal before
the plane is recovered.

\appendix

\section{Incidence completion}
\label{inc:general-incidence-section}

Our incidence systems have nearly $N$ indexed lines, and each point
lies on $q+1$ lines. To complete such a system, we pass to its
dual and use disjointness of the indexed lines to recover the missing
pencils. A matching in a graph of exceptional pairs controls how
many indices we have to set aside. This gives a uniform bound
without any hypothesis on the maximum degree of the uncovered-pair
graph.

\subsection{Two completion tools}

We use the following form of Metsch's clique theorem
\cite[Result~2.2]{Metsch1995Grassmann}, also stated explicitly in
\cite[Theorem~2.7]{Kivva2021Spectral}.
Let $\lambda_1,\lambda_2,\mu$ be positive integers.
Suppose a connected graph has between $\lambda_1$ and $\lambda_2$
common neighbours at every adjacent pair, at most $\mu$ common
neighbours at every nonadjacent pair, and maximum degree at most $k$.
If an integer $s\ge1$ satisfies
\begin{equation}
 2\lambda_1-\lambda_2>(2s-1)(\mu-1)-1,
 \qquad
 k<(s+1)(\lambda_1+1)-\frac{s(s+1)}2(\mu-1),
 \label{geo:Metsch-conditions}
\end{equation}
then the maximal cliques of size at least
$\lambda_1+2-(s-1)(\mu-1)$ cover every edge exactly once,
and each vertex lies in at most $s$ of them.
We apply this statement separately to connected components.

The next lemma completes a linear space when few points are missing.
In a linear space, every two distinct points lie on exactly one
line and each line contains at least two points.

\begin{lemma}[Adding missing points]
\label{inc:adjoin-missing-points}
Let $q\ge2$ and $r\ge0$ be integers with $q>r^2$.
A linear space on $N-r$ points in which every point lies on exactly
$q+1$ lines extends to a projective plane of order $q$ by adjoining
$r$ points.
\end{lemma}

\begin{proof}
Write $n'=N-r$, let $m'$ be the number of lines and put
$e_\ell=q+1-|\ell|$.
Every line omits a point, since a line containing all points would
be the only line. The lines joining an outside point to the points
of $\ell$ are distinct, so $e_\ell\ge0$. At each point $x$,
\[
 \sum_{\ell\ni x}e_\ell=q(q+1)-(n'-1)=r.
\]
In particular $e_\ell\le r$. Counting incidences and then summing
the last identity over $x$ gives
\[
 \sum_\ell e_\ell=(m'-n')(q+1),\qquad
 \sum_\ell e_\ell^2=(m'-n')(q+1)^2-n'r.
\]
If $m'\le N-1$, the second expression is at most
$r(q+r)-(q+1)^2<0$.
If $m'\ge N+1$, then
\[
 \sum_\ell e_\ell(e_\ell-r)
 \ge (r+1)(q+1)(q+1-r)-n'r
 = (q+1)^2-r^2q-r>0,
\]
again impossible. Thus $m'=N$, and
\[
 \sum_\ell e_\ell=r(q+1),\qquad
 \sum_\ell e_\ell(e_\ell-1)=r(r-1).
\]

For $r>0$, some line $\ell$ has $e_\ell=1$, since otherwise
the second sum would be at least the first. This line has $q$
points and meets exactly $q^2$ other lines, leaving $q$ lines
disjoint from it. Each point outside $\ell$ lies on exactly one
of those lines, as its other $q$ lines meet $\ell$ in distinct
points. Thus $\ell$ and the $q$ lines disjoint from it partition
the point set. Adjoin one new point to all $q+1$ lines of this
partition. Each pair still lies on a unique line and all point
degrees are still $q+1$. Iteration reduces to $r=0$, when every
line has size $q+1$ and meets all $N-1$ other lines. This is a
projective plane of order $q$.
\end{proof}

\subsection{Packing and completion}

We use indexed subsets as lines. Empty and singleton lines are
allowed both in the initial system and after restriction. Distinct
indices are required to have at most one point in common. Before applying
Lemma~\ref{inc:adjoin-missing-points}, we construct a finite linear space in which
every pair of points lies on exactly one line and every line has
at least two points.

\begin{lemma}[The general packing identity and the shortest line]
\label{inc:general-packing}
Let $s\ge1$ and $t\ge0$ be integers, put $N=q^2+q+1$, and suppose a
finite partial linear space has
\[
 m=N-s,\qquad
 b=N-s(q+1)+\binom{s}{2}-t
   =q^2-(s-1)q+\beta,
 \qquad \beta=\frac{(s-1)(s-2)}2-t,
\]
indexed lines and points respectively.  Every point is to lie on
exactly $q+1$ indexed lines.  Distinct indexed lines intersect in at
most one point.  Write $r_v$ for their sizes, and $u$ for the number
of uncovered unordered point pairs.  Then
\begin{equation}
 2u+\sum_v(r_v-q+s-1)(r_v-q+s-2)=2tq+C_{s,t},
 \label{inc:general-packing-identity}
\end{equation}
where
\[
 C_{s,t}=\beta^2+(2s-3)\beta-(s-1)^2(s-2).
\]
If $q\ge s^4+2s^3+1$, then every indexed line has size at least
\begin{equation}
 r_v\ge q-s+1-t.
 \label{inc:automatic-minline}
\end{equation}
In particular, for fixed $s,t$ and sufficiently large $q$, the
number of uncovered pairs is at most $(t+1)q$.
\end{lemma}

\begin{proof}
We have $\sum_v r_v=b(q+1)$ and
$\sum_vr_v(r_v-1)=b(b-1)-2u$.  Expanding the left side of
\eqref{inc:general-packing-identity} gives the stated identity.
Every summand is a product of two consecutive integers, hence is
nonnegative.  This proves the last assertion once $q>|C_{s,t}|$.

Fix an indexed line of size $r$, delete this line and all its points,
and restrict every other indexed line to the remaining points.
The new counts are $m'=N-s-1$ and $b'=b-r$.  Each remaining point
still has degree $q+1$.  The pair count and Cauchy's inequality give
\[
 \frac{b'^2(q+1)^2}{m'}
 \le\sum_v(r'_v)^2\le b'(b'+q).
\]
If $b'=0$, the claimed lower bound on $r$ is immediate.  Otherwise
\[
 b'\le\frac{q(q^2+q-s)}{q+s+1}
     =q^2-sq+s^2-\frac{s^2(s+1)}{q+s+1}
     <q^2-sq+s^2.
\]
Suppose $b'>q^2-sq+s(s-1)/2$, and write $b'=q^2-sq+\beta'$.
Then
\[
 \frac{s(s-1)}2+1\le\beta'\le s^2-1.
\]
The same packing expansion, with $s+1$ in place of $s$, is
\[
 2u'+\sum_v(r'_v-q+s)(r'_v-q+s-1)
 =[s(s-1)-2\beta']q
   +\beta'^2+(2s-1)\beta'-s^2(s-1).
\]
Its right side is at most $-2q+s^4+2s^3<0$, while its left side is
nonnegative.  Thus $b'\le q^2-sq+s(s-1)/2$, and subtracting this
from $b$ gives \eqref{inc:automatic-minline}.
\end{proof}

\begin{theorem}[Incidence completion]
\label{inc:fixed-parameter-completion}
Let $s\ge1$ and $t\ge0$ be integers. Put $K=s+t$ and suppose
\begin{equation}
 q\ge16(K+1)^4.
 \label{inc:completion-packing}
\end{equation}
Let a partial linear space have
\[
 |\mathcal L|=N-s,\qquad
 |P|=N-s(q+1)+\binom{s}{2}-t,
\]
with every point on exactly $q+1$ indexed lines and any two
distinct indexed lines meeting in at most one point.
Then every pair of points lies on an indexed line, and the entire
incidence structure embeds in a projective plane of order $q$.
The embedding sends distinct indices to distinct lines and
preserves both incidence and nonincidence.
\end{theorem}

\begin{proof}
Retain $b=|P|$, $\beta$ and $C_{s,t}$ from
Lemma~\ref{inc:general-packing}. Write $J=K+1$, let $I$ be the
index set of the lines, and write $S_v$ for the line indexed by
$v$. Let $U$ be the graph of uncovered pairs of points.
Since $s,t<J$, we have $|\beta|\le J^2$ and
$|C_{s,t}|\le J^4+3J^3<q$. Also $q\ge s^4+2s^3+1$.
The packing lemma gives
\[
 e(U)\le tq+\tfrac12 C_{s,t}<(t+\tfrac12)q,\qquad
 |S_v|\ge q+1-K.
\]
The $|S_v|$ points of $S_v$ account for $q|S_v|$ other lines
meeting it. Thus $1+q|S_v|\le N-s$, which gives
\begin{equation}
 1\le d_v:=q+1-|S_v|\le K.
 \label{inc:general-line-deficits}
\end{equation}

\paragraph{Disjoint lines.}
Let $R$ be the graph on the line indices in which adjacency means
disjointness.  For disjoint point sets $X,Y$, let $h(X,Y)$ count
uncovered pairs with one end in each.  Direct inclusion--exclusion gives
\begin{align}
 d_R(v)&=qd_v-s,\label{inc:R-degree}\\
 |N_R(v)\cap N_R(w)|
 &=q-s-1+(d_v-1)(d_w-1)-h(S_v,S_w)
       &&(vw\in E(R)).\label{inc:R-adj}
\end{align}
For distinct nonadjacent indices $v,w$, write
$S_v\cap S_w=\{p\}$. Then
\begin{equation}
 |N_R(v)\cap N_R(w)|
 =d_vd_w-s-h(S_v\setminus\{p\},S_w\setminus\{p\}).
 \label{inc:R-nonadj}
\end{equation}
In particular, nonadjacent codegrees are at most $\mu=K^2$.
For the adjacent case, the lines meeting both $S_v$ and $S_w$
correspond to the covered pairs in $S_v\times S_w$.
In the nonadjacent case we count first the $q+1$ lines through $p$,
then the lines corresponding to covered pairs off $p$. These two
counts give the displayed formulas by inclusion--exclusion.

Call an edge $vw$ of $R$ exceptional if
$h(S_v,S_w)\ge q/(2J)$. For two edges with four distinct
indices, the corresponding sets of uncovered pairs have at most
two members in common. Indeed, there are two ways to match the
endpoints of the edges, and each matched pair of lines meets in
at most one point.
If there were a matching of $M'=2J(t+1)$ exceptional edges,
inclusion--exclusion would give
\begin{equation}
 e(U)\ge M'\frac{q}{2J}-2\binom{M'}2
       >(t+\tfrac12)q,
 \label{inc:completion-bad-pairs}
\end{equation}
since $(M')^2\le4J^4<q/2$.
Take the endpoints of a maximal matching of exceptional edges as
the set $Y$. It meets every exceptional edge, and
\begin{equation}
 |Y|\le Y_0:=4J(t+1),\qquad s+Y_0+2\le4J^2.
 \label{inc:removed-indices}
\end{equation}
Here $t+1\le J-1$ and $s\le J-1$.

\paragraph{The number of cliques through an index.}
In the graph $R_0=R-Y$,
\begin{equation}
 qd_v-s-Y_0\le d_{R_0}(v)\le qd_v-s.
 \label{inc:R0-degree}
\end{equation}
Its adjacent codegrees lie between
\[
 \lambda_1=\lfloor(1-1/(2J))q\rfloor-(s+1+Y_0),
 \qquad\lambda_2=q+K^2,
\]
while its nonadjacent codegrees are at most $\mu$.
In particular $\lambda_1\ge(1-1/(2J))q-4J^2>0$.
For the clique-count parameter $K$ and maximum-degree bound $Kq$,
the two conditions in \eqref{geo:Metsch-conditions} follow from
\begin{align}
 2\lambda_1-\lambda_2
 &\ge q/2-9J^2>2J^3>(2K-1)(\mu-1)-1,\label{inc:metsch-bound-one}\\
 J(\lambda_1+1)-\tfrac12 KJ(\mu-1)-Kq
 &\ge q/2-4J^3-\tfrac12J^4>0.\label{inc:metsch-bound-two}
\end{align}
These estimates use $J\ge2$ and $q\ge16J^4$.
There are no isolated vertices by \eqref{inc:R0-degree}.
Applying Metsch's theorem to each component gives a family
$\mathcal K$ of cliques covering every edge exactly once. Every
member $C$ of this family satisfies
\begin{equation}
 (1-1/(2J))q-4J^2-J^3\le |C|\le q+t.
 \label{inc:initial-cliques}
\end{equation}
The lower bound follows from the theorem. For the upper bound,
the lines indexed by $C$ are disjoint, so $|C|(q+1-K)\le b$.
On the other hand,
\[
 (q+t+1)(q+1-K)-b=q-\beta-(t+1)(K-1)>0.
\]

Let $k_v$ be the number of members of $\mathcal K$ through $v$.
Their contributions $|C|-1$ sum to $d_{R_0}(v)$.
If $k_v\le d_v-1$, this sum is at most
$(d_v-1)(q+t-1)<qd_v-s-Y_0$, since
$(K-1)t+s+Y_0<5J^2<q$. If $k_v\ge d_v+1$, then
\[
 d_{R_0}(v)-qd_v
 \ge q/2-J(4J^2+J^3+1)>0
\]
by \eqref{inc:initial-cliques} and $d_v+1\le J$.
Both cases contradict \eqref{inc:R0-degree}. Hence
\begin{equation}
 k_v=d_v\qquad(v\in I\setminus Y).
 \label{inc:exact-clique-count}
\end{equation}

\paragraph{Completing the dual space.}
On the point set $I\setminus Y$, take as lines the members of
$\mathcal K$ and the restricted pencils
\[
 L_p=\{v\in I\setminus Y:p\in S_v\}\qquad(p\in P).
\]
Each restricted pencil contains at least $q+1-Y_0$ indices.
Thus both types of lines have at least two points, and they are
all distinct. Two indices whose original lines intersect belong
to the unique pencil of their intersection point. Two disjoint
lines give indices in a unique clique. The result is a linear space,
and \eqref{inc:exact-clique-count} gives point degree
$|S_v|+d_v=q+1$ throughout.
The number of missing points is $r=s+|Y|<4J^2$.
Since $q>r^2$, Lemma~\ref{inc:adjoin-missing-points} embeds this
space in a projective plane of order $q$.

\paragraph{Restoring the indices.}
Write $p_v$ for the assigned point of $v\in I\setminus Y$ and
$\ell_p$ for the plane line of $L_p$.  Each $\ell_p$ contains at
most $Y_0$ points outside the assigned set.
For a deleted index $v\in Y$, the at least $q+1-K$ distinct lines
$\ell_p$, $p\in S_v$, intersect pairwise outside that set.
Since $q-K>Y_0(Y_0-1)$ by \eqref{inc:removed-indices} and
\eqref{inc:completion-packing}, Lemma~\ref{struct:bounded-pencil}
assigns their common point to $v$.
Two deleted indices cannot receive the same point. Their line
families share at most one member and together would have at least
$2(q+1-K)-1>q+1$ distinct lines.
Thus all original indexed lines have distinct point images.
For each $p\in P$, its $q+1$ prescribed indexed-line points now
fill $\ell_p$.  The intersection of two such plane lines is
therefore an assigned indexed-line point, so the original two
points are covered by a line.  Hence $U$ is empty.  Dualizing the
plane embeds the entire original incidence structure.
\end{proof}

\section{Polarity extension}
\label{geo:polarity-extension-section}

\subsection{A matrix criterion for unique extension}
\label{geo:gram-extension-section}

F\"uredi's partial-symmetry criterion, recalled in
\cite[Lemma~2.1]{HeMaYang2023}, assumes symmetry of every
entry involving a sufficiently large prescribed set of indices.
The following lemma starts with a symmetric principal block
and determines the omitted point--line matching.

\begin{lemma}[Extending symmetric incidence across finitely many omissions]
\label{geo:gram-polarity-extension}
Let $\Pi$ be a projective plane of order $q$, put $N=q^2+q+1$,
and let $s\ge1$ with $q\ge2s$.
Suppose $p_1,\ldots,p_{N-s}$ are distinct points and
$\ell_1,\ldots,\ell_{N-s}$ are distinct lines such that
\[
 p_i\in\ell_j\quad\Longleftrightarrow\quad p_j\in\ell_i
 \qquad(1\le i,j\le N-s).
\]
Then there is a unique polarity $\pi$ of $\Pi$ satisfying
$\pi(p_i)=\ell_i$ for every $i$.
\end{lemma}

\begin{proof}
Let $Q$ be the $s$ omitted points and $\Lambda$ the $s$ omitted
lines.  With the prescribed old point and line orders, write the
full incidence matrix of $\Pi$ as
\[
 M=\begin{pmatrix}B&X\\Y^{\mathsf T}&Z\end{pmatrix}.
\]
Thus $B$ is the old-point--old-line incidence matrix,
$X$ records incidences of old points with $\Lambda$, and $Y$
records incidences of old lines with $Q$.
The hypothesis says $B=B^{\mathsf T}$.
Since every line and point has $q+1$ incidences and every two
distinct points or lines have exactly one common incidence,
\[
 MM^{\mathsf T}=M^{\mathsf T}M=qI+J.
\]
Comparing the upper-left blocks therefore gives
\begin{equation}
 XX^{\mathsf T}=YY^{\mathsf T}.
 \label{geo:equal-incidence-Grams}
\end{equation}

For every $\lambda\in\Lambda$, there is an old point on
$\lambda$ and on no other omitted line.
Indeed, among its $q+1$ points, at most $s$ lie in $Q$ and at
most $s-1$ are intersections with other omitted lines, leaving
at least $q-2s+2>0$ choices.
Consequently $X$ contains every standard unit row of
$\{0,1\}^s$.
For the corresponding $s$ rows of $Y$,
\eqref{geo:equal-incidence-Grams} gives squared norm one
and pairwise inner product zero.
They are therefore the $s$ different standard unit rows, in
some order.
After a unique permutation of the columns of $Y$, these rows
agree with the chosen rows of $X$.
Inner products with these unit rows then force every row to
agree, so $Y=X$ after that permutation.
This fixes the required bijection from $Q$ to $\Lambda$.

Order the omitted points accordingly.  We now have
\[
 M=\begin{pmatrix}B&X\\X^{\mathsf T}&Z\end{pmatrix}.
\]
The upper-right blocks of $MM^{\mathsf T}=M^{\mathsf T}M$
give
\[
 BX+XZ^{\mathsf T}=BX+XZ,
 \qquad X(Z-Z^{\mathsf T})=0.
\]
The unit rows show that $X$ has column rank $s$, and hence
$Z=Z^{\mathsf T}$.
Thus the entire reordered incidence matrix is symmetric.
The resulting point-to-line bijection is a polarity extending
all prescribed assignments.
The omitted bijection was forced by the unit rows, proving
uniqueness.
\end{proof}

\subsection{A bounded incidence defect}

The symmetric incidence assignment extends even when the prescribed point
set omits a bounded number of points in addition to those on the
missing lines.

\begin{lemma}[Polarity extension with additional omitted points]
\label{geo:bounded-polarity-extension}
Let $\Pi$ be a projective plane of order $q$, and put
$N=q^2+q+1$. Let $s\ge1$ and $t\ge0$ be integers, and suppose
$q>(s+t+2)^2$.
Let $F$ be a $C_4$-free graph on a set $V_0$ of $N-s$ vertices,
and let $C\subseteq V_0$ satisfy
\[
 d_F(u)=q+1\quad(u\in C),\qquad
 |C|\ge N-s(q+1)+\binom{s}{2}-t.
\]
Suppose there are distinct points $p_u$ for $u\in C$ and distinct
lines $\ell_v$ for $v\in V_0$ in $\Pi$, with exact incidences
\[
 p_u\in\ell_v\quad\Longleftrightarrow\quad uv\in E(F)
 \qquad(u\in C,\ v\in V_0).
\]
Then the assignment extends to distinct points $p_v$ for every
$v\in V_0$ and to a polarity $\pi$ of $\Pi$ with
$\pi(p_v)=\ell_v$. In particular, $F$ is a spanning subgraph
of $H-Q$, where $H$ is the loopless polarity graph of $\pi$
and $Q$ is the set of $s$ unassigned plane points.
\end{lemma}

\begin{proof}
Write $a=s+t$, and identify $C$ with its point images.
There are exactly $s$ missing lines, denoted by $\Lambda$.
Every point of $C$ is already incident with $q+1$ old lines,
so it lies on no missing line. The union of $s$ lines has at
least $s(q+1)-\binom{s}{2}$ points. Hence at most $t$ points
outside $C$ avoid all missing lines. Every old line therefore
contains at most $s+t=a$ points outside $C$. Consequently
\begin{equation}
 |N_F(v)\cap C|=|\ell_v\cap C|\ge q+1-a
 \qquad(v\in V_0).
 \label{geo:old-line-density}
\end{equation}

For $v\in V_0\setminus C$, consider the lines $\ell_u$ indexed
by $u\in N_F(v)\cap C$. Any two intersect outside $C$, since
an intersection in $C$ would give their two indices the common
neighbours $v$ and a point of $C$, contrary to $C_4$-freeness.
There are at least $q+1-a$ such lines, and each has at most $a$
points outside $C$. Since $q-a>a(a-1)$, the pencil lemma
(Lemma~\ref{struct:bounded-pencil}) makes them concurrent
at a point $p_v$ outside $C$.
If $p_v=p_w$ for distinct $v,w\in V_0\setminus C$, their two
families would be contained in a pencil of $q+1$ lines, while
having at most one common line. This would imply
$2(q+1-a)-1\le q+1$, contrary to our bound on $q$.
Thus all $N-s$ old vertices have distinct point images.
Let $Q$ consist of the $s$ remaining plane points.

For $u\in C$, the $q+1$ distinct images of its neighbours
exhaust $\ell_u$. Hence $\ell_u$ avoids $Q$, and its incidences
with all old points are exactly the adjacencies at $u$.

We claim that the old incidences are symmetric, that is,
\begin{equation}
 p_v\in\ell_w\quad\Longleftrightarrow\quad p_w\in\ell_v.
 \label{geo:old-incidence-symmetry}
\end{equation}
The claim holds if either index is in $C$.
Otherwise put $A_v=N_F(v)\cap C$ and $A_w=N_F(w)\cap C$.
If $p_v\in\ell_w$, all lines
$\ell_u$, $u\in A_v$, meet $\ell_w$ at $p_v\notin C$.
Hence no $u\in A_v$ and $z\in A_w$ satisfy $uz\in E(F)$,
even if the sets overlap.
Conversely, if there is no such edge and $p_v\notin\ell_w$,
those at least $q+1-a$ lines have distinct intersections with
$\ell_w$, all outside $C$. This contradicts the bound $a$
on the number of outside points. The absence-of-edges condition
is symmetric, proving \eqref{geo:old-incidence-symmetry}.
For an edge $vw$ of $F$ with $v,w\notin C$, an edge between
$A_v$ and $A_w$ would produce a four-cycle. Thus every old
edge is respected by the incidence assignment.

We now have $N-s$ distinct old points and $N-s$ distinct old
lines with symmetric incidences. Since $q\ge2s$,
Lemma~\ref{geo:gram-polarity-extension} extends this assignment
to a unique polarity of the plane. The old-edge conclusion
proved above gives $F\subseteq H-Q$.
\end{proof}

\Needspace{16\baselineskip}
\subsection{Recognition from full-degree vertices}

\begin{theorem}[Recognition from full-degree vertices]
\label{inc:intrinsic-many-full-recognition}
Let $s\ge1$ and $t\ge0$ be integers and let $q\ge16(s+t+1)^4$.
Suppose $F$ is a $C_4$-free graph on $N-s$ vertices and at least
\begin{equation}
 N-s(q+1)+\binom{s}{2}-t
 \label{inc:many-full-threshold}
\end{equation}
vertices have degree $q+1$. Then $F$ is a spanning subgraph
of $H-Q$ for a polarity graph $H$ of a projective plane of order
$q$ and a set $Q$ of $s$ points. In particular $\Delta(F)\le q+1$.
\end{theorem}

\begin{proof}
Choose any set $C$ of full-degree vertices of size
\eqref{inc:many-full-threshold}. Take $C$ as the point set and
$N_F(v)\cap C$, indexed by $v\in V(F)$, as the lines.
Each point has degree $q+1$, and $C_4$-freeness implies that
distinct indexed lines meet in at most one point.
Theorem~\ref{inc:fixed-parameter-completion} embeds this
incidence system in a projective plane of order $q$ with exact
incidences. As $q>(s+t+2)^2$,
Lemma~\ref{geo:bounded-polarity-extension} supplies the required
polarity and the embedding of $F$.
\end{proof}

\Needspace{14\baselineskip}
\phantomsection


\addcontentsline{toc}{section}{References}
\begingroup
\small
\begin{thebibliography}{FKNW13}
\raggedright

\bibitem[Bru70]{Bruen1970}
A.~A. Bruen.
\newblock Baer subplanes and blocking sets.
\newblock {\em Bulletin of the American Mathematical Society}, 76:342--344,
  1970.
\newblock
  \href{https://doi.org/10.1090/S0002-9904-1970-12470-3}{\textsc{doi}: 10.1090/S0002-9904-1970-12470-3}.

\bibitem[ES83]{ErdosSimonovits1983}
P.~Erd{\H{o}}s and M.~Simonovits.
\newblock Supersaturated graphs and hypergraphs.
\newblock {\em Combinatorica}, 3(2):181--192, 1983.
\newblock \href{https://doi.org/10.1007/BF02579292}{\textsc{doi}: 10.1007/BF02579292}.

\bibitem[ES84]{ErdosSimonovits1984}
P.~Erd{\H{o}}s and M.~Simonovits.
\newblock Cube-supersaturated graphs and related problems.
\newblock In {\em Progress in Graph Theory (Waterloo, Ont., 1982)}, pages
  203--218. Academic Press, Toronto, ON, 1984.
\newblock \href{https://users.renyi.hu/~p_erdos/1984-04.pdf}{Published
  chapter}.

\bibitem[FKNW13]{FirkeEtAl2013}
F.~A. Firke, P.~M. Kosek, E.~D. Nash, and J.~Williford.
\newblock Extremal graphs without 4-cycles.
\newblock {\em Journal of Combinatorial Theory, Series B}, 103(3):327--336,
  2013.
\newblock
  \href{https://doi.org/10.1016/j.jctb.2013.01.001}{\textsc{doi}: 10.1016/j.jctb.2013.01.001}.

\bibitem[F\"ur83]{Furedi1983}
Z.~F{\"u}redi.
\newblock Graphs without quadrilaterals.
\newblock {\em Journal of Combinatorial Theory, Series B}, 34(2):187--190,
  1983.
\newblock
  \href{https://doi.org/10.1016/0095-8956(83)90018-7}{\textsc{doi}: 10.1016/0095-8956(83)90018-7}.

\bibitem[HMY21]{HeMaYang2021}
J.~He, J.~Ma, and T.~Yang.
\newblock Some extremal results on 4-cycles.
\newblock {\em Journal of Combinatorial Theory, Series B}, 149:92--108, 2021.
\newblock
  \href{https://doi.org/10.1016/j.jctb.2021.01.007}{\textsc{doi}: 10.1016/j.jctb.2021.01.007}.

\bibitem[HMY23]{HeMaYang2023}
J.~He, J.~Ma, and T.~Yang.
\newblock Some exact results on 4-cycles: stability and supersaturation.
\newblock {\em CSIAM Transactions on Applied Mathematics}, 4(1):74--128, 2023.
\newblock
  \href{https://doi.org/10.4208/csiam-am.SO-2021-0006}{\textsc{doi}: 10.4208/csiam-am.SO-2021-0006}.

\bibitem[HHKK26]{HoweEtAl2026}
W.~Howe, G.~Huffman, J.~Kohlmeyer, and L.~Kruer.
\newblock Four-cycles one edge above the extremal threshold.
\newblock Preprint, 2026.
\newblock \href{https://hexagonmath.org/2611.00751v1}{Hexagon 2611.00751v1}.

\bibitem[Kiv21]{Kivva2021Spectral}
B.~Kivva.
\newblock On the spectral gap and the automorphism group of distance-regular
  graphs.
\newblock {\em Journal of Combinatorial Theory, Series B}, 149:161--197, 2021.
\newblock \href{https://doi.org/10.1016/j.jctb.2021.02.003}{\textsc{doi}: 10.1016/j.jctb.2021.02.003}.

\bibitem[MY23]{MaYang2023}
J.~Ma and T.~Yang.
\newblock Upper bounds on the extremal number of the 4-cycle.
\newblock {\em Bulletin of the London Mathematical Society}, 55(4):1655--1667,
  2023.
\newblock \href{https://doi.org/10.1112/blms.12810}{\textsc{doi}: 10.1112/blms.12810}.

\bibitem[Met95]{Metsch1995Grassmann}
K.~Metsch.
\newblock A characterization of {Grassmann} graphs.
\newblock {\em European Journal of Combinatorics}, 16(6):639--644, 1995.
\newblock \href{https://doi.org/10.1016/0195-6698(95)90045-4}{\textsc{doi}: 10.1016/0195-6698(95)90045-4}.

\end{thebibliography}
\endgroup
\end{document}